\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hyphens]{url}
\usepackage{hyperref}
\hypersetup{
  pdftitle={Strictly isosceles sets in Euclidean space: the slope 9/4, an exact formula of period 20, and the extremal configurations},
  pdfauthor={David Ganz},
  pdfsubject={Discrete geometry: distance sets and isosceles sets},
  pdfkeywords={isosceles sets, strictly isosceles sets, two-distance sets, Gallai colourings, distance geometry},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=green!40!black,
  urlcolor=blue!60!black
}
\newcommand{\doi}[1]{doi:\,\href{https://doi.org/#1}{\nolinkurl{#1}}}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}
\newtheorem{problem}{Problem}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathcal{N}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\aff}{\operatorname{aff}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\Def}{\operatorname{Def}}
\newcommand{\iso}{\operatorname{iso}}
\newcommand{\sph}{\operatorname{sph}}
\newcommand{\vgp}{v^{\circ}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\PP}{\mathrm{PP}}
\newcommand{\Pent}{\mathrm{P}}
\newcommand{\Tw}{\mathrm{T}}
\newcommand{\PT}{\mathrm{P{+}T}}

\title{Strictly isosceles sets in Euclidean space:\\ the slope $9/4$, an exact formula of period $20$,\\ and the extremal configurations}
\author{David Ganz}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
A finite set of points in $\R^d$ is \emph{strictly isosceles} if every three of its points
determine exactly two distinct distances: every triangle is isosceles and none is equilateral
(degenerate triangles are allowed). We determine the largest size $v(d)$ of a strictly isosceles
set in $\R^d$ for every $d\ge 1$:
\[
v(d)=\Big\lfloor \tfrac{9d}{4}\Big\rfloor+2 \ \text{ if } d \bmod 20\in\{2,3,4,6,7,8,9,11,13,15,17\},
\qquad v(d)=\Big\lfloor \tfrac{9d}{4}\Big\rfloor+1 \ \text{ otherwise.}
\]
Thus, in contrast with isosceles sets, whose maximum size grows quadratically in $d$, the maximum
grows linearly, with the unexpected slope $9/4$. For strictly isosceles sets lying on a sphere and
spanning an affine space of dimension $a$ we prove the bound $\lfloor 9a/4\rfloor+1$, attained exactly
when $a\bmod 20\in\{2,3,4,7,11\}$; we determine the maximum exactly for $14$ of the $20$ residues and up to
one for the remaining six. The proofs combine Gallai's theorem on edge colourings without
rainbow triangles, an orthogonal decomposition of the set into blocks arranged in one of the three
patterns $K_2$, $P_4$ or $C_5$, rigidity lemmas for these patterns (including a ``harmonic lemma''
for path patterns), and a deficit calculus that reduces the extremal problem to arithmetic modulo $20$.
We classify the extremal sets in all dimensions $d\le 9$ (the extremal set is unique for
$d=1,2,3,4,9$), describe all extremal sets for $d\equiv 4,8,9,13,17\pmod{20}$ recursively in terms of
two classes of tight spherical configurations built from regular pentagons, and show that the
$56$-point extremal sets in $\R^{24}$ form a one-parameter family of pairwise non-similar sets. For every
$d\ge4$ the maximum is attained by a set with no three collinear points.
We also determine the minimum number of distinct distances of an $n$-point strictly isosceles set
(about $2\log_5 n$, matching the Chung--Graham bound for colourings) together with the minimum dimension
in which the extremal configurations exist, and we treat four neighbouring local conditions:
isosceles sets on spheres ($\max\{M(d),M(d-1)+2\}$ points in terms of spherical two-distance sets),
sets in which the two shortest sides of every triangle are equal (at most $2d+1$ points, with a unique
extremal set), sets all of whose triangles are right-angled, and sets all of whose triangles are
similar. All numerical claims have been checked by computer.
\end{abstract}


\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{Isosceles sets}

A finite set $S$ in a metric space is called \emph{isosceles} if every three points of $S$ span an
isosceles triangle, that is, among the three distances between them at least two are equal.
In 1946 Erd\H{o}s asked for the largest isosceles sets in the plane and in space
(Problem E735 of the \emph{American Mathematical Monthly} \cite{ErdosE735}). Kelly's solution
\cite{ErdosKelly1947} shows that six points is the maximum in the plane, attained by the vertices of a
regular pentagon together with its centre. Croft \cite{Croft1962} proved that eight is the maximum in
$\R^3$, Kido \cite{Kido2006} showed that the eight-point set (a regular pentagon, its centre, and the two
points of its axis at distance equal to the circumradius from the centre) is unique, and Kido \cite{Kido2010} proved that the maximum in $\R^4$ is $11$,
attained by exactly two sets up to isomorphism. Erd\H{o}s returned to the problem in \cite{Erdos1961}
(see also his survey of problems in combinatorial geometry \cite{Erdos1985}); it appears as Problem~\#503 in Bloom's collection of Erd\H{o}s problems
\cite{Bloom503}, and an algebraic proof of Kelly's planar result was recently given by Kov\'acs
\cite{Kovacs2024}. For the wider context of distance problems in discrete geometry we refer to the
monographs and problem collections \cite{BrassMoserPach2005,CroftFalconerGuy1991,PachAgarwal1995,Matousek2002}.
Write $\iso(d)$ for the largest size of an isosceles set in $\R^d$.
Blokhuis \cite{Blokhuis1983,Blokhuis1984tract} proved $\iso(d)\le\binom{d+2}{2}$, while the midpoints
of the edges of a regular $d$-simplex form an isosceles set with $\binom{d+1}{2}$ points, so $\iso(d)$
grows quadratically. Ionin \cite{Ionin2009} developed a structure theory of isosceles sets based on
``complete decompositions'', and Yi \cite{Yi2026} proved the identity
$\iso(d)=\max\{g(d),\,M(d)+1,\,M(d-1)+3\}$, where $g(d)$ and $M(d)$ are the largest sizes of two-distance
sets in $\R^d$ and on the unit sphere of $\R^d$; in particular $\iso(1),\dots,\iso(8)=3,6,8,11,17,28,30,45$
(see also \cite{OEISA175769}).

The maximum of $\iso(d)$ is thus governed by two-distance sets, a subject with a long history:
Einhorn and Schoenberg \cite{EinhornSchoenberg1966a,EinhornSchoenberg1966b} began their systematic study,
Larman, Rogers and Seidel \cite{LarmanRogersSeidel1977} proved that large two-distance sets have a
distance ratio of the form $\sqrt{(k-1)/k}$, Blokhuis \cite{Blokhuis1984} proved the bound
$g(d)\le\binom{d+2}{2}$, Bannai, Bannai and Stanton \cite{BannaiBannai1981,BannaiBannaiStanton1983}
extended such bounds to $s$-distance sets, and Delsarte, Goethals and Seidel
\cite{DelsarteGoethalsSeidel1977} proved the absolute bound $M(d)\le d(d+3)/2$ by the linear
programming method of Delsarte \cite{Delsarte1973}. Lison\v{e}k \cite{Lisonek1997} determined $g(d)$
for $d\le 8$, Musin \cite{Musin2009} proved $M(d)=\binom{d+1}{2}$ for $7\le d\le 21$ and
$24\le d\le 39$, Barg and Yu \cite{BargYu2013} settled $d=23$ and many larger dimensions by
semidefinite programming, and Glazyrin and Yu \cite{GlazyrinYu2018} proved $M(d)=\binom{d+1}{2}$ for all
$d\ge 7$ with possible exceptions of the form $d=(2k+1)^2-3$; see also
\cite{Yu2017,SzollosiOstergard2020,Nozaki2011,NozakiShinohara2010,BannaiSatoShigezumi2012,ChenYu2025}.
Very recent work includes a $277$-point two-distance set in $\R^{23}$ by Ge, Koolen and Munemasa
\cite{GeKoolenMunemasa2026}, the optimality of the Johnson construction for the distance ratio
$1:\sqrt2$ by Bu, Lee, Sheng, Tsai, Yi and Yu \cite{BuEtAl2026}, and sharp bounds for two-distance sets in
normed spaces \cite{Tanaka2026,Aquila2026}, which in turn relate to equilateral sets in normed spaces
\cite{Petty1971,AlonPudlak2003}. Planar few-distance sets have been studied in detail
\cite{ErdosFishburn1996,ErdosFishburn1996b,Fishburn1995,Shinohara2004,Shinohara2008,Wei2012}, and
isosceles and $k$-isosceles planar sets in \cite{Fishburn1998,XuDing2002,XuDing2004,Kido2007};
Pach and Tardos \cite{PachTardos2002} bounded the number of isosceles triangles determined by a planar
set. At the opposite extreme lie sets with \emph{no} isosceles triangle, the subject of the
Erd\H{o}s--Davies distance problem: Pham and Shen \cite{PhamShen2026} recently proved that an $n$-point
planar set in which every three points determine three distinct distances spans at least $(1+c)n$
distances; see also \cite{Avezzano2026,Korsky2026a,Korsky2026b,Dumitrescu2008} and, for the distinct
distances problem itself, \cite{Erdos1946,GuthKatz2015}.

\subsection{Strictly isosceles sets}

For $d\ge5$ every largest isosceles set in $\R^d$ contains an equilateral triangle (this follows from
Theorem~\ref{thm:A} below, since $\iso(d)\ge\binom{d+1}{2}>\frac{9d}{4}+2$ for $d\ge5$), and the
quadratic constructions (midpoints of the edges of a simplex, the Schl\"afli and McLaughlin
configurations, and their relatives \cite{DelsarteGoethalsSeidel1977,GoethalsSeidel1975,ConwaySloane1999})
are two-distance sets whose short-distance graphs contain triangles. This paper is about the variant in
which equilateral triangles are forbidden as well.

\begin{definition}
A finite set $S$ in a Euclidean space is \emph{strictly isosceles} (s.i.\ for short) if every three
distinct points of $S$ determine exactly two distinct distances. Sets with at most two points are
s.i.\ by convention. We write $v(d)$ for the largest size of an s.i.\ set in $\R^d$.
\end{definition}

Degenerate triangles are allowed: three collinear points form an s.i.\ triple if and only if one of
them is the midpoint of the other two. The regular pentagon with its centre and the eight-point set of Croft and
Kido are strictly isosceles, so $v(2)=\iso(2)=6$ and $v(3)=\iso(3)=8$. The condition is a \emph{local
property} in the sense of Erd\H{o}s and Gy\'arf\'as \cite{ErdosGyarfas1997}: colouring each pair of
points by its distance, we ask for colourings of $K_n$ in which every triangle receives exactly two
colours. Colourings in which every triangle receives exactly two colours were studied by Chung and Graham
\cite{ChungGraham1983}; colourings without rainbow triangles are \emph{Gallai colourings}
\cite{Gallai1967,GyarfasSimonyi2004,CameronEdmonds1997,KornerSimonyi2000,GSSS2010,GyarfasSarkozy2010,FujitaMagnantOzeki2010,FoxGrinshpunPach2015},
and colourings without monochromatic triangles are governed by $R(3,3)=6$
\cite{Ramsey1930,GreenwoodGleason1955}. Local properties of distance colourings and of difference sets
have attracted attention recently \cite{CFLS2015,PohoataSheffer2019,FishPohoataSheffer2020,FishLundSheffer2019};
the present problem is the Euclidean, exact-two-colours version.

\subsection{Main results}

Our first theorem shows that forbidding equilateral triangles changes the order of growth.

\begin{theorem}[upper bounds]\label{thm:A}
Let $S$ be a strictly isosceles set of affine dimension $a\ge 1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\abs{S}\le \frac{9a}{4}+2$; hence $v(d)\le\lfloor 9d/4\rfloor+2$.
\item If $S$ lies on a sphere, then $\abs{S}\le \frac{9a}{4}+1$; if in addition no two points of $S$
subtend a right angle at the centre of the circumsphere, then $\abs{S}\le \frac{9a}{4}+\frac12$.
\end{enumerate}
\end{theorem}

The bound in (a) is attained infinitely often, but not always. The exact answer is periodic modulo $20$.

\begin{theorem}[exact maximum]\label{thm:B}
Let $G=\{2,3,4,6,7,8,9,11,13,15,17\}$. For every $d\ge1$,
\[
v(d)=\begin{cases}\lfloor 9d/4\rfloor+2, & d\bmod 20\in G,\\ \lfloor 9d/4\rfloor+1, & d\bmod 20\notin G.\end{cases}
\]
\end{theorem}

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{l*{15}{c}}
\toprule
$d$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 \\ \midrule
$v(d)$ & 3 & \textbf{6} & \textbf{8} & \textbf{11} & 12 & \textbf{15} & \textbf{17} & \textbf{20} & \textbf{22} & 23 & \textbf{26} & 28 & \textbf{31} & 32 & \textbf{35} \\
$\lfloor 9d/4\rfloor+2$ & 4 & 6 & 8 & 11 & 13 & 15 & 17 & 20 & 22 & 24 & 26 & 29 & 31 & 33 & 35 \\ \midrule
$d$ & 16 & 17 & 18 & 19 & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30 \\ \midrule
$v(d)$ & 37 & \textbf{40} & 41 & 43 & 46 & 48 & \textbf{51} & \textbf{53} & \textbf{56} & 57 & \textbf{60} & \textbf{62} & \textbf{65} & \textbf{67} & 68 \\
$\lfloor 9d/4\rfloor+2$ & 38 & 40 & 42 & 44 & 47 & 49 & 51 & 53 & 56 & 58 & 60 & 62 & 65 & 67 & 69 \\ \midrule
$d$ & 31 & 32 & 33 & 34 & 35 & 36 & 37 & 38 & 39 & 40 & 41 & 42 & 43 & 44 & 45 \\ \midrule
$v(d)$ & \textbf{71} & 73 & \textbf{76} & 77 & \textbf{80} & 82 & \textbf{85} & 86 & 88 & 91 & 93 & \textbf{96} & \textbf{98} & \textbf{101} & 102 \\
$\lfloor 9d/4\rfloor+2$ & 71 & 74 & 76 & 78 & 80 & 83 & 85 & 87 & 89 & 92 & 94 & 96 & 98 & 101 & 103 \\ \midrule
$d$ & 46 & 47 & 48 & 49 & 50 & 51 & 52 & 53 & 54 & 55 & 56 & 57 & 58 & 59 & 60 \\ \midrule
$v(d)$ & \textbf{105} & \textbf{107} & \textbf{110} & \textbf{112} & 113 & \textbf{116} & 118 & \textbf{121} & 122 & \textbf{125} & 127 & \textbf{130} & 131 & 133 & 136 \\
$\lfloor 9d/4\rfloor+2$ & 105 & 107 & 110 & 112 & 114 & 116 & 119 & 121 & 123 & 125 & 128 & 130 & 132 & 134 & 137 \\ \midrule
\end{tabular}
\caption{The maximum size $v(d)$ of a strictly isosceles set in $\R^d$ for $d\le 60$ (Theorem~\ref{thm:B}).
Bold entries are those with $d \bmod 20\in G$, where the bound of Theorem~\ref{thm:A}(a) is attained.}
\label{tab:v}
\end{table}

\begin{theorem}[spherical sets]\label{thm:C}
Let $c(a)$ be the largest size of a strictly isosceles set that lies on a sphere and spans an affine
space of dimension exactly $a\ge 1$. Then $c(a)\le\lfloor 9a/4\rfloor+1$, with equality if and only if
$a\bmod 20\in\{2,3,4,7,11\}$. For the other residues $c(a)\le\lfloor 9a/4\rfloor$, with equality
when $a\bmod 20\in\{0,1,5,6,9,10,14,18,19\}$; and $c(a)\ge\lfloor 9a/4\rfloor-1$ when
$a\bmod 20\in\{8,12,13,15,16,17\}$.
\end{theorem}

Thus $c(a)$ is known exactly in fourteen of the twenty residue classes and up to one in the remaining six; a
computer-assisted extension of the deficit calculus suggests that $c(a)=\lfloor 9a/4\rfloor-1$ for $a\equiv13,17$
(Remark~\ref{rem:centredDP}).

Theorems~\ref{thm:A} and~\ref{thm:B} imply $\frac{9d}{4}+\frac14\le v(d)\le\frac{9d}{4}+2$ for all
$d$, so $\lim v(d)/d=9/4$. In small
dimensions we obtain a complete classification. Let $\Pent_r$ be a regular pentagon of circumradius $r$
and $\PP_r$ the union of two regular pentagons of radius $r$ with a common centre in two orthogonal
planes.

\begin{theorem}[small dimensions]\label{thm:D}
The values $v(1),\dots,v(9)$ are $3,6,8,11,12,15,17,20,22$. Up to similarity the extremal sets are
unique for $d=1,2,3,4,9$: they are $\{-1,0,1\}$, $\Pent_1$ with its centre, the eight-point set of Croft and Kido
(a regular pentagon, its centre and the two points of its axis at distance equal to the circumradius),
$\PP_1$ with its centre, and a $22$-point ``path configuration'' consisting of two points and two copies of $\PP$.
For $d=6$ and $d=8$ the extremal sets form one-parameter families, and for $d=5$ and $d=7$ they consist
of four, respectively two, one-parameter families and one, respectively two, sporadic sets
(Theorem~\ref{thm:classification}). The largest s.i.\ sets in $\R^d$ without three collinear points have
$2,6,7,11,12,15,17,20,22$ points for $d=1,\dots,9$, and $v(d)$ points for every $d\ge4$ (Theorem~\ref{thm:vgp}).
\end{theorem}

For larger dimensions we describe the extremal sets completely in five of the twenty residue classes.
Let $\N$ be the class of spherical s.i.\ sets of dimension $a>0$ with $9a/4+1$ points (equality in
Theorem~\ref{thm:A}(b)) and $\F$ the class of spherical s.i.\ sets without right angles at the centre
with $9a/4+\frac12$ points.

\begin{theorem}[tight configurations and extremal sets]\label{thm:E}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A set belongs to $\F$ if and only if it is a regular pentagon or a ``pentagonal join'' of five
members of $\N$ of equal radius whose centres form a regular pentagon; a set belongs to $\N$ if and only
if it is the union of two members of $\F$ with the same centre and radius in orthogonal flats. The
dimensions of members of $\F$ and $\N$ are $\equiv 2$ and $\equiv 4\pmod{20}$.
\item For $d\equiv 4,8,9,13,17\pmod{20}$ every extremal s.i.\ set in $\R^d$ is obtained from members of
$\N$ by one of four explicit operations (adding the centre, concentric union, the path configuration and
the path join), and conversely; the parameter spaces are explicit
(Theorems~\ref{thm:FN}, \ref{thm:extremal-residues} and \ref{thm:parameters}).
\item The $56$-point s.i.\ sets in $\R^{24}$ form a family $S_t$ depending on one real parameter $t$, with
six excluded values of $t^2$, and $S_t$, $S_{t'}$ are similar only if $t=t'$.
\end{enumerate}
\end{theorem}

We also study how few distances an s.i.\ set can determine.

\begin{theorem}[few distances]\label{thm:F}
Let $f(2j)=5^j$ and $f(2j+1)=2\cdot 5^j$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item An s.i.\ set determining at most $k$ distinct distances has at most $f(k)$ points, and this is
attained for every $k$. Consequently the minimum number of distinct distances of an $n$-point s.i.\ set
is the least $k$ with $f(k)\ge n$, which is $2\log_5 n+O(1)$.
\item The smallest dimension of an s.i.\ set with $f(k)$ points and $k$ distances is $m(1)=1$,
$m(2j)=(5^j-1)/2$ and $m(2j+1)=5^j-(5^{j-1}+1)/2$ for $j\ge1$; that is, $1,2,4,12,22,62,112,\dots$
\end{enumerate}
\end{theorem}

Part (a) is the geometric counterpart of the Chung--Graham theorem \cite{ChungGraham1983}; the point of
(b) is that the extremal colourings are realisable in Euclidean space, but only in dimension linear in
the number of points, in sharp contrast with the planar situation for the complementary local condition
\cite{PhamShen2026}.

Finally, we treat four neighbouring local conditions with the same toolkit.

\begin{theorem}[related local conditions]\label{thm:G}
Let $d\ge 2$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The largest isosceles set on a sphere in $\R^d$ has $\max\{M(d),M(d-1)+2\}$ points.
\item If the two shortest sides of every triangle of $S\subset\R^d$ are equal, then $\abs{S}\le 2d+1$,
with equality only for a regular cross-polytope together with its centre; without equilateral triangles
the maximum is $d+3$; and if every triangle is isosceles with apex angle at least $90^\circ$ then
$\abs{S}\le5$.
\item The finite sets all of whose triangles are non-degenerate and right-angled are the rectangles and
the ``orthogonal paths''; the maximum in $\R^d$ is $\max\{4,d+1\}$.
\item A set of at least five points all of whose triangles are similar is a regular simplex; the
four-point sets with this property are the equifacial tetrahedra (and rectangles) and a one-parameter
family of tetrahedra whose edge lengths form a geometric progression with ratio $1<p<\varphi$.
\end{enumerate}
\end{theorem}

Part (a) should be compared with Yi's formula for $\iso(d)$ \cite{Yi2026}: on spheres the answer is
smaller, and among the dimensions $d\le 23$ the term $M(d-1)+2$ wins exactly for $d=3$, $7$ and $23$, where
it gives $7$, $29$ and $277$ points. The extremal sets of (b) contrast with ultrametric sets (the two \emph{longest} sides of every
triangle equal), which have at most $d+1$ points in $\R^d$
\cite{Lemin1985,ABBW1987,Fiedler1998} (in Lemin's terminology ultrametric spaces are ``isosceles
spaces'' \cite{Lemin1984}).

\subsection{Methods}

The proofs rest on four ingredients.

\emph{Colourings.} Colour the pairs of an s.i.\ set by their distances. The resulting colouring of the
complete graph has no rainbow and no monochromatic triangle. Gallai's theorem \cite{Gallai1967} (in the
form of \cite{GyarfasSimonyi2004}) and the two-colour Ramsey bound $R(3,3)=6$ \cite{GreenwoodGleason1955}
then yield a partition of the set into \emph{blocks} such that all distances between two given blocks are
equal and the reduced colouring is of one of three types: two blocks ($K_2$), four blocks in the pattern
of a path $P_4$ and its complement, or five blocks in the pattern of a pentagon $C_5$ and its complement
(Lemma~\ref{lem:structure}).

\emph{Orthogonality.} If all distances between two finite sets are equal, the sets lie on spheres in
orthogonal flats; this lemma goes back to Blokhuis \cite{Blokhuis1983} and Ionin \cite{Ionin2009} and is
Lemma~2.3 of Yi \cite{Yi2026}. Consequently the dimension of an s.i.\ set is the sum of the dimensions of
its blocks plus the dimension $e$ of the configuration of block centres, and all distances are determined
by the radii of the blocks and the positions of their centres (Lemma~\ref{lem:decomp}). This is classical
Euclidean distance geometry \cite{Schoenberg1935,YoungHouseholder1938,Menger1931,Blumenthal1953,LLMM2014,Neumaier1981,DezaLaurent1997}.

\emph{Rigidity of the patterns.} The patterns $P_4$ and $C_5$ cannot be realised with collinear block
centres in the most economical way. We prove that a $C_5$ pattern needs a planar configuration of centres,
that a centred $C_5$ pattern with planar centres has all radii equal (Lemma~\ref{lem:R}), and that a $P_4$
pattern with collinear centres is parametrised by the ``harmonic lemma'' (Lemma~\ref{lem:H}): the centres
are at $-1,\lambda,1/\lambda,1$, two pairs of harmonic conjugates.

\emph{Deficits.} Writing $\abs{X}=\frac94\dim X+1-\delta(X)$ for spherical sets and
$\abs{S}=\frac94\dim S+2-\Def(S)$ in general, each block pattern changes the deficit by an explicit amount
(Table~\ref{tab:deficits}). Since $\delta\equiv\dim X/4\pmod 1$, the bookkeeping of which small deficits
can occur in which dimensions is arithmetic modulo $20$, and this is where the period $20=4\cdot5$ comes
from: the factor $4$ from the denominator of $9/4$, the factor $5$ from the five blocks of the pentagonal
pattern (Lemma~\ref{lem:S}). The constructions show that every deficit allowed by the bookkeeping is
attained, using joins of pentagons, offset joins and path joins with generic parameters.

The structure theory is reminiscent of the decomposition theory of Gallai colourings
\cite{Gallai1967,CameronEdmonds1997} and of Ramsey-type statements for structured colourings
\cite{GSSS2010,ChungGraham1983,ErdosGyarfas1997}; for the ordered Ramsey setting see
\cite{GanzRamsey2026}. The interplay between finite metric spaces and Euclidean embeddings is also the
theme of \cite{GanzHilbert2026}.

\subsection{Organisation}

Section~\ref{sec:prelim} collects notation and the distance-geometric lemmas. Section~\ref{sec:comb} proves
the combinatorial structure theorem, and Section~\ref{sec:rigid} the rigidity lemmas for the three block
patterns. Section~\ref{sec:upper} proves Theorem~\ref{thm:A} and develops the deficit calculus;
Section~\ref{sec:constructions} gives the constructions and completes the proofs of Theorems~\ref{thm:B}
and~\ref{thm:C}. Section~\ref{sec:small} classifies the extremal sets in dimensions $d\le 9$ and
Section~\ref{sec:families} treats the classes $\F$ and $\N$ and the residues $4,8,9,13,17$.
Section~\ref{sec:examples} works out examples: distance statistics of extremal sets, two different extremal
structures in $\R^{20}$ (Proposition~\ref{prop:d20}), the exceptional parameters in $\R^{13}$, small right-free sets,
and a direct count which re-proves the upper bounds for $d\le12$ without the deficit calculus
(Proposition~\ref{prop:directcount}). Section~\ref{sec:few} is about few distances, Section~\ref{sec:related} about the related local
conditions, Section~\ref{sec:computations} describes the computer verification, and
Section~\ref{sec:open} lists open problems. Appendix~\ref{app:coords} gives explicit coordinates for the
small extremal sets and Appendix~\ref{app:tables} tables of deficits.

\subsection{Conventions}

All sets are finite subsets of a Euclidean space $\R^n$ of large enough dimension; ``dimension'' always
means affine dimension. Triangles may be degenerate. Distances are written $\abs{x-y}$, and most
computations are done with squared distances. ``Similar'' means similar by a similarity of the ambient
Euclidean space; two finite subsets of Euclidean spaces with the same distance matrix are isometric
\cite{Schoenberg1935,YoungHouseholder1938}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Notation}

For a finite nonempty set $X$ in a Euclidean space we write $\aff X$ for its affine hull, $V_X$ for the
direction space of $\aff X$, and $\dim X=\dim V_X$. We write
\[
\Delta(X)=\{\abs{x-x'}^2:\ x,x'\in X,\ x\neq x'\}
\]
for the set of \emph{squared} distances of $X$. A single point is a set of dimension $0$ with
$\Delta=\emptyset$. We use the constants
\[
\varphi=\frac{1+\sqrt5}{2},\qquad \kappa_1=\frac{5-\sqrt5}{2},\qquad \kappa_2=\frac{5+\sqrt5}{2}.
\]
A regular pentagon of circumradius $r$ has squared side $\kappa_1 r^2$ and squared diagonal $\kappa_2r^2$,
since $2-2\cos(2\pi/5)=\kappa_1$ and $2-2\cos(4\pi/5)=\kappa_2$. We shall use the identities
\begin{equation}\label{eq:kappa}
\kappa_1-1=\varphi^{-2},\quad \kappa_2-1=\varphi^2,\quad \kappa_2-2=\varphi,\quad \kappa_1+\kappa_2=5,\quad
\kappa_1\kappa_2=5,\quad \frac{\varphi}{\kappa_2}=\frac1{\sqrt5},\quad \frac{\varphi}{\kappa_1}=\frac{\varphi^2}{\sqrt5},
\end{equation}
and the facts that $\kappa_1\approx1.382$ and $\kappa_2\approx3.618$ are irrational and different from
$1$, $2$ and $4$. For a triple $x,y,z$ we use the identity
\begin{equation}\label{eq:polar}
\ip{a-b}{c-d}=\tfrac12\big(\abs{a-d}^2+\abs{b-c}^2-\abs{a-c}^2-\abs{b-d}^2\big),
\end{equation}
valid for any four points $a,b,c,d$; it expresses inner products of difference vectors through distances
and is the basis of classical distance geometry \cite{Schoenberg1935,Schoenberg1938,YoungHouseholder1938,Blumenthal1953}.
In particular a finite set is determined up to isometry by its distance matrix, and its dimension is the
rank of the Gram matrix of the vectors $x_i-x_0$ \cite{Schoenberg1935,LLMM2014,DezaLaurent1997}.

\subsection{Centred sets}

\begin{definition}
A finite nonempty set $X$ is \emph{centred} if some point is equidistant from all points of $X$, equivalently
if $X$ lies on a sphere (a single point is centred). For a centred $X$ let $E(X)$ be the set of points
equidistant from all points of $X$.
\end{definition}

\begin{lemma}\label{lem:EX}
Let $X$ be centred. Then $E(X)$ is an affine subspace with direction space $V_X^\perp$; it meets $\aff X$
in exactly one point $c_X$, the \emph{circumcentre}; and with $r_X=\abs{c_X-x}$ \textup{(}$x\in X$, the
\emph{circumradius}\textup{)} we have
\begin{equation}\label{eq:pyth}
\abs{z-x}^2=\abs{z-c_X}^2+r_X^2\qquad (z\in E(X),\ x\in X).
\end{equation}
Moreover $r_X=0$ if and only if $\abs{X}=1$.
\end{lemma}

\begin{proof}
Fix $x_0\in X$. A point $z$ lies in $E(X)$ iff $\abs{z-x}^2=\abs{z-x_0}^2$ for all $x\in X$, i.e.
$2\ip{z}{x-x_0}=\abs{x}^2-\abs{x_0}^2$. These are affine equations whose linear parts span $V_X$; since
$E(X)\neq\emptyset$, $E(X)$ is an affine subspace with direction space $V_X^\perp$. An affine subspace with
direction space $V_X^\perp$ meets $\aff X$ (direction space $V_X$) in exactly one point. For $z\in E(X)$
the vector $z-c_X$ lies in $V_X^\perp$ and $c_X-x$ lies in $V_X$, so \eqref{eq:pyth} is Pythagoras'
theorem. If $\abs X\ge2$ then $r_X>0$ because two distinct points cannot both equal $c_X$.
\end{proof}

For a centred set $X$ with at least two points we put
\[
N(X)=\Delta(X)/r_X^2=\{\nu: \nu r_X^2\in\Delta(X)\},
\]
the set of \emph{normalised squared distances}. For instance $N(\Pent)=\{\kappa_1,\kappa_2\}$ for a
regular pentagon and $N(\Tw)=\{4\}$ for a pair of points.

\begin{definition}
A centred set $X$ with $\abs X\ge2$ is \emph{right-free} if $2\notin N(X)$, i.e.\ no two points of $X$
subtend a right angle at $c_X$.
\end{definition}

Note that $X\cup\{c_X\}$ is s.i.\ iff $X$ is s.i.\ and $1\notin N(X)$: a triple $c_X,x,x'$ has distances
$r_X,r_X,\abs{x-x'}$.

\begin{lemma}[orthogonality]\label{lem:orth}
Let $X,Y$ be finite nonempty sets such that $\abs{x-y}=D$ for all $x\in X$, $y\in Y$. Then $X$ and $Y$
are centred, $V_X\perp V_Y$, the vector $c_X-c_Y$ is orthogonal to $V_X$ and to $V_Y$, and
\[
D^2=r_X^2+r_Y^2+\abs{c_X-c_Y}^2 .
\]
\end{lemma}

\begin{proof}
Every $y\in Y$ is equidistant from $X$, so $Y\subseteq E(X)$; thus $X$ is centred and, by
Lemma~\ref{lem:EX}, $V_Y\subseteq V_X^\perp$. For $y\in Y$, \eqref{eq:pyth} gives
$D^2=\abs{y-c_X}^2+r_X^2$, so $c_X$ is equidistant from $Y$, i.e.\ $c_X\in E(Y)=c_Y+V_Y^\perp$; hence
$c_X-c_Y\perp V_Y$ and $\abs{y-c_X}^2=\abs{c_X-c_Y}^2+r_Y^2$. By symmetry $c_X-c_Y\perp V_X$.
\end{proof}

This lemma is due to Blokhuis \cite{Blokhuis1983} and Ionin \cite{Ionin2009} in the context of isosceles
sets; compare Lemma~2.3 of \cite{Yi2026}. It is the reason why distance conditions between ``blocks'' of a
configuration translate into orthogonal direct sums.

\begin{lemma}[block decomposition]\label{lem:decomp}
Let $S=B_1\cup\dots\cup B_m$ \textup{(}$m\ge2$\textup{)} be a partition of a finite set into nonempty
blocks such that for $i\neq j$ all distances between $B_i$ and $B_j$ are equal to some $D_{ij}$. Let
$c_i,r_i,V_i$ be the circumcentre, circumradius and direction space of $B_i$, let
$W=\spn\{c_i-c_j\}$ and $e=\dim W=\dim\aff\{c_1,\dots,c_m\}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $V_1,\dots,V_m,W$ are mutually orthogonal and $V_S=V_1\oplus\dots\oplus V_m\oplus W$; hence
\[\dim S=\sum_i\dim B_i+e;\]
\item $D_{ij}^2=r_i^2+r_j^2+\abs{c_i-c_j}^2$;
\item $S$ is centred if and only if there are $z\in\aff\{c_1,\dots,c_m\}$ and $R\ge0$ with
$\abs{z-c_i}^2+r_i^2=R^2$ for all $i$; in that case $z=c_S$ and $R=r_S$.
\end{enumerate}
\end{lemma}

\begin{proof}
All blocks are centred by Lemma~\ref{lem:orth}. (1) By Lemma~\ref{lem:orth}, $V_i\perp V_j$ and
$c_i-c_j\perp V_i,V_j$ for $i\ne j$; for $k\ne i,j$ also $c_i-c_j=(c_i-c_k)-(c_j-c_k)\perp V_k$. So $W$ is
orthogonal to every $V_k$. Since $c_i\in\aff B_i\subseteq\aff S$, the space $V_S$ contains every $V_i$ and
$W$; conversely, for $x\in B_i$ and $x'\in B_j$ we have $x-x'=(x-c_i)+(c_i-c_j)+(c_j-x')$, so $V_S$ is
contained in the sum. (2) is Lemma~\ref{lem:orth}. (3) If $z,R$ are as stated and $x\in B_i$, then
$z-c_i\in W\perp V_i$, so $\abs{z-x}^2=\abs{z-c_i}^2+r_i^2=R^2$; and $z\in\aff S$, so $z=c_S$.
Conversely $c_S\in E(B_i)$, so $c_S-c_i\perp V_i$ for each $i$. Write $c_S-c_1$ in the decomposition (1);
its $V_i$-component equals that of $c_S-c_i$, because $c_i-c_1\in W$, and this component vanishes. Hence
$c_S-c_1\in W$, $c_S\in\aff\{c_i\}$, and $\abs{c_S-c_i}^2+r_i^2=r_S^2$ by \eqref{eq:pyth}.
\end{proof}

Conversely, blocks can be assembled freely: given centred sets $B_i$ with prescribed circumcentres $c_i$
and flats $c_i+V_i$ such that the $V_i$ and $\spn\{c_i-c_j\}$ are mutually orthogonal, the cross distances
are constant and given by Lemma~\ref{lem:decomp}(2). All constructions in this paper are of this form;
we say that the blocks are placed \emph{in orthogonal position}.

\subsection{Elementary facts}

Subsets of s.i.\ sets are s.i. Three collinear points $a<b<c$ on a line form an s.i.\ triple iff
$b=(a+c)/2$. Hence four collinear points $a<b<c<e$ are never s.i.: the triples $(a,b,c)$ and $(a,b,e)$ would
force $b=(a+c)/2=(a+e)/2$. So $v(1)=3$, attained by $\{-1,0,1\}$. A centred set of dimension $1$ lies on
a $0$-sphere and has at most two points.

\section{The combinatorial structure}\label{sec:comb}

Colour the edges of the complete graph on an s.i.\ set $S$ by the distances. Every triangle receives
exactly two colours: there is no rainbow and no monochromatic triangle. This section turns this into a
partition of $S$ into blocks. The arguments are purely combinatorial.

\begin{lemma}[two colours]\label{lem:twocol}
If the edges of $K_m$ are coloured red and blue with no monochromatic triangle, then $m\le5$. For $m=5$
the red graph is the cycle $C_5$; for $m=4$ it is $C_4$, $2K_2$ or the path $P_4$.
\end{lemma}

\begin{proof}
If a vertex $v$ had three red neighbours $x,y,z$, then $xyz$ would be blue or one of its edges would form
a red triangle with $v$. So every vertex has at most two red and at most two blue edges, and $m\le5$
\cite{GreenwoodGleason1955}. For $m=5$ the red graph is $2$-regular and triangle-free, hence $C_5$. For
$m=4$ the red degrees are $1$ or $2$. The degree sequence $(2,2,2,2)$ gives $C_4$ and $(1,1,1,1)$ gives
$2K_2$. If the degrees are $(2,2,1,1)$ and the two vertices $u,v$ of degree $2$ were non-adjacent, both
would be adjacent to both other vertices, which would then have degree $2$; so $u\sim v$ and the graph is
a path $x-u-v-y$. Since the number of red edges is even, no other degree sequence occurs.
\end{proof}

The next lemma is Gallai's theorem on colourings without rainbow triangles \cite{Gallai1967}, in the
form given by Gy\'arf\'as and Simonyi \cite{GyarfasSimonyi2004}; see also \cite{CameronEdmonds1997,KornerSimonyi2000}
and the survey \cite{FujitaMagnantOzeki2010}. We include the short proof of \cite[Lemma~2.1]{Yi2026}.

\begin{lemma}[Gallai]\label{lem:gallai}
Let the edges of $K_m$ be coloured with at least three colours so that no triangle is rainbow. Then for
some used colour $c$ the spanning graph $\Gamma_c$ formed by the edges of colour $c$ is disconnected.
\end{lemma}

\begin{proof}
Induction on $m$; for $m\le3$ three colours produce a rainbow triangle. Let $m\ge4$ and suppose that every
used colour class is connected and spanning, so that every vertex sees every used colour. Fix a vertex
$v$ and let $V'$ be the set of the other vertices. If $V'$ carried at most two colours, some used colour
$b$ would occur only at $v$; then $\Gamma_b$ would be a star at $v$, and since it is spanning it would
contain every edge at $v$, so $v$ would see only one colour, a contradiction. So $V'$ carries at least
three colours, and by induction $\Gamma_c[V']$ is disconnected for some colour $c$; let $W_1,\dots,W_k$
($k\ge2$) be its components.

(i) Each $W_i$ contains a vertex joined to $v$ by an edge of colour $c$, since $\Gamma_c$ is connected.
(ii) For $i\ne j$ all edges between $W_i$ and $W_j$ have the same colour $e_{ij}\ne c$: if $u\in W_i$ and
$xx'$ is an edge of colour $c$ inside $W_j$, then $ux$ and $ux'$ do not have colour $c$, and the triangle
$uxx'$ is not rainbow, so $ux$ and $ux'$ have the same colour; since $W_j$ is connected in colour $c$, the
colour of $ux$ does not depend on $x\in W_j$, and symmetrically it does not depend on $u\in W_i$.
(iii) Let $vz$ be an edge of colour $\gamma\neq c$ with $z\in W_j$. For $i\ne j$ let $w_i\in W_i$ be a
$c$-neighbour of $v$. The triangle $vzw_i$ has colours $\gamma$, $c$ and $e_{ij}$ with $\gamma\ne c\ne e_{ij}$,
so $e_{ij}=\gamma$. Consequently any two edges $vz$, $vz'$ of colours $\gamma,\gamma'\ne c$ with $z\in W_j$,
$z'\in W_{j'}$ satisfy $\gamma=\gamma'$: if $j=j'$ both equal $e_{ij}$ for any $i\neq j$, and if $j\ne j'$
then $\gamma=e_{j'j}=e_{jj'}=\gamma'$. Hence $v$ sees at most two colours, a contradiction.
\end{proof}

\begin{definition}
A \emph{block partition} of a finite set $S$ is a partition $S=B_1\cup\dots\cup B_m$ into $m\ge2$ nonempty
blocks such that for $i\ne j$ all distances between $B_i$ and $B_j$ equal a common value $D_{ij}$.
It has
\begin{itemize}
\item \emph{type $K_2$} if $m=2$;
\item \emph{type $P_4$} if $m=4$, $D_{12}=D_{23}=D_{34}=A$ and $D_{13}=D_{24}=D_{14}=B$ with $A\neq B$;
\item \emph{type $C_5$} if $m=5$ and, indices modulo $5$, $D_{i,i+1}=A$ and $D_{i,i+2}=B$ with $A\neq B$.
\end{itemize}
A block with one point is a \emph{singleton}; the other blocks are \emph{fat}.
\end{definition}

The path $P_4$ and the pentagon $C_5$ are self-complementary, so in the types $P_4$ and $C_5$ the roles of
$A$ and $B$ may be exchanged by relabelling the blocks: for $P_4$ the relabelling $1\mapsto2\mapsto4\mapsto3\mapsto1$
exchanges the path and its complement, and for $C_5$ the relabelling $i\mapsto 2i$ does so.

\begin{lemma}[structure]\label{lem:structure}
Every s.i.\ set with at least two points has a block partition of type $K_2$, $P_4$ or $C_5$
\textup{(}after relabelling the blocks\textup{)}.
\end{lemma}

\begin{proof}
The partition into singletons is a block partition. Take a block partition with the smallest possible
number $m$ of blocks and colour the pair $\{i,j\}$ of blocks by $D_{ij}$. Choosing one point in each of
three blocks shows that this colouring of $K_m$ has no rainbow and no monochromatic triangle.

Suppose that at least three colours occur. By Lemma~\ref{lem:gallai} some used colour $c$ has a
disconnected colour class; let $W$ be a component of $\Gamma_c$ with $\abs W\ge2$ (it exists since $c$ is
used). For $y\notin W$ and an edge $ww'$ of colour $c$ inside $W$, the edges $yw,yw'$ do not have colour
$c$ (else $y\in W$) and the triangle $yww'$ is not rainbow, so they have the same colour; by connectivity
$y$ has a single colour towards all of $W$. Hence replacing the blocks $B_i$, $i\in W$, by their union
gives a block partition with $m-\abs W+1$ blocks, and $2\le m-\abs W+1<m$ because $W\neq$ all vertices
($\Gamma_c$ is disconnected). This contradicts the minimality of $m$.

So at most two colours occur, and by Lemma~\ref{lem:twocol} $m\le5$. If $m=3$, the colours are
$D_{12}=c$, $D_{13}=D_{23}=c'$ up to relabelling, and $B_1\cup B_2,B_3$ is a block partition with two
blocks, a contradiction. If $m=4$ and one colour class is $C_4$, say $1-2-3-4-1$ (equivalently the other
is $2K_2$), then $B_1\cup B_3$, $B_2\cup B_4$ is a block partition with two blocks, a contradiction. Hence
$m=2$; or $m=4$ and the colour classes are a path and its complement (type $P_4$); or $m=5$ and they are a
pentagon and its complement (type $C_5$).
\end{proof}

\begin{remark}
The hypothesis ``no equilateral triangle'' enters only through the absence of monochromatic triangles in
the reduced colouring. Without it, the minimal number of blocks is unbounded, which is why isosceles sets
can be much larger. The proof of Lemma~\ref{lem:structure} is a geometric instance of the substitution
decomposition of Gallai colourings \cite{Gallai1967,CameronEdmonds1997,GSSS2010}. We verified
Lemmas~\ref{lem:twocol}--\ref{lem:structure} by exhaustive computer search over all colourings of $K_m$
with $m\le6$ and at most four colours (Section~\ref{sec:computations}).
\end{remark}

The following two observations are used throughout.

\begin{lemma}[cross distances]\label{lem:cross}
Let $S$ be s.i.\ with a block partition. Then every block is s.i.\ and centred, and for every block $B_i$
and every $j\ne i$ we have $D_{ij}^2\notin\Delta(B_i)$. In the types $P_4$ and $C_5$ every block has
another block at distance $A$ and another at distance $B$, so $A^2,B^2\notin\Delta(B_i)$ for all $i$.
\end{lemma}

\begin{proof}
Blocks are centred by Lemma~\ref{lem:orth}. If $x,x'\in B_i$ and $y\in B_j$ with $\abs{x-x'}=D_{ij}$, the
triangle $xx'y$ is equilateral. In type $P_4$ block $1$ has block $2$ at distance $A$ and block $3$ at
distance $B$, block $2$ has $1$ at $A$ and $4$ at $B$, and symmetrically for blocks $3,4$; in type $C_5$
block $i$ has $i\pm1$ at $A$ and $i\pm2$ at $B$.
\end{proof}

\begin{lemma}[gluing]\label{lem:glue}
Let $S=B_1\cup\dots\cup B_m$ be a partition into s.i.\ blocks with constant cross distances $D_{ij}$
forming a pattern of type $K_2$, $P_4$ or $C_5$. Then $S$ is s.i.\ if and only if
$D_{ij}^2\notin\Delta(B_i)$ for all $i\neq j$; for the types $P_4$ and $C_5$ this means
$A^2,B^2\notin\Delta(B_i)$ for every fat block $B_i$.
\end{lemma}

\begin{proof}
Necessity is Lemma~\ref{lem:cross}. Conversely, a triple inside one block is fine; a triple with two points
$x,x'$ in $B_i$ and one point in $B_j$ has distances $D_{ij},D_{ij},\abs{x-x'}$, two of which are equal and
the third different by hypothesis; and a triple meeting three blocks has its three distances given by a
triangle of the pattern, which in the types $P_4$ and $C_5$ receives both values $A\ne B$ because a path or
a pentagon and their complements are triangle-free.
\end{proof}

\section{Rigidity of the block patterns}\label{sec:rigid}

Throughout this section $S=B_1\cup\dots\cup B_m$ is a block partition of type $K_2$, $P_4$ or $C_5$, with
the notation $c_i,r_i,V_i,a_i=\dim B_i$ and $e=\dim\aff\{c_i\}$ of Lemma~\ref{lem:decomp}.

\begin{lemma}[the three types]\label{lem:types}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Type $K_2$: if $e=0$ and $S$ is centred, then $r_1=r_2=r_S>0$ and $D_{12}^2=2r_S^2$.
\item Type $P_4$: $e\ge1$; and if $S$ is centred, then $e\ge2$.
\item Type $C_5$: $e\ge2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Here $c_1=c_2=:c$, so Lemma~\ref{lem:decomp}(3) gives $z=c$ and $R^2=r_1^2=r_2^2$; $R=r_S>0$ since
$\abs S\ge2$, and $D_{12}^2=r_1^2+r_2^2$.

(b) If $e=0$ then $D_{ij}^2=r_i^2+r_j^2$; $D_{12}=D_{23}$ gives $r_1=r_3$, $D_{23}=D_{34}$ gives $r_2=r_4$,
and $D_{13}^2=2r_1^2=D_{24}^2=2r_2^2$ gives $r_1=r_2$, whence $A^2=D_{12}^2=2r_1^2=B^2$, a contradiction.
Let $S$ be centred with $e\le1$. The points $c_i$ and $z=c_S$ lie on a line (Lemma~\ref{lem:decomp}(3));
let $h_i$ be the coordinate of $c_i$ with origin $z$. Then $r_i^2=R^2-h_i^2$ and
$D_{ij}^2=2R^2-2h_ih_j$, so
\[
h_1h_2=h_2h_3=h_3h_4=:\alpha,\qquad h_1h_3=h_2h_4=h_1h_4=:\beta,\qquad \alpha\ne\beta.
\]
From $h_1h_3=h_1h_4$ we get $h_1=0$ or $h_3=h_4$; from $h_2h_4=h_1h_4$ we get $h_4=0$ or $h_1=h_2$. If $h_1=0$
or $h_4=0$, then $\alpha=\beta=0$. Otherwise $h_3=h_4$ and $h_1=h_2$, so $\alpha=h_1^2=h_1h_3=h_3^2$ forces
$h_1=h_3$ and $\beta=h_1h_3=\alpha$. Contradiction in all cases.

(c) Suppose $e\le1$; the $c_i$ lie on a line with coordinates $h_i$ (all equal if $e=0$). Put
$u_i=r_i^2+h_i^2$, so that $D_{ij}^2=u_i+u_j-2h_ih_j$. The two diagonals at $i+2$ give
$u_i-2h_ih_{i+2}=u_{i+4}-2h_{i+2}h_{i+4}$, that is, $u_{j+4}-u_j=2h_{j+2}(h_{j+4}-h_j)$ for all $j$; with
$j=i+2$ this reads $u_{i+1}-u_{i+2}=2h_{i+4}(h_{i+1}-h_{i+2})$. Therefore
\[
A^2-B^2=D_{i,i+1}^2-D_{i,i+2}^2=u_{i+1}-u_{i+2}-2h_i(h_{i+1}-h_{i+2})=2(h_{i+2}-h_{i+1})(h_i-h_{i-1})=2g_{i+1}g_{i-1},
\]
where $g_j=h_{j+1}-h_j$. So $g_jg_{j+2}=\kappa:=(A^2-B^2)/2\ne0$ for all $j$ modulo $5$. From
$g_jg_{j+2}=g_{j+2}g_{j+4}$ we get $g_j=g_{j+4}=g_{j-1}$ for all $j$, so all $g_j$ are equal; since
$\sum_jg_j=0$, all $g_j$ vanish and $\kappa=0$. Contradiction.
\end{proof}

\subsection{Five points with a cyclic distance pattern}

\begin{lemma}\label{lem:A}
Let $q_0,\dots,q_4$ be points of a Euclidean space with $\abs{q_i-q_{i+1}}=A>0$ and
$\abs{q_i-q_{i+2}}=B>0$ \textup{(}indices modulo $5$\textup{)}. Then the centroid $g$ is equidistant from
all $q_i$, and $\dim\aff\{q_0,\dots,q_4\}\in\{2,4\}$. If it is $2$, the $q_i$ are five distinct points of a
circle.
\end{lemma}

\begin{proof}
Put $x_i=q_i-g=\frac15\sum_k(q_i-q_k)$ and $D_{ij}=\abs{q_i-q_j}^2$. By \eqref{eq:polar},
$\ip{x_i}{x_j}=\frac1{25}\sum_{k,l}\frac12(D_{il}+D_{kj}-D_{ij}-D_{kl})$. Since $D_{i+1,j+1}=D_{ij}$, the Gram
matrix $M=(\ip{x_i}{x_j})$ satisfies $M_{i+1,j+1}=M_{ij}$; it is a symmetric circulant matrix, so
$M_{ij}=m_{j-i}$ with $m_k=m_{-k}$, and in particular $\abs{x_i}^2=m_0$ for all $i$. Let $C$ be the
adjacency matrix of the $5$-cycle; then $C^2-2I$ is the adjacency matrix of the pairs $\{i,i\pm2\}$ and
$M=m_0I+m_1C+m_2(C^2-2I)$. For $k=1,2$ the vectors $u_k=(\cos(2\pi jk/5))_j$ and $u'_k=(\sin(2\pi jk/5))_j$
satisfy $Cu_k=2\cos(2\pi k/5)u_k$ and $Cu'_k=2\cos(2\pi k/5)u'_k$, and $C\mathbf 1=2\cdot\mathbf1$. The
eigenvalues $2$, $2\cos 72^\circ$, $2\cos144^\circ$ are distinct and $\mathbf1,u_1,u_1',u_2,u_2'$ is a basis of
$\R^5$. As $M$ is a polynomial in $C$, it acts as a scalar on $\R\mathbf1$, on $\spn(u_1,u_1')$ and on
$\spn(u_2,u_2')$; and $M\mathbf1=0$ because $\sum_jx_j=0$. Hence $\operatorname{rank}M\in\{0,2,4\}$. But
$\operatorname{rank}M=\dim\spn\{x_i\}=\dim\aff\{q_i\}$, which is not $0$ because the $q_i$ are distinct. If
it is $2$, the $q_i$ are distinct points of a plane at the same distance $\sqrt{m_0}$ from $g$.
\end{proof}

\begin{lemma}[regular pentagons]\label{lem:regpent}
Five distinct points $q_0,\dots,q_4$ of a circle with $\abs{q_i-q_{i+1}}$ and $\abs{q_i-q_{i+2}}$
independent of $i$ are the vertices of a regular pentagon.
\end{lemma}

\begin{proof}
Let $o$ be the centre and $\theta\in(0,\pi]$ the central angle corresponding to the chord
$A=\abs{q_i-q_{i+1}}$. The points $q_{i+1}\ne q_{i-1}$ are points of the circle at distance $A$ from $q_i$,
so $\theta<\pi$ and $\{q_{i+1},q_{i-1}\}=\{\rho_\theta(q_i),\rho_{-\theta}(q_i)\}$, where $\rho_{\pm\theta}$ are
the rotations about $o$. If $q_1=\rho_\theta(q_0)$, then $q_2\in\{\rho_\theta(q_1),q_0\}$ and $q_2\ne q_0$, so
$q_2=\rho_\theta(q_1)$; inductively $q_i=\rho_\theta^i(q_0)$ (and similarly with $-\theta$). From $q_5=q_0$
we get $5\theta\in2\pi\Z$, and distinctness gives $\theta\in\{2\pi/5,4\pi/5\}$.
\end{proof}

\subsection{Pentagonal partitions}

\begin{lemma}\label{lem:B}
Let $B_0,\dots,B_4$ be a block partition of type $C_5$ with $e=2$.
\begin{enumerate}[label=\textup{(B\arabic*)}]
\item If four blocks are singletons, so is the fifth.
\item If exactly three blocks are singletons, then $S$ is not centred.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\Pi=\aff\{c_i\}$, a plane, and let $\varepsilon_0,\dots,\varepsilon_4$ be an orthonormal basis of an
auxiliary $\R^5$. Put $q_i=(c_i,r_i\varepsilon_i)\in\Pi\times\R^5$. Then
$\abs{q_i-q_j}^2=\abs{c_i-c_j}^2+r_i^2+r_j^2=D_{ij}^2$, so Lemma~\ref{lem:A} applies to $q_0,\dots,q_4$.

(B1) Say $B_1,\dots,B_4$ are singletons. All $q_i$ lie in the $3$-dimensional space $\Pi\times\R\varepsilon_0$,
so $\dim\aff\{q_i\}=2$ and the $q_i$ are concyclic. Then $q_1,q_2,q_3$ are not collinear and lie in
$\Pi\times0$, so $\aff\{q_i\}=\Pi\times0$ and $r_0=0$.

(B2) Let $B_i,B_j$ be the fat blocks. All $q_k$ lie in the $4$-dimensional space
$F=\Pi\times\R\varepsilon_i\times\R\varepsilon_j$. If $\dim\aff\{q_k\}=2$, the three singleton points are
non-collinear points of $\Pi\times0$, so $\aff\{q_k\}=\Pi\times 0$ and $r_i=0$, a contradiction. So
$\dim\aff\{q_k\}=4$: the $q_k$ are affinely independent and span $F$, and exactly one point of $F$ is
equidistant from them; by Lemma~\ref{lem:A} it is the centroid $g$, whose $\varepsilon_i$-coordinate is
$r_i/5\ne0$. If $S$ were centred, Lemma~\ref{lem:decomp}(3) would give $z\in\Pi$ with
$\abs{z-c_k}^2+r_k^2=R^2$ for all $k$, i.e.\ the point $(z,0)\in F$ would be equidistant from all $q_k$;
then $(z,0)=g$, a contradiction.
\end{proof}

\begin{example}\label{ex:B2}
The hypothesis ``centred'' in (B2) cannot be dropped. Let $c_3=(0,0)$,
$c_2=(-\tfrac1{\sqrt6},-\sqrt{5/6})$, $c_4=(\tfrac1{\sqrt6},-\sqrt{5/6})$ in the plane (so
$\abs{c_2-c_3}=\abs{c_3-c_4}=1$ and $\abs{c_2-c_4}^2=\tfrac23$), and
$c_0=(-\tfrac{\sqrt6}{12},-\tfrac{\sqrt{30}}{12})$, $c_1=(\tfrac{\sqrt6}{12},-\tfrac{\sqrt{30}}{12})$, with
$r_0^2=r_1^2=\tfrac5{12}$. Placing antipodal pairs $B_0,B_1$ of radius $r_0$ with centres $c_0,c_1$ in two new
orthogonal directions and singletons $B_k=\{c_k\}$ ($k=2,3,4$) gives a block partition of type $C_5$ with
$A^2=1$ and $B^2=\tfrac23$, and by Lemma~\ref{lem:glue} the resulting $7$-point set in $\R^4$ is s.i.\
(its squared distances are $1,\tfrac23,\tfrac53$). It is not centred: the circumradius of $c_2c_3c_4$ satisfies
$R^2=\tfrac3{10}<\tfrac5{12}=r_0^2$. A direct computation shows that, with three singletons
$c_2,c_3,c_4$ normalised by $A=1$, $\abs{c_2-c_4}^2=4\sigma$, the equations force $c_0,c_1$ to be mirror
images, $r_0=r_1$, and $96\sigma^3-88\sigma^2+18\sigma-1=(\sigma^2-\frac34\sigma+\frac1{16})(96\sigma-16)=0$;
the quadratic factor gives the regular pentagon ($r_0=0$) and $\sigma=\frac16$ gives this example.
\end{example}

\begin{lemma}[centred pentagonal partitions]\label{lem:R}
Let $X$ be a centred s.i.\ set with a block partition $B_0,\dots,B_4$ of type $C_5$ with $e=2$. Then all five
blocks have the same radius $\rho$; in particular they are all singletons or all fat. Moreover the centres
$c_i$ are the vertices of a regular pentagon of radius $t=\sqrt{r_X^2-\rho^2}>0$ centred at $c_X$.
\end{lemma}

\begin{proof}
Put the origin at $c_X$. By Lemma~\ref{lem:decomp}(3) the origin lies in the plane $\Pi=\aff\{c_i\}$ and
$\abs{c_i}^2+r_i^2=R^2$ for all $i$ ($R=r_X$). Hence $D_{ij}^2=r_i^2+r_j^2+\abs{c_i-c_j}^2=2R^2-2\ip{c_i}{c_j}$,
and
\[
\ip{c_i}{c_{i+1}}=\alpha:=R^2-A^2/2,\qquad \ip{c_i}{c_{i+2}}=\beta:=R^2-B^2/2,\qquad \alpha\ne\beta .
\]
(1) $c_i\ne0$, for otherwise $\alpha=\beta=0$.
(2) $c_i\ne c_j$ for $i\ne j$: some $k$ is adjacent in the $5$-cycle to exactly one of $i,j$ ($k=i+2$ if
$j=i+1$, and $k=i+3$ if $j=i+2$), and then $\ip{c_k}{c_i}\ne\ip{c_k}{c_j}$.
(3) Fix $i$, let $n=\abs{c_i}^2$, $u=c_i/\abs{c_i}$, and let $w$ be a unit vector of $\Pi$ orthogonal to $u$;
write $c_j=x_ju+y_jw$. Then $x_{i\pm1}=\alpha/\sqrt n$ and $x_{i\pm2}=\beta/\sqrt n$. The inner products
$\ip{c_{i+1}}{c_{i+2}}=\ip{c_{i-1}}{c_{i-2}}=\alpha$ and $\ip{c_{i+1}}{c_{i-2}}=\ip{c_{i-1}}{c_{i+2}}=\beta$ give
\[
y_{i+1}y_{i+2}=y_{i-1}y_{i-2}=\alpha-\alpha\beta/n,\qquad y_{i+1}y_{i-2}=y_{i-1}y_{i+2}=\beta-\alpha\beta/n .
\]
Adding and subtracting, $(y_{i+1}-y_{i-1})(y_{i+2}+y_{i-2})=0$ and $(y_{i+1}+y_{i-1})(y_{i+2}-y_{i-2})=0$.
By (2), $c_{i+1}\neq c_{i-1}$, and they have the same $x$-coordinate, so $y_{i+1}\ne y_{i-1}$ and
$y_{i+2}=-y_{i-2}$; likewise $y_{i+2}\ne y_{i-2}$, so $y_{i+1}=-y_{i-1}$. Hence $\abs{c_{i+1}}=\abs{c_{i-1}}$.
(4) Thus $\abs{c_j}=\abs{c_{j+2}}$ for all $j$; as $2$ generates $\Z/5$, all $\abs{c_j}$ are equal to some
$t$, $t>0$ by (1), and all $r_j^2=R^2-t^2$ are equal. Finally the $c_j$ are five distinct points of the
circle of radius $t$ about the origin in $\Pi$ with $\abs{c_j-c_{j+1}}^2=2t^2-2\alpha$ and
$\abs{c_j-c_{j+2}}^2=2t^2-2\beta$ independent of $j$, so they form a regular pentagon by
Lemma~\ref{lem:regpent}.
\end{proof}

Example~\ref{ex:B2} shows that the conclusion of Lemma~\ref{lem:R} fails for non-centred sets.

\subsection{Path partitions with collinear centres}

\begin{lemma}\label{lem:C}
A block partition of type $P_4$ with $e=1$ has at most two singleton blocks.
\end{lemma}

\begin{proof}
Suppose three blocks are singletons. The reversal $i\mapsto5-i$ preserves the type, so we may assume that
the remaining block $B$ (centre $c$, radius $r\ge0$) is $B_1$ or $B_2$. All centres lie on a line with a
coordinate $h$; singletons are their own centres.

If $B=B_1$: $\abs{p_2-p_3}=\abs{p_3-p_4}=A$ and $\abs{p_2-p_4}=B$, so the collinear point $p_3$ is the
midpoint of $p_2p_4$; take $p_3=0$, $p_4=A$, $p_2=-A$. Then $D_{13}=D_{14}$ gives
$r^2+h^2=r^2+(h-A)^2$, so $h=A/2$, and $D_{12}^2=r^2+(3A/2)^2>A^2$, a contradiction.

If $B=B_2$: $\abs{p_1-p_3}=\abs{p_1-p_4}=B$ and $\abs{p_3-p_4}=A$, so $p_1$ is the midpoint of $p_3p_4$ and
$B=A/2$; take $p_3=0$, $p_4=A$, $p_1=A/2$. Then $D_{12}=D_{23}$ gives $(h-A/2)^2=h^2$, so $h=A/4$, and
$D_{23}=A$ gives $r^2=15A^2/16$. Now $D_{24}^2=r^2+(3A/4)^2=3A^2/2\ne A^2/4=B^2$, a contradiction.
\end{proof}

The lemma includes the case where the fourth block is also a singleton; in particular four collinear points
are never s.i., as observed in Section~\ref{sec:prelim}.

\begin{lemma}[harmonic lemma]\label{lem:H}
Let $B_1,\dots,B_4$ be a block partition of type $P_4$ whose centres lie on a line and are not all equal.
Then $c_1\ne c_4$, and in the affine coordinate $h$ on that line with $h(c_1)=-1$, $h(c_4)=1$ there are
$\lambda\in\R\setminus\{0,1,-1\}$ and $\rho\ge0$ such that $h(c_2)=\lambda$, $h(c_3)=1/\lambda$ and, with radii
measured in the unit of $h$,
\begin{equation}\label{eq:path}
r_1^2=\rho,\quad r_2^2=\rho+(\lambda+1)(3-\lambda),\quad r_3^2=\rho+\frac{(\lambda+1)^2(2\lambda-1)}{\lambda^2},\quad
r_4^2=\rho+\frac{2(\lambda^2+1)}{\lambda}.
\end{equation}
Then $A^2=2\rho+4(\lambda+1)$ and $B^2=2\rho+2(\lambda+1)^2/\lambda$. In particular $\{c_1,c_4\}$ and
$\{c_2,c_3\}$ are pairs of harmonic conjugates.
\end{lemma}

\begin{proof}
Let $h_i=h(c_i)$ in some affine coordinate, $s_i=r_i^2$ and $u_i=s_i+h_i^2$, so
$D_{ij}^2=u_i+u_j-2h_ih_j$. The conditions $D_{12}=D_{23}$, $D_{23}=D_{34}$, $D_{13}=D_{14}$, $D_{24}=D_{14}$
read
\begin{align*}
&\text{(E1) } u_1-u_3=2h_2(h_1-h_3), && \text{(E2) } u_2-u_4=2h_3(h_2-h_4),\\
&\text{(E3) } u_3-u_4=2h_1(h_3-h_4), && \text{(E4) } u_2-u_1=2h_4(h_2-h_1).
\end{align*}
Since $(u_1-u_3)+(u_3-u_4)=(u_2-u_4)-(u_2-u_1)$, they imply
\begin{equation}\label{eq:Hrel}
(h_1+h_4)(h_2+h_3)=2(h_1h_4+h_2h_3).
\end{equation}
Moreover $A^2-B^2=D_{12}^2-D_{13}^2=(u_2-u_3)-2h_1(h_2-h_3)$ and $u_2-u_3=(u_2-u_4)-(u_3-u_4)$, so by
(E2), (E3)
\begin{equation}\label{eq:AB}
A^2-B^2=2(h_3-h_1)(h_2-h_4).
\end{equation}
Hence $h_1\ne h_3$ and $h_2\ne h_4$. If $h_1=h_4$, \eqref{eq:Hrel} becomes $(h_1-h_3)(h_2-h_1)=0$, so
$h_2=h_1=h_4$, contradicting $h_2\ne h_4$. So $h_1\ne h_4$ and we may normalise $h_1=-1$, $h_4=1$. Then
\eqref{eq:Hrel} reads $h_2h_3=1$: $h_2=\lambda$, $h_3=1/\lambda$ with $\lambda\neq0$, $\lambda\ne1$ (as
$h_2\ne h_4$) and $\lambda\ne-1$ (as $h_3\ne h_1$). Put $\rho=s_1$, so $u_1=\rho+1$. Then (E4) gives
$u_2=\rho+3+2\lambda$, i.e.\ $s_2=\rho+(\lambda+1)(3-\lambda)$; (E1) gives $u_3=\rho+3+2\lambda$, i.e.\
$s_3=\rho+(2\lambda^3+3\lambda^2-1)/\lambda^2=\rho+(\lambda+1)^2(2\lambda-1)/\lambda^2$; and (E3) gives
$u_4=u_3+2(1/\lambda-1)$, i.e.\ $s_4=\rho+2\lambda+2/\lambda$. The values of $A^2=D_{12}^2$ and
$B^2=D_{14}^2$ follow. Since \eqref{eq:Hrel} together with (E1), (E3), (E4) implies (E2), no further
condition arises. The cross-ratio of $(-1,1;\lambda,1/\lambda)$ is $-1$.
\end{proof}

Conversely, for every $\lambda\notin\{0,\pm1\}$ and $\rho\ge0$ with all four numbers in \eqref{eq:path}
non-negative, placing centred sets $B_i$ of radius $\sqrt{s_i}$ at $h=-1,\lambda,1/\lambda,1$ in orthogonal
position produces a block partition of type $P_4$; one checks directly that
\begin{align*}
D_{12}^2&=s_1+s_2+(\lambda+1)^2=2\rho+4(\lambda+1), & D_{13}^2&=s_1+s_3+(1+1/\lambda)^2=2\rho+2(\lambda+1)^2/\lambda,\\
D_{23}^2&=s_2+s_3+(\lambda-1/\lambda)^2=2\rho+4(\lambda+1), & D_{24}^2&=s_2+s_4+(\lambda-1)^2=2\rho+2(\lambda+1)^2/\lambda,\\
D_{34}^2&=s_3+s_4+(1-1/\lambda)^2=2\rho+4(\lambda+1), & D_{14}^2&=s_1+s_4+4=2\rho+2(\lambda+1)^2/\lambda,
\end{align*}
and $A^2-B^2=2(\lambda^2-1)/\lambda\ne0$. This is the \emph{path join} of Section~\ref{sec:constructions}.

\begin{definition}[the path configuration]\label{def:Q}
Let $X,Y$ be centred sets with at least two points. The \emph{path configuration} $Q(X,Y)$ is the set
$\{p_1,p_2\}\cup X\cup Y$, where $p_1,p_2$ lie on a line $L$ at coordinates $-1$ and $1$, $X$ has its centre
on $L$ at $-\frac13$ and radius $r_X$ with $r_X^2=\frac{20}9$, $Y$ has its centre on $L$ at $0$ and
$r_Y^2=\frac53$, and $L,\aff X,\aff Y$ are in orthogonal position.
\end{definition}

The cross distances of $Q(X,Y)$ are
\[
\begin{gathered}
\abs{p_1p_2}^2=4,\quad p_2X:\ \big(\tfrac43\big)^2+\tfrac{20}9=4,\quad XY:\ \tfrac19+\tfrac{20}9+\tfrac53=4,\\
p_1X:\ \tfrac49+\tfrac{20}9=\tfrac83,\quad p_1Y=p_2Y:\ 1+\tfrac53=\tfrac83,
\end{gathered}
\]
so $\{p_1\},\{p_2\},X,Y$ is a block partition of type $P_4$ along the path $p_1-p_2-X-Y$ with $A^2=4$, $B^2=\frac83$.
By Lemma~\ref{lem:glue}, $Q(X,Y)$ is s.i.\ if and only if $X,Y$ are s.i.\ and
\begin{equation}\label{eq:Qstar}
\tfrac95,\tfrac65\notin N(X)\quad\text{and}\quad\tfrac{12}5,\tfrac85\notin N(Y).
\end{equation}
Its dimension is $\dim X+\dim Y+1$. Up to the similarity of ratio $\frac12$ that maps the coordinate $h$
to $(h-1)/2$, it is the case $\lambda=3$, $\rho=0$ of the path join described after Lemma~\ref{lem:H}.

\begin{corollary}[two singletons]\label{cor:twosingle}
In the situation of Lemma~\ref{lem:H}, if exactly two blocks are singletons, then $S$ is similar to
$Q(X,Y)$, where $X,Y$ are the two fat blocks in a suitable order.
\end{corollary}

\begin{proof}
Let $s_i=s_j=0$ and the other two $s$ be positive. Using \eqref{eq:path}:
\begin{itemize}
\item $\{1,2\}$: $\rho=0$, $(\lambda+1)(3-\lambda)=0$, so $\lambda=3$: $h=(-1,3,\frac13,1)$, $s=(0,0,\frac{80}9,\frac{20}3)$.
\item $\{1,3\}$: $\rho=0$, $2\lambda-1=0$: $h=(-1,\frac12,2,1)$, $s=(0,\frac{15}4,0,5)$.
\item $\{1,4\}$: $\rho=0$ and $\lambda^2+1=0$: impossible.
\item $\{2,3\}$: $(\lambda+1)(3-\lambda)=(\lambda+1)^2(2\lambda-1)/\lambda^2$ gives $(\lambda-1)(\lambda^2+1)=0$: impossible.
\item $\{2,4\}$: $(\lambda+1)(3-\lambda)=2(\lambda^2+1)/\lambda$ gives $(\lambda-1)^2(\lambda+2)=0$, so $\lambda=-2$, $\rho=5$:
$h=(-1,-2,-\frac12,1)$, $s=(5,0,\frac{15}4,0)$.
\item $\{3,4\}$: $(\lambda+1)^2(2\lambda-1)=2\lambda(\lambda^2+1)$ gives $(3\lambda+1)(\lambda-1)=0$, so $\lambda=-\frac13$,
$\rho=\frac{20}3$: $h=(-1,-\frac13,-3,1)$, $s=(\frac{20}3,\frac{80}9,0,0)$.
\end{itemize}
In each of the four possible cases let $p,q$ be the singletons, $m$ their midpoint and $2\ell$ their
distance. One fat block is centred at $m$ with radius$^2$ $\frac53\ell^2$ and the other on the line $pq$
at distance $\ell/3$ from $m$ with radius$^2$ $\frac{20}9\ell^2$: for $\{1,2\}$, $m=1$, $\ell=2$, $B_4$ at $1$
with $\frac{20}3$ and $B_3$ at $\frac13$ with $\frac{80}9$; for $\{1,3\}$, $m=\frac12$, $\ell=\frac32$, $B_2$ at
$\frac12$ with $\frac{15}4$ and $B_4$ at $1$ with $5$; for $\{2,4\}$, $m=-\frac12$, $\ell=\frac32$, $B_3$ at
$-\frac12$ with $\frac{15}4$ and $B_1$ at $-1$ with $5$; for $\{3,4\}$, $m=-1$, $\ell=2$, $B_1$ at $-1$ with
$\frac{20}3$ and $B_2$ at $-\frac13$ with $\frac{80}9$. By Lemma~\ref{lem:decomp} the line and the flats are in
orthogonal position, so scaling $\ell$ to $1$ gives $Q(X,Y)$.
\end{proof}

\begin{remark}
The four solutions in the proof are one configuration seen through the four symmetries of the
self-complementary path (the map $1\mapsto2\mapsto4\mapsto3\mapsto1$ exchanges $A$ and $B$); the pairs
$\{1,4\}$ and $\{2,3\}$ form the other orbit, and for them there is no solution.
\end{remark}

\section{Upper bounds and the deficit calculus}\label{sec:upper}

\subsection{The linear bounds}

\begin{proposition}\label{prop:P7}
Let $X$ be a centred s.i.\ set with $n$ points and dimension $a$.
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item $n\le \frac{9a}{4}+1$;
\item if $n\ge2$ and $X$ is right-free, then $n\le\frac{9a}{4}+\frac12$.
\end{enumerate}
\end{proposition}

\begin{proof}
Induction on $n$. For $n=1$ we have $1\le1$. Let $n\ge2$ and take a block partition of type $K_2$, $P_4$ or
$C_5$ (Lemma~\ref{lem:structure}). The blocks are s.i., centred (Lemma~\ref{lem:orth}) and smaller than $X$;
let $n_i,a_i$ be their sizes and dimensions, so $n=\sum n_i$ and $a=\sum a_i+e$ (Lemma~\ref{lem:decomp}). By
induction $n_i\le \frac94a_i+1$.
\begin{itemize}
\item $K_2$, $e=1$: $n\le\frac94(a-1)+2=\frac94a-\frac14$.
\item $K_2$, $e=0$: by Lemma~\ref{lem:types}(a) both blocks have radius $r_X>0$, hence at least two points,
and $D_{12}^2=2r_X^2$. By Lemma~\ref{lem:cross}, $2r_X^2\notin\Delta(B_i)$, i.e.\ both blocks are right-free,
and by (P2) for the blocks $n\le\frac94a_1+\frac94a_2+1=\frac94a+1$. Moreover $X$ is not right-free (pairs
across the blocks subtend a right angle), so (P2) is not claimed for $X$.
\item $P_4$: $e\ge2$ by Lemma~\ref{lem:types}(b), so $n\le\frac94(a-2)+4=\frac94a-\frac12$.
\item $C_5$: $e\ge2$ by Lemma~\ref{lem:types}(c), so $n\le\frac94(a-2)+5=\frac94a+\frac12$.
\end{itemize}
In every case (P1) holds, and (P2) holds in every case in which $X$ can be right-free.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Part (b) is Proposition~\ref{prop:P7}, since a set on a sphere is centred. For (a) let $S$ be s.i.\ with
$n\ge2$ points and dimension $a$, and take a block partition of type $K_2$, $P_4$ or $C_5$. All blocks are
centred s.i.\ sets, so $n_i\le\frac94a_i+1$. For type $K_2$, $n\le\frac94(a-e)+2\le\frac94a+2$; for type $P_4$
we have $e\ge1$ and $n\le\frac94(a-1)+4=\frac94a+\frac74$; for type $C_5$, $e\ge2$ and $n\le\frac94a+\frac12$.
A set in $\R^d$ has $a\le d$.
\end{proof}

The proof shows that only partitions of type $K_2$ with $e=0$ can reach $\frac94a+2$, i.e.\ two concentric
blocks in orthogonal flats (one of which may be the common centre). The constants $1$ and $\frac12$ in
Proposition~\ref{prop:P7} are exactly balanced: a pentagonal partition loses $2\cdot\frac94-5+1=\frac12$
relative to (P1), while a concentric join of two right-free blocks gains back $\frac12+\frac12$.

\subsection{Deficits}

\begin{definition}
For a centred s.i.\ set $X$ of dimension $a$ with $n$ points put $\delta(X)=\frac94a+1-n$; for an arbitrary
s.i.\ set $S$ of dimension $d$ with $n$ points put $\Def(S)=\frac94d+2-n$.
\end{definition}

By Theorem~\ref{thm:A}, $\delta\ge0$ and $\Def\ge0$, and $\delta(X)\ge\frac12$ if $X$ is right-free with at
least two points. Since $n$ is an integer,
\begin{equation}\label{eq:mod1}
\delta(X)\equiv \tfrac{a}{4}\pmod 1,\qquad \Def(S)\equiv\tfrac d4\pmod1.
\end{equation}
A single point has $\delta=0$, a pair of points has $\delta=\frac54$, and a regular pentagon has $\delta=\frac12$.

\begin{lemma}[deficit table]\label{lem:deficits}
Let a centred s.i.\ set $X$ \textup{(}resp.\ an arbitrary s.i.\ set $S$\textup{)} have a block partition with
block deficits $\delta_1,\delta_2,\dots$. Then $\delta(X)$ and $\Def(S)$ are given by Table~\ref{tab:deficits}.
\end{lemma}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lp{0.42\textwidth}p{0.36\textwidth}}
\toprule
type & centred $X$: $\delta(X)=$ & arbitrary $S$: $\Def(S)=$\\
\midrule
$K_2$, $e=0$ & $\delta_1+\delta_2-1$ \ (both blocks right-free; $X$ not right-free) & $\delta_1+\delta_2$\\
$K_2$, $e=1$ & $\frac54+\delta_1+\delta_2$ & $\frac94+\delta_1+\delta_2$\\
$P_4$ & $\frac94e-3+\sum\delta_i\ \ge\frac32+\sum\delta_i$ \ ($e\ge2$) & $\frac94e-2+\sum\delta_i$; $=\frac14+\sum\delta_i$ if $e=1$, $\ge\frac52$ if $e\ge2$\\
$C_5$ & $\frac94e-4+\sum\delta_i$; $=\frac12+\sum\delta_i$ if $e=2$, $\ge\frac{11}4$ if $e\ge3$ & $\frac94e-3+\sum\delta_i\ \ge\frac32$\\
\bottomrule
\end{tabular}
\caption{The deficit calculus (Lemma~\ref{lem:deficits}).}
\label{tab:deficits}
\end{table}

\begin{proof}
Substitute $n=\sum n_i$ with $n_i=\frac94a_i+1-\delta_i$ and $a$ (or $d$) $=\sum a_i+e$. For a centred set
with $m$ blocks this gives $\delta(X)=\frac94e+1-m+\sum\delta_i$, and for an arbitrary set
$\Def(S)=\frac94e+2-m+\sum\delta_i$. The restrictions on $e$ are those of Lemma~\ref{lem:types}; a partition
of type $K_2$ has $e\le1$. In the line $K_2$, $e=0$ for centred sets, Lemma~\ref{lem:types}(a) and
Lemma~\ref{lem:cross} show that both blocks are right-free with radius $r_X$, and $X$ is not right-free.
The bounds use $\sum\delta_i\ge0$.
\end{proof}

\subsection{Sets of small deficit}

The following lemma is the arithmetic heart of the paper. It is where the period $20$ appears.

\begin{lemma}\label{lem:S}
Let $X$ be a centred s.i.\ set of dimension $a$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\delta(X)\le\frac34$, then one of the following holds: $\delta=0$ and \textup{(}$a=0$ or $a\equiv4\pmod{20}$\textup{)};
$\delta=\frac12$ and $a\equiv2\pmod{20}$; $\delta=\frac34$ and $a\equiv3,7$ or $11\pmod{20}$. In particular
$\delta=\frac14$ never occurs.
\item If $X$ is right-free with at least two points and $\delta(X)\le\frac54$, then one of the following holds:
$\delta=\frac12$ and $a\equiv2$; $\delta=1$, $a\equiv0$ and $a\ge20$; $\delta=\frac54$ and $a\equiv1,5$ or
$9\pmod{20}$. In particular a right-free set never has $\delta=\frac34$.
\end{enumerate}
\end{lemma}

\begin{proof}
Induction on $\abs X$; a single point satisfies (i). Let $\abs X\ge2$ and take a block partition of type
$K_2$, $P_4$ or $C_5$; the blocks are smaller centred s.i.\ sets, so (i) and (ii) hold for them.

(ii) Let $X$ be right-free with $\delta\le\frac54$. By Table~\ref{tab:deficits}, $K_2$ with $e=0$ is excluded
($X$ would not be right-free), $P_4$ has $\delta\ge\frac32$, and $C_5$ with $e\ge3$ has $\delta\ge\frac{11}4$.
\begin{itemize}
\item $K_2$, $e=1$: $\delta=\frac54+\delta_1+\delta_2$, so $\delta=\frac54$ and $\delta_1=\delta_2=0$; by (i) each
$a_i$ is $0$ or $\equiv4\pmod{20}$, so $a=1+a_1+a_2\equiv1,5$ or $9$.
\item $C_5$, $e=2$: by Lemma~\ref{lem:R} either all blocks are singletons (then $a=2$ and $\delta=\frac12$) or all
are fat with $\sum\delta_i=\delta-\frac12\le\frac34$. By (i) no block has $\delta_i=\frac14$, so the multiset of
the $\delta_i$ is $\{0,0,0,0,0\}$, $\{\frac12,0,0,0,0\}$ or $\{\frac34,0,0,0,0\}$, and fat blocks with $\delta_i=0$
have $a_i\equiv4$. So $a=2+\sum a_i$ is $\equiv2+20\equiv2$ (with $\delta=\frac12$), or $\equiv2+2+16\equiv0$ with
$a\ge20$ (with $\delta=1$), or $\equiv2+\{3,7,11\}+16\equiv\{1,5,9\}$ (with $\delta=\frac54$).
\end{itemize}

(i) Let $\delta\le\frac34$. By Table~\ref{tab:deficits}, $K_2$ with $e=1$, $P_4$, and $C_5$ with $e\ge3$ are
excluded.
\begin{itemize}
\item $K_2$, $e=0$: both blocks are right-free and $\delta=(\delta_1-\frac12)+(\delta_2-\frac12)$ with
$\delta_i-\frac12\ge0$, so $\delta_i\le\frac54$ and (ii) applies: $\delta_i-\frac12\in\{0,\frac12,\frac34\}$. The
pairs with sum at most $\frac34$ are, up to order, $(0,0)$, $(0,\frac12)$ and $(0,\frac34)$. So $\delta=0$ and
$a\equiv2+2=4$; or $\delta=\frac12$ and $a\equiv2+0=2$; or $\delta=\frac34$ and $a\equiv2+\{1,5,9\}=\{3,7,11\}$.
\item $C_5$, $e=2$: $\delta=\frac12+\sum\delta_i$. By Lemma~\ref{lem:R} either all blocks are singletons ($a=2$,
$\delta=\frac12$), or all are fat with $\sum\delta_i\le\frac14$; since no block has deficit $\frac14$, all
$\delta_i=0$, all $a_i\equiv4$, $a\equiv2$ and $\delta=\frac12$.\qedhere
\end{itemize}
\end{proof}

\begin{remark}
The appearance of $20$ can be read off from the proof: the arithmetic of deficits is modulo $1$ with step
$\frac14$ per dimension, and the pentagonal pattern adds $2$ dimensions to five blocks; a block of deficit
$0$ has dimension $\equiv4\pmod{20}$ because $\frac94\cdot4+1=10=2\cdot5$ is the size of two orthogonal
pentagons, and each pentagonal join multiplies the number of blocks by five.
\end{remark}

\subsection{The upper bounds in Theorems~\ref{thm:B} and~\ref{thm:C}}

\begin{proposition}\label{prop:U}
If $S$ is an s.i.\ set of dimension $d\ge1$ with $\Def(S)<1$, then $d\bmod 20\in G$.
\end{proposition}

\begin{proof}
Here $\abs S\ge2$; take a block partition. By Table~\ref{tab:deficits} only $K_2$ with $e=0$ and $P_4$ with
$e=1$ can have $\Def<1$.
\begin{itemize}
\item $K_2$, $e=0$: $\delta_1+\delta_2<1$. By Lemma~\ref{lem:S}(i), up to order $(\delta_1,\delta_2)$ is $(0,0)$,
$(0,\frac12)$ or $(0,\frac34)$, and the blocks are not both singletons (their centres coincide). So
$d=a_1+a_2$ is $\equiv4$ or $8$; or $\equiv\{0,4\}+2$, i.e.\ $2$ or $6$; or $\equiv\{0,4\}+\{3,7,11\}$,
i.e.\ $3,7,11$ or $15\pmod{20}$.
\item $P_4$, $e=1$: $\sum\delta_i<\frac34$, so by Lemma~\ref{lem:S}(i) the $\delta_i$ are $(0,0,0,0)$ or
$(\frac12,0,0,0)$ up to order. By Lemma~\ref{lem:C} at most two blocks are singletons. In the first case
$j\ge2$ blocks are fat with $a_i\equiv4$, and $d=1+\sum a_i\equiv1+4j$, i.e.\ $9$, $13$ or $17$. In the
second case the block with deficit $\frac12$ has $a_i\equiv2$ and at least one other block is fat, so
$d\equiv1+2+4j'$ with $j'\in\{1,2,3\}$, i.e.\ $7$, $11$ or $15$.\qedhere
\end{itemize}
\end{proof}

\begin{proof}[Proof of the upper bounds in Theorems~\ref{thm:B} and~\ref{thm:C}]
Let $S\subset\R^d$ be s.i. If $\dim S=d'<d$, then by Theorem~\ref{thm:A},
$\abs S\le\lfloor 9d'/4\rfloor+2\le\lfloor9(d-1)/4\rfloor+2\le\lfloor 9d/4\rfloor$. If $\dim S=d$, then
$\abs S=\frac94d+2-\Def(S)$ with $\Def(S)\ge0$, which is the bound $\lfloor9d/4\rfloor+2$; if
$d\bmod20\notin G$ then $\Def(S)\ge1$ by Proposition~\ref{prop:U}, so $\abs S\le\lfloor9d/4\rfloor+1$.

For spherical sets, $c(a)\le\lfloor\frac94a+1\rfloor$ is Proposition~\ref{prop:P7}. Equality means
$\delta<1$, i.e.\ $\delta\le\frac34$ by \eqref{eq:mod1}, and Lemma~\ref{lem:S}(i) gives $a\bmod20\in\{2,3,4,7,11\}$
(as $a\ge1$). For the other residues $\delta\ge1$, so $c(a)\le\lfloor9a/4\rfloor$.
\end{proof}

\begin{remark}\label{rem:centredDP}
One can push the bookkeeping further by computer. Iterating Table~\ref{tab:deficits} together with
Lemmas~\ref{lem:types}, \ref{lem:C} and \ref{lem:R} over all dimensions $a\le120$ (in units of $\frac14$) one
finds that, for centred sets, the deficits allowed by these lemmas have minimum
$1,\frac54,\frac12,\frac34,0,\frac54,\frac32,\frac34,1,\frac54,\frac32,\frac34,1,\frac94,\frac32,\frac74,1,\frac94,\frac32,\frac74$ for
$a\equiv0,1,\dots,19\pmod{20}$. Since the program only encodes Table~\ref{tab:deficits} and
Lemmas~\ref{lem:types}, \ref{lem:R} and~\ref{lem:S}, its output is a valid lower bound for the deficit of
every centred s.i.\ set of dimension $a\le120$. For $a\equiv13,17$ this gives $c(a)\le\lfloor9a/4\rfloor-1$ for
$a\le120$, which together with Theorem~\ref{thm:C} yields $c(a)=\lfloor9a/4\rfloor-1$ in this range. For
$a\equiv8,12,15,16$ the computed lower bound for $\delta$ is smaller by one than the deficit of our constructions;
the bookkeeping allows, for instance, centred sets with a block partition of type $P_4$ with $e=2$, and we do
not know whether such sets exist (Problem~\ref{prob:centred}). For arbitrary sets the same computation
reproduces exactly the minimal deficits $\Def$ predicted by Theorem~\ref{thm:B} for all $d\le200$
(Section~\ref{sec:computations}).
\end{remark}

\section{Constructions and the exact maximum}\label{sec:constructions}

All sets in this section are assembled from centred blocks placed in orthogonal position
(Section~\ref{sec:prelim}); by Lemma~\ref{lem:decomp} the dimension of the union is the sum of the
dimensions of the blocks plus the dimension of the configuration of centres, and by Lemma~\ref{lem:glue}
the union is s.i.\ as soon as the blocks are s.i.\ and the cross distances avoid the inner distances.

\subsection{Five operations}

\begin{construction}[equal concentric join $(J)$]\label{con:J}
Let $X,X'$ be right-free centred s.i.\ sets with at least two points, with the same centre $o$ and the
same radius $R$, lying in flats through $o$ with orthogonal direction spaces. Then $(J)(X,X')=X\cup X'$ is
s.i., centred at $o$ with radius $R$, not right-free, of dimension $\dim X+\dim X'$, and
\[
N\big((J)(X,X')\big)=N(X)\cup N(X')\cup\{2\}.
\]
\end{construction}

\begin{proof}
All cross distances equal $\sqrt2R$ by Pythagoras, and $2R^2\notin\Delta(X)\cup\Delta(X')$ because $X,X'$
are right-free; apply Lemma~\ref{lem:glue}. Every point is at distance $R$ from $o\in\aff(X\cup X')$.
\end{proof}

\begin{construction}[pentagonal join $(C)$]\label{con:C}
Let $Y_0,\dots,Y_4$ be centred s.i.\ sets with at least two points and common radius $\rho$. Let $\Pi$ be a
plane with centre $o$, let $c_i=o+t(\cos\frac{2\pi i}5,\sin\frac{2\pi i}5)$ in $\Pi$ ($t>0$), and place $Y_i$
with centre $c_i$ so that the direction spaces of the $\aff Y_i$ and of $\Pi$ are mutually orthogonal. Put
$X=(C)(Y_0,\dots,Y_4;t)=Y_0\cup\dots\cup Y_4$. Then the cross distances are
\[
\abs{x-y}^2=2\rho^2+\kappa_1t^2\ (y\in Y_{i\pm1}),\qquad \abs{x-y}^2=2\rho^2+\kappa_2t^2\ (y\in Y_{i\pm2})\qquad(x\in Y_i),
\]
$X$ is centred at $o$ with $r_X^2=\rho^2+t^2$, $\dim X=\sum\dim Y_i+2$, $\abs X=\sum\abs{Y_i}$, and
\begin{equation}\label{eq:NC}
N(X)=\Big\{\frac{\nu\rho^2}{\rho^2+t^2}:\nu\in\bigcup_iN(Y_i)\Big\}\cup\Big\{\frac{2\rho^2+\kappa_1t^2}{\rho^2+t^2},\frac{2\rho^2+\kappa_2t^2}{\rho^2+t^2}\Big\}.
\end{equation}
$X$ is s.i.\ iff $2\rho^2+\kappa_jt^2\notin\bigcup\Delta(Y_i)$ for $j=1,2$; if so, $X$ is right-free iff
$2\rho^2+2t^2\notin\bigcup\Delta(Y_i)$, and $1\notin N(X)$ iff $\rho^2+t^2\notin\bigcup\Delta(Y_i)$.
\end{construction}

\begin{proof}
By Lemma~\ref{lem:decomp}(2), $\abs{x-y}^2=2\rho^2+\abs{c_i-c_j}^2$, and $\abs{c_i-c_j}^2$ is $\kappa_1t^2$ or
$\kappa_2t^2$. Since $\kappa_1\ne\kappa_2$ the cross distances form a pattern of type $C_5$, and
Lemma~\ref{lem:glue} gives the s.i.\ criterion. Every point of $Y_i$ is at squared distance $t^2+\rho^2$ from
$o$ because $o-c_i$ is orthogonal to the flat of $Y_i$. The dimension is Lemma~\ref{lem:decomp}(1). The
cross values differ from $2r_X^2=2\rho^2+2t^2$ because $\kappa_j\ne2$, and from $r_X^2=\rho^2+t^2$ because
$\kappa_j>1$.
\end{proof}

\begin{construction}[concentric join $(K)$ and adding the centre]\label{con:K}
Let $Y,Z$ be centred s.i.\ sets with the same centre $o$, in flats through $o$ with orthogonal direction
spaces. All cross distances equal $\sqrt{r_Y^2+r_Z^2}$, so $(K)(Y,Z)=Y\cup Z$ is s.i.\ iff
$r_Y^2+r_Z^2\notin\Delta(Y)\cup\Delta(Z)$; its dimension is $\dim Y+\dim Z$. If $Z=\{o\}$ the condition is
$1\notin N(Y)$. If both sets have at least two points, the condition holds after replacing $Z$ by $sZ$ for
all but finitely many $s>0$: each equation $r_Y^2+s^2r_Z^2=\delta$ ($\delta\in\Delta(Y)$) and
$r_Y^2+s^2r_Z^2=s^2\delta'$ ($\delta'\in\Delta(Z)$) has at most one solution $s^2>0$.
\end{construction}

\begin{construction}[offset join $(V)$]\label{con:V}
Let $Y,Z$ be centred sets whose centres are at distance $t>0$ on a line orthogonal to both flats, in
orthogonal position. All cross distances equal $D$ with $D^2=r_Y^2+r_Z^2+t^2$, so $(V)(Y,Z;t)=Y\cup Z$ is
s.i.\ iff $Y,Z$ are s.i.\ and $D^2\notin\Delta(Y)\cup\Delta(Z)$; it is centred by Lemma~\ref{lem:decomp}(3),
of dimension $\dim Y+\dim Z+1$. Two cases are used.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Z$ a single point, $r_Y=r$: the circumcentre lies on the line at distance $h=(t^2-r^2)/(2t)$ from $c_Y$
towards the point, the circumradius is $R=(t^2+r^2)/(2t)$, and
\[
N=\Big\{\frac{4\nu t^2r^2}{(t^2+r^2)^2}:\nu\in N(Y)\Big\}\cup\Big\{\frac{4t^2}{t^2+r^2}\Big\}.
\]
\item $r_Y=r_Z=r$: the circumcentre is the midpoint of the centres, $R^2=r^2+t^2/4$, and
\[
N=\Big\{\frac{4\nu r^2}{4r^2+t^2}:\nu\in N(Y)\cup N(Z)\Big\}\cup\Big\{\frac{4(2r^2+t^2)}{4r^2+t^2}\Big\}.
\]
\end{enumerate}
\end{construction}

\begin{proof}
(i) The point $z$ at coordinate $h$ satisfies $h^2+r^2=(t-h)^2$ iff $h=(t^2-r^2)/(2t)$, and then
$R^2=(t-h)^2=\big((t^2+r^2)/(2t)\big)^2$. Divide $\Delta(Y)=r^2N(Y)$ and $D^2=r^2+t^2$ by $R^2$. (ii) is similar,
with $z$ the midpoint.
\end{proof}

\begin{construction}[path join $(P)$]\label{con:P}
Let $\lambda\in\R\setminus\{0,\pm1\}$ and $\rho\ge0$ be such that the numbers $s_1,\dots,s_4$ of
\eqref{eq:path} are non-negative, and let $B_i$ be centred s.i.\ sets with $r_i^2=s_i$ (a single point if
$s_i=0$), with centres at $h=-1,\lambda,1/\lambda,1$ on a line, in orthogonal position. Then
$\Pi(\lambda,\rho;B_1,\dots,B_4)=B_1\cup\dots\cup B_4$ has a block partition of type $P_4$ with
$A^2=2\rho+4(\lambda+1)$, $B^2=2\rho+2(\lambda+1)^2/\lambda$ (computation after Lemma~\ref{lem:H}); it is s.i.\
iff $A^2/s_i,B^2/s_i\notin N(B_i)$ for every fat block, and its dimension is $\sum\dim B_i+1$.
\end{construction}

Three instances will be used:
\begin{itemize}
\item[$(\Pi_2)$] $\lambda=3$, $\rho=0$: $s=(0,0,\frac{80}9,\frac{20}3)$; this is $Q(B_3,B_4)$ of Definition~\ref{def:Q} up to
similarity, and the condition is \eqref{eq:Qstar}.
\item[$(\Pi_3)$] $\rho=0$, $\frac12<\lambda<3$, $\lambda\ne1$: $s_1=0$ and $s_2,s_3,s_4>0$. The six ratios are
\begin{equation}\label{eq:P3ratios}
\begin{gathered}
\frac{A^2}{s_2}=\frac4{3-\lambda},\ \frac{B^2}{s_2}=\frac{2(\lambda+1)}{\lambda(3-\lambda)},\ \frac{A^2}{s_3}=\frac{4\lambda^2}{(\lambda+1)(2\lambda-1)},\\
\frac{B^2}{s_3}=\frac{2\lambda}{2\lambda-1},\ \frac{A^2}{s_4}=\frac{2\lambda(\lambda+1)}{\lambda^2+1},\ \frac{B^2}{s_4}=\frac{(\lambda+1)^2}{\lambda^2+1},
\end{gathered}
\end{equation}
non-constant rational functions of $\lambda$.
\item[$(\Pi_4)$] $\lambda=2$, $\rho>0$: $s=(\rho,\rho+3,\rho+\frac{27}4,\rho+5)$, $A^2=2\rho+12$, $B^2=2\rho+9$. For fixed $\nu$,
the equation $A^2=\nu s_i$ reads $(2-\nu)\rho=\nu(s_i-\rho)-12$; for $\nu=2$ it would require
$2(s_i-\rho)=12$, but $2(s_i-\rho)\in\{0,6,\frac{27}2,10\}$. Similarly for $B^2$, since $9\notin\{0,6,\frac{27}2,10\}$. So
each equation has at most one solution $\rho$.
\end{itemize}

\subsection{Genericity}

\begin{definition}
A family $X(t)$ of centred sets, $t$ in an open interval, is \emph{flexible} if
$N(X(t))=F\cup\{\nu_1(t),\dots,\nu_m(t)\}$ with a fixed finite set $F$ (the \emph{fixed part}) and
non-constant rational functions $\nu_j$.
\end{definition}

If $X(t)$ is flexible and $E$ is a finite set disjoint from $F$, then $N(X(t))\cap E=\emptyset$ for all but
finitely many $t$. By \eqref{eq:NC} and Construction~\ref{con:V}, the families $(C)(Y_0,\dots,Y_4;t)$,
$(V)(Y,\{\mathrm{pt}\};t)$ and $(V)(Y,Z;t)$ (equal radii) with fixed ingredients are flexible with $F=\emptyset$:
the functions $\nu\rho^2/(\rho^2+t^2)$ are non-constant since $\nu>0$, and $(2\rho^2+\kappa_jt^2)/(\rho^2+t^2)$ is
non-constant since $\kappa_j\neq2$. For all but finitely many $t$ these sets are s.i., right-free
($2\notin N$) and admit their centre ($1\notin N$): each condition excludes finitely many $t$ (for the cross
values of $(C)$ we use that $2\rho^2+\kappa_jt^2$ is never $2(\rho^2+t^2)$ or $\rho^2+t^2$). If $X(t)$ is
flexible with fixed part $F$ and right-free, then $(J)(X(t),\Pent)$ (with the pentagon scaled to the radius
of $X(t)$) is flexible with fixed part $F\cup\{\kappa_1,\kappa_2,2\}$, and $(J)(X(t),\Tw)$ with fixed part
$F\cup\{4,2\}$.

\subsection{Building blocks}

Let $\Tw$ be a pair of points, $\Pent$ a regular pentagon, $\PT=(J)(\Pent,\Tw)$ the pentagon with the two
poles of its circumsphere, and $\PP=(J)(\Pent,\Pent)$. Then
\[
N(\Tw)=\{4\},\quad N(\Pent)=\{\kappa_1,\kappa_2\},\quad N(\PT)=\{\kappa_1,\kappa_2,2,4\},\quad N(\PP)=\{\kappa_1,\kappa_2,2\}.
\]
Define, recursively for $k\ge0$ (the parameter of the last $(C)$ or $(V)$ step being chosen generic, the
earlier ones being fixed), the families in Table~\ref{tab:blocks}.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{llccl}
\toprule
name & definition & dimension & size & properties\\
\midrule
$F_0$ & $\Pent$ & $2$ & $5$ & right-free, $1\notin N$\\
$N_0$ & $\PP$ & $4$ & $10$ & $1\notin N$\\
$F_k$, $k\ge1$ & $(C)(N_{k-1},\PP,\PP,\PP,\PP;t)$ & $20k+2$ & $45k+5$ & flexible, right-free, $1\notin N$\\
$N_k$, $k\ge1$ & $(J)(F_k,\Pent)$ & $20k+4$ & $45k+10$ & flexible, fixed part $\{\kappa_1,\kappa_2,2\}$, $1\notin N$\\
$H_k$, $k\ge1$ & $(C)(F_{k-1},\PP,\PP,\PP,\PP;t)$ & $20k$ & $45k$ & flexible, right-free, $1\notin N$\\
$Z3_k$ & $(J)(F_k,\Tw)$ & $20k+3$ & $45k+7$ & $N=N(F_k)\cup\{4,2\}$, $1\notin N$\\
$R5_k$ & $(V)(N_k,\mathrm{pt};t)$ & $20k+5$ & $45k+11$ & flexible, right-free\\
$Z7_k$ & $(J)(\Pent,R5_k)$ & $20k+7$ & $45k+16$ & flexible, fixed part $\{\kappa_1,\kappa_2,2\}$\\
$R9_k$ & $(V)(N_k,\PP;t)$, equal radii & $20k+9$ & $45k+20$ & flexible, right-free\\
$Z11_k$ & $(J)(\Pent,R9_k)$ & $20k+11$ & $45k+25$ & flexible, fixed part $\{\kappa_1,\kappa_2,2\}$\\
\bottomrule
\end{tabular}
\caption{Building blocks. All are centred s.i.\ sets. Sizes: $\abs{F_k}=\abs{N_{k-1}}+40$, $\abs{N_k}=\abs{F_k}+5$,
$\abs{H_k}=\abs{F_{k-1}}+40$.}
\label{tab:blocks}
\end{table}

The properties listed follow from Constructions~\ref{con:J}--\ref{con:V} and the genericity discussion. For
instance $F_k$ is s.i.\ for generic $t$ because the two cross values $2\rho^2+\kappa_jt^2$ must avoid the finite
set $\Delta(N_{k-1})\cup\Delta(\PP)$; it is right-free and $1\notin N(F_k)$ for generic $t$; and $N_k$ is s.i.\
because both $F_k$ and $\Pent$ are right-free.

\subsection{The extremal sets}

\begin{theorem}\label{thm:lower}
For every $d\ge1$ there is an s.i.\ set in $\R^d$ with $\lfloor9d/4\rfloor+2$ points if $d\bmod20\in G$ and
with $\lfloor9d/4\rfloor+1$ points otherwise. Explicitly, writing $d=20k+r$, the sets in Table~\ref{tab:extremal}
\textup{(}with generic parameters\textup{)} have these sizes.
\end{theorem}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{rlll}
\toprule
$r$ & set & size & $\frac94 d$\\
\midrule
\multicolumn{4}{l}{\emph{residues in $G$ (size $\lfloor 9d/4\rfloor+2$)}}\\
2 & $F_k\cup\{\text{centre}\}$ & $45k+6$ & $45k+4.5$\\
3 & $Z3_k\cup\{\text{centre}\}$ & $45k+8$ & $45k+6.75$\\
4 & $N_k\cup\{\text{centre}\}$ & $45k+11$ & $45k+9$\\
6 & $(K)(N_k,\Pent)$ & $45k+15$ & $45k+13.5$\\
7 & $(K)(N_k,\PT)$ & $45k+17$ & $45k+15.75$\\
8 & $(K)(N_k,\PP)$ & $45k+20$ & $45k+18$\\
9 & $(\Pi_2)$ $=Q(N_k,\PP)$ & $45k+22$ & $45k+20.25$\\
11 & $(K)(Z7_k,\PP)$ & $45k+26$ & $45k+24.75$\\
13 & $(\Pi_3)$ with blocks $\mathrm{pt},N_k,\PP,\PP$ & $45k+31$ & $45k+29.25$\\
15 & $(K)(Z11_k,\PP)$ & $45k+35$ & $45k+33.75$\\
17 & $(\Pi_4)$ with blocks $N_k,\PP,\PP,\PP$ & $45k+40$ & $45k+38.25$\\
\midrule
\multicolumn{4}{l}{\emph{other residues (size $\lfloor 9d/4\rfloor+1$)}}\\
0 & $H_k\cup\{\text{centre}\}$, $k\ge1$ & $45k+1$ & $45k$\\
1 & $\{-1,0,1\}$ ($k=0$); $(J)(\Tw,H_k)\cup\{\text{centre}\}$ ($k\ge1$) & $45k+3$ & $45k+2.25$\\
5 & $(K)(N_k,\Tw)$ & $45k+12$ & $45k+11.25$\\
10 & $(K)(Z7_k,\PT)$ & $45k+23$ & $45k+22.5$\\
12 & $(\Pi_2)$ $=Q(Z7_k,\PP)$ & $45k+28$ & $45k+27$\\
14 & $(K)(Z7_k,Z7_0)$ & $45k+32$ & $45k+31.5$\\
16 & $(\Pi_2)$ $=Q(Z11_k,\PP)$ & $45k+37$ & $45k+36$\\
18 & $(K)(Z11_k,Z7_0)$ & $45k+41$ & $45k+40.5$\\
19 & $(\Pi_3)$ with blocks $\mathrm{pt},Z7_k,Z7_0,\PP$ & $45k+43$ & $45k+42.75$\\
\bottomrule
\end{tabular}
\caption{Extremal strictly isosceles sets in $\R^{20k+r}$.}
\label{tab:extremal}
\end{table}

\begin{proof}
We check the hypotheses line by line; the dimensions add up as stated by Lemma~\ref{lem:decomp}.
Adding the centre requires $1\notin N$, which holds for $F_k$, $Z3_k$, $N_k$, $H_k$ by Table~\ref{tab:blocks}, and
for $(J)(\Tw,H_k)$ because $N=\{4,2\}\cup N(H_k)$ and $1\notin N(H_k)$. The concentric joins $(K)$ are s.i.\ after
a generic rescaling (Construction~\ref{con:K}). In $(\Pi_2)$ the block $B_4=\PP$ has $N=\{\kappa_1,\kappa_2,2\}$, which
avoids $\frac{12}5,\frac85$, and $B_3$ is $N_k$, $Z7_k$ or $Z11_k$, whose $N$-sets are $\{\kappa_1,\kappa_2,2\}$ (for $N_0$)
or flexible with fixed part $\{\kappa_1,\kappa_2,2\}$; these avoid $\frac95,\frac65$ for generic parameters since
$\kappa_1,\kappa_2$ are irrational. In $(\Pi_3)$ the blocks are fixed first and $\lambda$ is then chosen outside the
finitely many solutions of $A^2/s_i=\nu$, $B^2/s_i=\nu$ ($\nu\in N(B_i)$), possible by \eqref{eq:P3ratios}. In
$(\Pi_4)$ $\rho$ is chosen outside finitely many values. Dimensions: $(\Pi_2)$ gives $a_3+a_4+1$, i.e.\ $20k+4+4+1$,
$20k+7+4+1$, $20k+11+4+1$; $(\Pi_3)$ gives $20k+4+4+4+1$ and $20k+7+7+4+1$; $(\Pi_4)$ gives $20k+4+12+1$. The sizes
are read off from Table~\ref{tab:blocks}; comparing with $\frac94d$ shows that they equal $\lfloor 9d/4\rfloor+2$
in the first group and $\lfloor9d/4\rfloor+1$ in the second.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}]
The upper bound was proved in Section~\ref{sec:upper} and the lower bound is Theorem~\ref{thm:lower}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}]
The upper bounds were proved in Section~\ref{sec:upper}. The sets $F_k$, $Z3_k$, $N_k$, $Z7_k$, $Z11_k$ are centred
s.i.\ sets of dimensions $20k+2,3,4,7,11$ and sizes $45k+5,7,10,16,25$, which equal $\lfloor9a/4\rfloor+1$. For
the second statement we use the following centred s.i.\ sets of size $\lfloor9a/4\rfloor$:
$H_k$ ($a=20k$, $k\ge1$), a pair of points ($a=1$), $(J)(\Tw,H_k)$ ($a=20k+1$, $k\ge1$), $R5_k$ ($a=20k+5$),
$R9_k$ ($a=20k+9$), and $(J)(F_k,(V)(Y,\mathrm{pt};t'))$ with $Y=\PT$, $Z7_0$ or $Z11_0$ (with the offset join
right-free for generic $t'$ and rescaled to the radius of $F_k$), of dimensions $20k+6$, $20k+10$, $20k+14$ and
sizes $45k+13$, $45k+22$, $45k+31$. For $a\equiv18,19$ we use the pentagonal joins
\[
(C)(\Pent,\Pent,\PP,\PP,N_k;t)\quad\text{and}\quad (C)(\Tw,\PP,\PP,\PP,N_k;t),
\]
of dimensions $2+2+4+4+(20k+4)+2=20k+18$ and $1+4+4+4+(20k+4)+2=20k+19$ and sizes $45k+40$ and $45k+42$, which equal
$\lfloor 9a/4\rfloor$; they are centred and s.i.\ for generic $t$ by Construction~\ref{con:C}. Finally, for the
residues $8,12,13,15,16,17$ the following centred s.i.\ sets have $\lfloor9a/4\rfloor-1$ points:
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{rlll}
\toprule
$a$ & set & size & $\lfloor 9a/4\rfloor$\\
\midrule
$20k+8$ & $(J)(R5_k,Y)$, \ $Y=(V)(\Pent,\mathrm{pt};t')$ & $45k+17$ & $45k+18$\\
$20k+12$ & $(J)(R9_k,Y)$, \ $Y=(V)(\Pent,\mathrm{pt};t')$ & $45k+26$ & $45k+27$\\
$20k+13$ & $(J)(R9_k,(V)(\PT,\mathrm{pt};t'))$ & $45k+28$ & $45k+29$\\
$20k+15$ & $(C)(\Tw,\Pent,\Pent,\PP,N_k;t)$ & $45k+32$ & $45k+33$\\
$20k+16$ & $(J)(R9_k,(V)(\Pent,\PP;t'))$ \ (equal radii) & $45k+35$ & $45k+36$\\
$20k+17$ & $(C)(\Tw,\Pent,\PP,\PP,N_k;t)$ & $45k+37$ & $45k+38$\\
\bottomrule
\end{tabular}
\end{center}
The offset joins used here, namely $(V)(\Pent,\mathrm{pt};t')$ (the pentagonal
pyramid, $6$ points in dimension $3$),
$(V)(\PT,\mathrm{pt};t')$ ($8$ points in dimension $4$) and $(V)(\Pent,\PP;t')$ ($15$ points in dimension $7$) are
right-free for generic $t'$ by the genericity discussion, as are $R5_k$ and $R9_k$, so the joins $(J)$ are
defined after rescaling. In terms of deficits, these sets realise $\delta=2,2,\frac94,\frac{11}4,2,\frac94$.
\end{proof}

\begin{example}[small cases]\label{ex:small}
For $d\le12$ Table~\ref{tab:extremal} gives the following sets.
$d=1$: three equally spaced collinear points. $d=2$: $\Pent$ with its centre. $d=3$: $\PT$ with its centre
(the eight-point set of Croft and Kido). $d=4$: $\PP$ with its centre. $d=5$: $(K)(\PP,\Tw)$, i.e.\
$\PP_1\cup\{o\pm su\}$. $d=6$: $(K)(\PP,\Pent)$. $d=7$: $(K)(\PP,\PT)$. $d=8$: $(K)(\PP,\PP)$. $d=9$:
$Q(\PP,\PP)$, with $2+10+10=22$ points. $d=10$: $(K)(Z7_0,\PT)$ with $16+7=23$ points. $d=11$: $(K)(Z7_0,\PP)$ with
$26$ points. $d=12$: $Q(Z7_0,\PP)$ with $28$ points. In dimension $20$ the extremal size $46$ is attained by $H_1$
with its centre: five blocks ($\Pent$ and four copies of $\PP$) arranged in a pentagonal join, plus the centre.
\end{example}

\begin{remark}
Theorem~\ref{thm:B} shows that $v(d+20)=v(d)+45$ for all $d\ge1$ and that $v$ is strictly increasing.
From Table~\ref{tab:v}, the increments $v(d+1)-v(d)$ for $d\equiv0,1,\dots,19\pmod{20}$ are
\[
2,3,2,3,1,\ 3,2,3,2,1,\ 3,2,3,1,3,\ 2,3,1,2,3;
\]
the increment is $1$ exactly when $d\equiv4,9,13,17\pmod{20}$, that is, when one passes from a dimension
in which the bound $\frac94d+2$ is attained with deficit $0$ or $\frac14$ to the next one.
\end{remark}

\section{Classification in dimensions at most nine}\label{sec:small}

In this section we determine all extremal s.i.\ sets in $\R^d$ for $d\le9$. By Theorem~\ref{thm:B} the
values are $v(1),\dots,v(9)=3,6,8,11,12,15,17,20,22$. Throughout, $u$ denotes a unit vector orthogonal to
all the other flats named, and $o$ the common centre. For $t>0$ put
\[
R(t)=\frac{1+t^2}{2t},\qquad h(t)=\frac{t^2-1}{2t},\qquad t_\pm=\frac{\sqrt{2\kappa_2}\pm\sqrt{2\kappa_2-4}}{2},
\]
and
\[
E_0=\Big\{\varphi^{-1},\ \varphi,\ 1,\ \tfrac1{\sqrt3},\ \sqrt{\kappa_1}+\varphi^{-1},\ \sqrt{\kappa_1}-\varphi^{-1},\
\sqrt{\kappa_2}+\varphi,\ \sqrt{\kappa_2}-\varphi\Big\}.
\]
Numerically $t_+\approx 2.497$, $t_-\approx0.400$, $\sqrt{\kappa_1}\pm\varphi^{-1}\approx 1.794,\,0.558$ and
$\sqrt{\kappa_2}\pm\varphi\approx 3.520,\,0.284$. Let $Y_t=\Pent_1\cup\{o+tu\}$ be the pentagonal pyramid and
$W_t=\PP_1\cup\{o+tu\}$, where $o$ is the centre of $\Pent_1$, respectively $\PP_1$.

\subsection{Small centred sets}

\begin{lemma}[catalogue]\label{lem:K}
Let $X$ be a centred s.i.\ set of dimension $a$.
\begin{enumerate}[label=\textup{(K\arabic*)}, start=0]
\item If $a=1$, then $X$ is a pair of points; $\delta=\frac54$, $N=\{4\}$, and $X$ is right-free.
\item If $a=2$ and $\delta=\frac12$ \textup{(}five points\textup{)}, then $X$ is a regular pentagon.
\item If $a=3$ and $\delta=\frac34$ \textup{(}seven points\textup{)}, then $X=\Pent_r\cup\{o\pm ru\}$, the pentagon with
the two poles of its circumsphere. It is not right-free.
\item If $a=3$, $\delta=\frac74$ \textup{(}six points\textup{)} and $X$ is right-free, then $X$ is similar to $Y_t$ for
some $t>0$.
\item If $a=4$ and $\delta=0$ \textup{(}ten points\textup{)}, then $X=\PP_r$. There is no right-free $X$ with
$a=4$ and $\delta=1$.
\item If $a=5$, then $\delta\ne\frac14$. If $\delta=\frac54$ \textup{(}eleven points\textup{)}, then $X$ is similar
either to $W_t$ for some $t>0$, or to $P''\cup Y_t$, where $Y_t$ is right-free and $P''$ is a regular pentagon
with the centre and radius of the circumsphere of $Y_t$ in a plane orthogonal to $\aff Y_t$. If moreover
$X$ is right-free, then $X$ is similar to some $W_t$.
\item If $a=6$, then $\delta\ne\frac12$.
\item If $a=7$ and $\delta=\frac34$ \textup{(}sixteen points\textup{)}, then $X=P''\cup W_t$ with $W_t$ right-free and $P''$
a regular pentagon with the centre and radius of the circumsphere of $W_t$, in a plane orthogonal to
$\aff W_t$.
\end{enumerate}
\end{lemma}

\begin{proof}
A centred set on a line has at most two points, which gives (K0). In general take a block partition of
type $K_2$, $P_4$ or $C_5$ and use the centred column of Table~\ref{tab:deficits}; the blocks are centred
s.i.\ sets of smaller dimension, to which the earlier items apply. We use repeatedly: by
\eqref{eq:mod1} and Lemma~\ref{lem:S}, the possible deficits of centred sets in dimensions $0,1,2,3,4$
lie in $\{0\}$, $\{\frac54\}$, $\{\frac12,\frac32,\dots\}$, $\{\frac34,\frac74,\dots\}$, $\{0,1,\dots\}$; right-free sets with
at least two points have $\delta\ge\frac12$; and, once (K2) is proved, a right-free set of dimension $3$ has
$\delta\ge\frac74$. In a partition of type $K_2$ with $e=0$ both blocks are right-free, fat and of radius
$r_X$; partitions of type $K_2$ with $e=1$ have $\delta\ge\frac54$, partitions of type $P_4$ have
$\delta\ge\frac32$, and partitions of type $C_5$ with $e\ge3$ have $\delta\ge\frac{11}4$.

(K1) Type $K_2$, $e=0$, would need $\delta_1+\delta_2=\frac32$ with two fat blocks of dimensions $(1,1)$, i.e.\
$\frac54+\frac54$: no. So the type is $C_5$ with $e=2$, $\sum\delta_i=0$ and $\sum a_i=0$: five singletons in a plane
with a cyclic two-distance pattern. By Lemmas~\ref{lem:A} and~\ref{lem:regpent} they form a regular
pentagon.

(K2) Type $K_2$, $e=0$: $\delta_1+\delta_2=\frac74$ with dimensions $(1,2)$; the only solution is
$\frac54+\frac12$, a pair and a regular pentagon (by (K0), (K1)) with common centre and radius in orthogonal
flats. Type $C_5$, $e=2$, would need $\sum\delta_i=\frac14$ with $\sum a_i=1$, i.e.\ a pair and four singletons,
which is excluded by Lemma~\ref{lem:R}. A partition of type $K_2$ with $e=0$ of a centred set is never
right-free.

(K3) Type $K_2$, $e=0$, is excluded since $X$ is right-free. Type $K_2$, $e=1$: $\delta_1+\delta_2=\frac12$ with
$a_1+a_2=2$; dimensions $(1,1)$ give $\frac52$, so the blocks are a regular pentagon and a point $q$; by
Lemma~\ref{lem:orth}, $q-c_P$ is orthogonal to the plane of $P$, and it is non-zero because $e=1$. This is
$Y_t$ up to similarity. Type $P_4$: $e=2$ needs $\sum\delta_i=\frac14$ with $\sum a_i=1$, impossible; $e=3$ gives
$\delta\ge\frac{15}4$. Type $C_5$, $e=2$: $\sum a_i=1$ means a pair and four singletons, excluded by
Lemma~\ref{lem:R}.

(K4) Type $K_2$, $e=0$: $\delta_1+\delta_2=1$ with $\delta_i\ge\frac12$, so both blocks have $\delta_i=\frac12$; dimensions
$(2,2)$ give two regular pentagons with the same centre and radius in orthogonal planes, i.e.\ $\PP_r$;
dimensions $(1,3)$ give at least $\frac54+\frac74$. The other types have $\delta\ge\frac12$. If $X$ is right-free with
$\delta=1$, type $K_2$ with $e=0$ is excluded, and type $C_5$ with $e=2$ would need $\sum\delta_i=\frac12$ with
$\sum a_i=2$, so the blocks are neither all fat nor all singletons, contradicting Lemma~\ref{lem:R}.

(K5) $\delta=\frac14$ is excluded by Lemma~\ref{lem:S}. Let $\delta=\frac54$. Type $K_2$, $e=0$: $\delta_1+\delta_2=\frac94$.
Dimensions $(1,4)$ would need a right-free set with $a=4$ and $\delta=1$, excluded by (K4). Dimensions $(2,3)$:
the right-free deficits are $\frac12,\frac32,\dots$ and $\frac74,\frac{11}4,\dots$, so only $\frac12+\frac74$ works: a regular
pentagon and a right-free $Y_t$, with common centre and radius, in orthogonal flats. Type $K_2$, $e=1$:
$\delta_1=\delta_2=0$ with $a_1+a_2=4$, i.e.\ $\PP$ and a point $q$ with $q-o$ non-zero and orthogonal to
$\aff\PP$: this is $W_t$. Type $C_5$, $e=2$: all blocks fat would need dimension at least $5+2$, all
singletons dimension $2$. The first kind is of type $K_2$ with $e=0$, hence not right-free.

(K6) Type $K_2$, $e=0$: $\delta_1+\delta_2=\frac32$ with right-free fat blocks. Dimensions $(1,5)$ need a right-free
$5$-dimensional block with $\delta=\frac14<\frac12$; dimensions $(2,4)$ need $\frac12+1$, excluded by (K4), or
$\frac32+0$, excluded since $\delta\ge\frac12$ for right-free sets; dimensions $(3,3)$ give at least $\frac72$. Type
$C_5$, $e=2$: $\sum\delta_i=0$ with $\sum a_i=4$, excluded by Lemma~\ref{lem:R} (five fat blocks need $\sum a_i\ge5$).

(K7) Type $K_2$, $e=0$: $\delta_1+\delta_2=\frac74$. Dimensions $(1,6)$ need $\delta=\frac12$ in dimension $6$, excluded
by (K6); dimensions $(2,5)$ give $\frac12+\frac54$, a regular pentagon and a right-free $5$-dimensional set with
$\delta=\frac54$, which is $W_t$ by (K5) (the alternative $\frac32+\frac14$ is excluded by Lemma~\ref{lem:S});
dimensions $(3,4)$ give at least $\frac74+\frac12$. Type $C_5$, $e=2$: $\sum\delta_i=\frac14$, impossible by
Lemma~\ref{lem:S}.
\end{proof}

The sizes $5,7,10,11,13,16$ in Lemma~\ref{lem:K} are the maximum sizes $c(2),\dots,c(7)$ of spherical s.i.\
sets (Theorem~\ref{thm:C}): $c(5)=11$ and $c(6)=13$ are attained by $R5_0=W_t$ and by $(J)(\Pent,(V)(\PT,\mathrm{pt}))$,
and (K6) says that $14=\lfloor 9\cdot6/4\rfloor+1$ points do not occur in dimension $6$.

\begin{lemma}[exceptional parameters]\label{lem:E}
Normalise the pentagons of $Y_t$ and $W_t$ to radius $1$. Both $Y_t$ and $W_t$ have circumradius $R(t)$ and
circumcentre $o+h(t)u$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $Y_t$ is s.i.\ iff $t\notin\{\varphi^{-1},\varphi\}$; $W_t$ is s.i.\ iff $t\notin\{\varphi^{-1},\varphi,1\}$.
\item When s.i., $Y_t$ \textup{(}resp.\ $W_t$\textup{)} is right-free iff $t\notin\{1,t_+,t_-\}$.
\item $R(t)^2=\kappa_j$ iff $t=\sqrt{\kappa_j}\pm\sqrt{\kappa_j-1}$, i.e.\ $t\in\{\sqrt{\kappa_1}\pm\varphi^{-1}\}$ for $j=1$ and
$t\in\{\sqrt{\kappa_2}\pm\varphi\}$ for $j=2$; $R(t)^2=2$ iff $t=\sqrt2\pm1$; and $R(t)^2=1+t^2$ iff $t=1/\sqrt3$.
\end{enumerate}
\end{lemma}

\begin{proof}
The point $o+hu$ is equidistant from the base and the apex iff $1+h^2=(t-h)^2$, i.e.\ $h=h(t)$, and then
the squared radius is $1+h(t)^2=R(t)^2$. All squared distances from the apex to the base equal $1+t^2$.
(i) $\Delta(Y_t)=\{\kappa_1,\kappa_2,1+t^2\}$, and triples through the apex have squared distances
$1+t^2,1+t^2,\kappa_j$; so $Y_t$ is s.i.\ iff $1+t^2\ne\kappa_j$, i.e.\ $t^2\notin\{\varphi^{-2},\varphi^2\}$ by
\eqref{eq:kappa}. For $W_t$ we have $\Delta=\{\kappa_1,\kappa_2,2,1+t^2\}$ and in addition $1+t^2\ne2$.
(ii) $2R^2=(1+t^2)^2/(2t^2)$. We have $2R^2=1+t^2$ iff $t=1$; $2R^2=2$ iff $t=1$; and $2R^2=\kappa_j$ iff
$t^2-\sqrt{2\kappa_j}\,t+1=0$, which has real roots iff $\kappa_j\ge2$, i.e.\ $j=2$, with roots $t_\pm$.
(iii) $R^2=c$ iff $t^2-2\sqrt c\,t+1=0$ iff $t=\sqrt c\pm\sqrt{c-1}$, and $\sqrt{\kappa_1-1}=\varphi^{-1}$,
$\sqrt{\kappa_2-1}=\varphi$ by \eqref{eq:kappa}. Finally $R^2=1+t^2$ iff $1+t^2=4t^2$.
\end{proof}

\subsection{The classification}

\begin{theorem}\label{thm:classification}
A set $S\subset\R^d$, $1\le d\le9$, is s.i.\ with $\abs S=v(d)$ if and only if it is similar to one of the
following sets.
\begin{itemize}
\item $d=1$: $\{-1,0,1\}$.
\item $d=2$: $\Pent_1\cup\{o\}$.
\item $d=3$: $\Pent_1\cup\{o+u,o-u\}\cup\{o\}$.
\item $d=4$: $\PP_1\cup\{o\}$.
\item $d=5$: one of
 \begin{enumerate}[label=\textup{(5\alph*)}]
 \item $\PP_1\cup\{o+su,o-su\}$, with $s>0$, $s\notin\{\varphi^{-1},\varphi,1,1/\sqrt3\}$;
 \item $\Pent_1\cup P'_\rho\cup\{o+\rho u,o-\rho u\}$, where $P'_\rho$ is a regular pentagon of radius $\rho$ in a plane
 through $o$ orthogonal to that of $\Pent_1$, with $\rho>0$, $\rho\notin\{\varphi^{-1},\varphi,1,1/\sqrt3\}$;
 \item $\PP_1\cup\{o+tu,\,o+h(t)u\}$, with $t>0$, $t\notin E_0\cup\{\sqrt2+1,\sqrt2-1\}$;
 \item $\Pent_1\cup\{o+tu,\,o+h(t)u\}\cup P''$, where $P''$ is a regular pentagon of radius $R(t)$ centred at
 $o+h(t)u$ in a plane orthogonal to the $3$-flat spanned by $\Pent_1$ and $u$, with $t>0$,
 $t\notin E_0\cup\{t_+,t_-\}$;
 \item $Q(\Pent,\Pent)$.
 \end{enumerate}
\item $d=6$: $\PP_1\cup P'_\rho$ \textup{(}orthogonal flats through $o$\textup{)}, with $\rho>0$, $\rho\notin\{\varphi^{-1},1,\varphi\}$.
\item $d=7$: one of
 \begin{enumerate}[label=\textup{(7\alph*)}]
 \item $\PP_1\cup P'_\rho\cup\{o+\rho u,o-\rho u\}$ \textup{(}a $4$-flat, a plane and a line through $o$, mutually
 orthogonal\textup{)}, with $\rho>0$, $\rho\notin\{\varphi^{-1},\varphi,1,1/\sqrt3\}$;
 \item $\PP_1\cup\{o+tu,\,o+h(t)u\}\cup P''$, where $P''$ is a regular pentagon of radius $R(t)$ centred at $o+h(t)u$
 in a plane orthogonal to the $5$-flat spanned by $\PP_1$ and $u$, with $t>0$,
 $t\notin E_0\cup\{t_+,t_-,\sqrt2+1,\sqrt2-1\}$;
 \item $Q(\Pent,\PP)$; \quad (7d) $Q(\PP,\Pent)$.
 \end{enumerate}
\item $d=8$: $\PP_1\cup\PP'_\rho$ \textup{(}two orthogonal $4$-flats through $o$\textup{)}, with $0<\rho<1$, $\rho\ne\varphi^{-1}$.
\item $d=9$: $Q(\PP,\PP)$.
\end{itemize}
\end{theorem}

\begin{proof}
Let $S$ be s.i.\ in $\R^d$ with $\abs S=v(d)$. Since $v$ is strictly increasing, $\dim S=d$, and
$\Def(S)=\frac94d+2-v(d)$ equals $\frac54,\frac12,\frac34,0,\frac54,\frac12,\frac34,0,\frac14$ for $d=1,\dots,9$. Take a block
partition. By the arbitrary column of Table~\ref{tab:deficits}, $\Def\le\frac54$ leaves only:
\begin{enumerate}[label=(\Roman*)]
\item type $K_2$ with $e=0$: two concentric blocks in orthogonal flats with $a_1+a_2=d$ and
$\delta_1+\delta_2=\Def(S)$; by Lemma~\ref{lem:glue} the union is s.i.\ iff the blocks are s.i.\ and
$r_1^2+r_2^2\notin\Delta(B_1)\cup\Delta(B_2)$; the blocks are not both singletons;
\item type $P_4$ with $e=1$: $\sum a_i=d-1$, $\sum\delta_i=\Def(S)-\frac14$, at most two singletons
(Lemma~\ref{lem:C}).
\end{enumerate}
By Lemmas~\ref{lem:K} and~\ref{lem:S} the deficits of centred sets in dimensions $0,\dots,7$ lie in $\{0\}$,
$\{\frac54\}$, $\{\frac12,\frac32,\dots\}$, $\{\frac34,\frac74,\dots\}$, $\{0,1,\dots\}$, $\{\frac54,\dots\}$, $\{\frac32,\dots\}$, $\{\frac34,\dots\}$, and in
dimension $8$ the value $0$ does not occur (Lemma~\ref{lem:S}).

\emph{$d=1$.} (I): $(a_1,a_2)=(0,1)$ with $0+\frac54$: a pair and its midpoint. (II) would need four singletons.

\emph{$d=2$.} (I): $(0,2)$ with $0+\frac12$: a regular pentagon (K1) and its centre; $(1,1)$ gives $\frac52$. (II):
$\sum\delta_i=\frac14$, impossible.

\emph{$d=3$.} (I): $(0,3)$ with $0+\frac34$: the set of (K2) and its centre; $(1,2)$ gives at least $\frac74$. (II):
$\sum\delta_i=\frac12$ with $\sum a_i=2$: $(2,0,0,0)$ has three singletons and $(1,1,0,0)$ has $\sum\delta_i=\frac52$.

\emph{$d=4$.} (I): $(0,4)$ with $0+0$: $\PP$ and its centre; $(2,2)$ gives at least $1$ and $(1,3)$ at least $2$.
(II): $\sum\delta_i<0$.

\emph{$d=5$.} (I): $(0,5)$ with $0+\frac54$: a set of (K5) and its centre, giving (5c) and (5d); $(1,4)$ with
$\frac54+0$: a pair and $\PP$, giving (5a); $(2,3)$ with $\frac12+\frac34$: a pentagon and the set of (K2), giving
(5b). (II): $\sum\delta_i=1$ with $\sum a_i=4$: $(4,0,0,0)$ has three singletons; $(2,2,0,0)$ with $\frac12+\frac12$ gives
two pentagons and two points, so $S\sim Q(\Pent,\Pent)$ by Corollary~\ref{cor:twosingle}, giving (5e); and
$(3,1,0,0)$, $(2,1,1,0)$, $(1,1,1,1)$ give at least $2$, $3$, $5$.

\emph{$d=6$.} (I): $(2,4)$ with $\frac12+0$: a pentagon and $\PP$; $(0,6)$ is excluded by (K6); $(1,5)$ gives at
least $\frac52$ and $(3,3)$ at least $\frac32$. (II): $\sum\delta_i=\frac14$, impossible.

\emph{$d=7$.} (I): $(0,7)$ with $0+\frac34$: the set of (K7) and its centre, giving (7b); $(3,4)$ with $\frac34+0$:
the set of (K2) and $\PP$, giving (7a); $(1,6)$ gives at least $\frac{11}4$ and $(2,5)$ at least $\frac74$. (II):
$\sum\delta_i=\frac12$ with $\sum a_i=6$: exactly one block has $\delta=\frac12$ (dimension $2$, a pentagon) and the others
have $\delta=0$ (dimension $0$ or $4$), so the dimensions are $(2,4,0,0)$ and $S\sim Q(\Pent,\PP)$ or $Q(\PP,\Pent)$ by
Corollary~\ref{cor:twosingle}.

\emph{$d=8$.} (I): $(4,4)$ with $0+0$: two copies of $\PP$; $(0,8)$ is excluded since $\delta=0$ does not occur in
dimension $8$; every other split has a block of dimension $1,2,3,5,6$ or $7$, which has positive deficit.
(II): $\sum\delta_i<0$.

\emph{$d=9$.} (I): $\delta_1+\delta_2=\frac14$ is impossible. (II): $\sum\delta_i=0$ with dimensions in $\{0,4\}$ summing to $8$:
$(4,4,0,0)$, two copies of $\PP$ and two points, so $S\sim Q(\PP,\PP)$ by Corollary~\ref{cor:twosingle}.

So $S$ is similar to a set of one of the listed shapes. It remains to determine when a set of that shape
is s.i., which also proves the converse. Recall $\Delta(\Pent_r)=r^2\{\kappa_1,\kappa_2\}$, $\Delta(\PP_r)=r^2\{\kappa_1,\kappa_2,2\}$,
$\Delta(\Pent_r\cup\text{poles})=r^2\{\kappa_1,\kappa_2,2,4\}$, and \eqref{eq:kappa}.
\begin{itemize}
\item $d=1,2,3,4$: the centre of a centred block of radius $r$ is added, with cross distance $r$; and
$1\notin N$ for the pair, the pentagon, the pentagon with poles and $\PP$.
\item (5a): $1+s^2\notin\{\kappa_1,\kappa_2,2,4s^2\}$ iff $s\notin\{\varphi^{-1},\varphi,1,1/\sqrt3\}$.
\item (5b): $1+\rho^2\notin\{\kappa_1,\kappa_2,\kappa_1\rho^2,\kappa_2\rho^2,2\rho^2,4\rho^2\}$ iff $\rho\notin\{\varphi^{-1},\varphi,1,1/\sqrt3\}$
(note $1+\rho^2=\kappa_1\rho^2$ iff $\rho^2=\varphi^2$, and $1+\rho^2=\kappa_2\rho^2$ iff $\rho^2=\varphi^{-2}$).
\item (5c): the block $W_t$ must be s.i., $t\notin\{\varphi^{-1},\varphi,1\}$, and its centre $o+h(t)u$ is added, which
requires $R(t)^2\notin\Delta(W_t)=\{\kappa_1,\kappa_2,2,1+t^2\}$; by Lemma~\ref{lem:E}(iii) this excludes
$\sqrt{\kappa_j}\pm\sqrt{\kappa_j-1}$, $\sqrt2\pm1$ and $1/\sqrt3$.
\item (5d): the block $X=P''\cup Y_t$ is s.i.\ iff $Y_t$ is s.i.\ and right-free (Construction~\ref{con:J}; $P''$ is
right-free since $\kappa_j\ne2$), i.e.\ $t\notin\{\varphi^{-1},\varphi,1,t_+,t_-\}$. The centre is added iff
$R^2\notin\Delta(X)=R^2\{\kappa_1,\kappa_2,2\}\cup\{\kappa_1,\kappa_2,1+t^2\}$, i.e.\ $R^2\notin\{\kappa_1,\kappa_2,1+t^2\}$, which excludes
$\sqrt{\kappa_j}\pm\sqrt{\kappa_j-1}$ and $1/\sqrt3$.
\item $d=6$: $1+\rho^2\notin\{\kappa_1,\kappa_2,2,\kappa_1\rho^2,\kappa_2\rho^2\}$ iff $\rho\notin\{\varphi^{-1},\varphi,1\}$.
\item (7a): $1+\rho^2\notin\{\kappa_1,\kappa_2,2,\kappa_1\rho^2,\kappa_2\rho^2,2\rho^2,4\rho^2\}$ iff $\rho\notin\{\varphi^{-1},\varphi,1,1/\sqrt3\}$.
\item (7b): $X=P''\cup W_t$ is s.i.\ iff $W_t$ is s.i.\ and right-free: $t\notin\{\varphi^{-1},\varphi,1,t_+,t_-\}$; the centre is
added iff $R^2\notin\{\kappa_1,\kappa_2,2,1+t^2\}$, which excludes $\sqrt{\kappa_j}\pm\sqrt{\kappa_j-1}$, $\sqrt2\pm1$, $1/\sqrt3$.
\item $d=8$: $1+\rho^2\notin\{\kappa_1,\kappa_2,2,\kappa_1\rho^2,\kappa_2\rho^2,2\rho^2\}$ iff $\rho\notin\{\varphi^{-1},\varphi,1\}$; exchanging the two
blocks replaces $\rho$ by $1/\rho$ (after rescaling), so we may assume $\rho<1$.
\item (5e), (7c), (7d), $d=9$: s.i.\ by \eqref{eq:Qstar}, since $N(\Pent)=\{\kappa_1,\kappa_2\}$ and $N(\PP)=\{\kappa_1,\kappa_2,2\}$
consist of irrational numbers and $2$, none of which is in $\{\frac95,\frac65,\frac{12}5,\frac85\}$.\qedhere
\end{itemize}
\end{proof}

\begin{proposition}[non-similarity in dimension $8$]\label{prop:d8}
The sets $\PP_1\cup\PP'_\rho$, $0<\rho<1$, $\rho\ne\varphi^{-1}$, are pairwise non-similar.
\end{proposition}

\begin{proof}
The $190$ pairs of $S_\rho=\PP_1\cup\PP'_\rho$ realise the formal squared distances $\kappa_1,\kappa_2,2$ (multiplicities
$10,10,25$, inside $\PP_1$), $\kappa_1\rho^2,\kappa_2\rho^2,2\rho^2$ (multiplicities $10,10,25$, inside $\PP'_\rho$) and $1+\rho^2$
(multiplicity $100$, across). The cross value $1+\rho^2$ differs from all others because $S_\rho$ is s.i., and
any other actual value is the union of at most one formal value from each block (the three values of a
block are distinct), so it occurs at most $25+25=50$ times. Hence $1+\rho^2$ is the unique squared distance
occurring $100$ times. The largest squared distance is $\kappa_2$, because $\kappa_2\rho^2<\kappa_2$ and
$1+\rho^2<2<\kappa_2$. The ratio $\kappa_2/(1+\rho^2)$ is therefore a similarity invariant, and it is strictly
decreasing in $\rho\in(0,1)$.
\end{proof}

\begin{remark}
For $d=5,6,7$ we do not claim that sets from different families, or from the same family with
different parameters, are non-similar; the theorem is a complete list, possibly with repetitions.
Some coincidences are excluded by easy invariants: for instance the sets (5c) and (5d) contain a point
equidistant from all others, while the sets (5a) and (5b) do not (in (5a) a pole is equidistant from the
other points only if $4s^2=1+s^2$, i.e.\ $s=1/\sqrt3$, which is excluded; in (5b) a pole is at distances $\sqrt2\rho$ and $2\rho$ from
$P'_\rho$ and from the other pole; and every vertex of a pentagon sees two different distances inside its
pentagon).
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:D}]
The values and the extremal sets are given by Theorems~\ref{thm:B} and~\ref{thm:classification}; the number of
families and sporadic sets can be read off from the list. The statement about general position is
Corollary~\ref{cor:vgp} below.
\end{proof}

\subsection{General position}

Let $\vgp(d)$ be the largest size of an s.i.\ set in $\R^d$ without three collinear points; then every triple
is a genuine isosceles, non-equilateral triangle. This is the strict analogue of the general-position
variant of the isosceles problem studied by Ionin \cite{Ionin2009}, and is related to the no-three-in-line
problem \cite{BrassMoserPach2005}.

\begin{corollary}\label{cor:vgp}
$\vgp(d)=v(d)$ for $d=2$ and $4\le d\le9$, while $\vgp(1)=2$ and $\vgp(3)=7$.
\end{corollary}

\begin{proof}
Three points of a sphere are never collinear. Let $U,W$ be flats through $o$ with orthogonal direction
spaces, $x\in U\setminus\{o\}$ and $y\in W\setminus\{o\}$. A point $x+s(y-x)$ of the line $xy$ has $W$-component
$s(y-o)$ and $U$-component $(1-s)(x-o)$, so it lies in $U$ only for $s=0$ and in $W$ only for $s=1$. Hence:
($*$) if $S\subseteq(U\cup W)\setminus\{o\}$ and neither $S\cap U$ nor $S\cap W$ contains a collinear triple, then $S$
contains none.
\begin{itemize}
\item $d=1$: three points of a line are collinear, so $\vgp(1)=2$.
\item $d=2$: in $\Pent_1\cup\{o\}$ a collinear triple would consist of $o$ and two antipodal vertices.
\item $d=3$: the unique $8$-point set contains the collinear triple $o-u,o,o+u$, so $\vgp(3)\le7$, and
$\Pent_1\cup\{o\pm u\}$ is a $7$-point s.i.\ set on a sphere.
\item $d=4$: $\PP_1$ lies on a sphere and has no antipodal pair ($4\notin N(\PP)$), so $\PP_1\cup\{o\}$ has no
collinear triple.
\item $d=5$, (5a): $U=\aff\PP_1$, $W$ the axis; $S\cap U$ lies on a sphere and $S\cap W$ has two points. $d=6$:
$U=\aff\PP_1$, $W$ the plane of $P'_\rho$. $d=7$, (7a): $U=\aff\PP_1$ and $W$ the $3$-flat of
$P'_\rho\cup\{o\pm\rho u\}$, which lies on a sphere. $d=8$: the two $4$-flats. In each case ($*$) applies.
\item $d=9$: $Q(\PP,\PP)$. Use coordinates $(h;\xi;\eta)$, with $h$ on $L$, $\xi$ in the direction space of $\aff X$
and $\eta$ in that of $\aff Y$: $p_1=(-1;0;0)$, $p_2=(1;0;0)$, the points of $X$ are $(-\frac13;\xi;0)$ with
$\abs\xi^2=\frac{20}9$, and those of $Y$ are $(0;0;\eta)$ with $\abs\eta^2=\frac53$. A line through two points of $X$ (or
of $Y$) stays in the flat $h=-\frac13,\eta=0$ (or $h=0,\xi=0$), which contains no point of $S$ outside that block,
and each block lies on a sphere. A line through two points with different $h$-coordinates meets each
hyperplane $h=\mathrm{const}$ once, so a collinear triple would consist of $p_1,p_2$ and a third point (impossible,
as the line $p_1p_2$ is $L$), or of $p_i$, a point of $X$ and a point of $Y$. On the line from a point of $X$
($\eta=0,\xi\ne0$) to a point of $Y$ ($\xi=0,\eta\ne0$), both $\xi$ and $\eta$ are non-zero at every other point, so the
line misses $p_1,p_2$.\qedhere
\end{itemize}
\end{proof}

The same arguments show that, apart from $d=1$ and $d=3$, the bound of Theorem~\ref{thm:B} can always be
attained in general position.

\begin{theorem}\label{thm:vgp}
$\vgp(d)=v(d)$ for every $d\notin\{1,3\}$.
\end{theorem}

\begin{proof}
We use three observations.
(i) If $Y$ is centred with centre $o$, then $Y\cup\{o\}$ has a collinear triple iff $Y$ contains an antipodal pair,
i.e.\ iff $4\in N(Y)$, because three points of a sphere are never collinear and a line through $o$ meets the
sphere in two antipodal points.
(ii) A pentagonal join $X=(C)(Y_0,\dots,Y_4;t)$ never contains an antipodal pair: by \eqref{eq:NC} every element of
$N(X)$ is either $\nu\rho^2/(\rho^2+t^2)<\nu\le4$ or $(2\rho^2+\kappa_jt^2)/(\rho^2+t^2)<4$, since $\kappa_j<4$. A join $(J)(F,F')$ contains an
antipodal pair only if $F$ or $F'$ does, since $N((J)(F,F'))=N(F)\cup N(F')\cup\{2\}$.
(iii) A path join $\Pi(\lambda,\rho;B_1,\dots,B_4)$ with at most two singleton blocks has no collinear triple. Write its
points as $(h_i;\xi)$ with $h_i$ the coordinate of the centre of the block on the line $L$ and $\xi$ in the direction
space $V_i$ of the block ($\xi=0$ for a singleton). Three points of one block lie on a sphere. A line through two points
of $B_i$ lies in the flat $h=h_i$ inside $c_i+V_i$, which contains no other point, because the centres are distinct.
If $p\in B_i$, $q\in B_j$ and $(1-s)p+sq\in B_k$ with $i,j,k$ distinct and $s\notin\{0,1\}$, then comparing the components in
$V_i$, $V_j$ and $V_k$ shows that the three points are the centres of their blocks, so all three blocks are
singletons, which is excluded.
Moreover, by ($*$) in the proof of Corollary~\ref{cor:vgp}, a concentric union $(K)(Y,Z)$ of two spherical sets
with at least two points each has no collinear triple.

Now go through Table~\ref{tab:extremal}, writing $d=20k+r$. For $r\in\{5,6,7,8,10,11,14,15,18\}$ the extremal set is a
concentric union $(K)(Y,Z)$ of two spherical sets with at least two points each, and for $r\in\{9,12,13,16,17,19\}$ it is a path join with at most two
singletons. For $r=0,2,4$ it is $Y\cup\{o\}$ with $Y=H_k$, $F_k$ or $N_k=(J)(F_k,\Pent)$ (Table~\ref{tab:blocks}), which have no antipodal pairs by (ii)
and induction on $k$. The sets of Table~\ref{tab:extremal} for $r=1$ and $r=3$ contain the antipodal pair $\Tw$ together with
the centre, so they must be replaced.
For $r=1$ and $r=3$ with $k\ge1$ we use instead
\[
X_{20k+1}=Y_k\cup\{o\},\qquad X_{20k+3}=(J)(\Pent,Y_k)\cup\{o\},\qquad Y_k=(C)(\PT,\PP,\PP,\PP,N_{k-1};t),
\]
where $t$ is generic. The pentagonal join has dimension $3+12+20(k-1)+4+2=20k+1$ and $7+30+45(k-1)+10=45k+2$ points, it is
s.i., right-free and satisfies $1\notin N$ for all but finitely many $t$ (by Construction~\ref{con:C} each of these conditions
excludes finitely many values of $t^2$), and it has no antipodal
pair by (ii). So $X_{20k+1}$ has $45k+3=v(20k+1)$ points, and $X_{20k+3}$ has dimension $20k+3$ and $5+45k+2+1=45k+8=v(20k+3)$
points; both are s.i.\ and have no collinear triples by (i) and (ii). Finally $r=2$ with $k=0$ and $r=4$ with $k=0$ are
covered by Corollary~\ref{cor:vgp}.
\end{proof}

\begin{example}[numerical instances]
For (5d) with $t=2$ we have $R=\frac54$ and $h=\frac34$; the squared distances are $\kappa_1\approx1.382$ and
$\kappa_2\approx3.618$ (base pentagon), $5$ (apex to base), $\kappa_1R^2\approx2.159$ and $\kappa_2R^2\approx5.653$ (the pentagon
$P''$), $2R^2=3.125$ (from $P''$ to $Y_t$) and $R^2=1.5625$ (from the centre): all different, and every triple
spans exactly two of them. For (5c) with $t=2$ the squared distances are $\kappa_1,\kappa_2,2,5$ and $R^2=1.5625$.
Kido's theorem \cite{Kido2010} that there are exactly two $11$-point isosceles sets in $\R^4$ is consistent
with Theorem~\ref{thm:classification}: exactly one of them, $\PP_1\cup\{o\}$, is strictly isosceles; the other contains
equilateral triangles.
\end{example}

\section{Tight spherical sets and five residue classes}\label{sec:families}

\subsection{\texorpdfstring{The classes $\F$ and $\N$}{The classes F and N}}

Recall that $\N$ is the class of centred s.i.\ sets $X$ of dimension $a>0$ with $\delta(X)=0$, and $\F$ the
class of centred, right-free s.i.\ sets with $\delta(X)=\frac12$. The families $F_k$ and $N_k$ of
Table~\ref{tab:blocks} belong to $\F$ and $\N$ respectively; the following theorem shows that, conversely,
every member of these classes arises from regular pentagons by the operations $(C)$ and $(J)$, with
arbitrary members of $\N$ (not only the $N_k$) as ingredients.

\begin{theorem}\label{thm:FN}
\begin{enumerate}[label=\textup{(\Alph*)}]
\item[\textup{(F)}] $X\in\F$ if and only if $X$ is a regular pentagon, or $X$ is a pentagonal join
$(C)(Y_0,\dots,Y_4;t)$ of five members $Y_i$ of $\N$ with a common radius $\rho$ such that
\begin{equation}\label{eq:Fcond}
2\rho^2+\kappa_1t^2,\ 2\rho^2+\kappa_2t^2,\ 2\rho^2+2t^2\notin\Delta(Y_0)\cup\dots\cup\Delta(Y_4).
\end{equation}
Then $r_X^2=\rho^2+t^2$, $\dim X=\sum\dim Y_i+2$ and $\Delta(X)=\bigcup\Delta(Y_i)\cup\{2\rho^2+\kappa_1t^2,2\rho^2+\kappa_2t^2\}$.
\item[\textup{(N)}] $X\in\N$ if and only if $X=(J)(F,F')$ with $F,F'\in\F$ having the same centre and the same radius
$r$, in flats with orthogonal direction spaces. Then $\Delta(X)=\Delta(F)\cup\Delta(F')\cup\{2r^2\}$.
\item[\textup{(D)}] $\dim X\equiv2\pmod{20}$ for $X\in\F$ and $\dim X\equiv4\pmod{20}$ for $X\in\N$. If $\dim X=20k+2$,
resp.\ $20k+4$, then every construction of $X$ from regular pentagons by \textup{(F)} and \textup{(N)} uses exactly
$k$ pentagonal joins.
\item[\textup{(Sph)}] A spherical s.i.\ set of dimension $a\equiv4\pmod{20}$ has the maximum size $\frac94a+1$ if and only if it
belongs to $\N$.
\end{enumerate}
\end{theorem}

\begin{proof}
(N), ``only if''. Let $\delta(X)=0$ and $a>0$, and take a block partition. By Table~\ref{tab:deficits},
partitions of type $K_2$ with $e=1$, $P_4$ and $C_5$ have $\delta\ge\frac12$. So the type is $K_2$ with $e=0$: both
blocks are right-free with radius $r_X$, and $\delta_1+\delta_2=1$; since $\delta_i\ge\frac12$ (Proposition~\ref{prop:P7}),
$\delta_1=\delta_2=\frac12$ and $B_1,B_2\in\F$. They have the same centre ($e=0$) and orthogonal direction spaces
(Lemma~\ref{lem:decomp}).

(N), ``if''. By Construction~\ref{con:J}, $X$ is s.i., centred with radius $r$, of dimension
$\dim F+\dim F'>0$, with $\abs X=\frac94\dim F+\frac12+\frac94\dim F'+\frac12=\frac94\dim X+1$.

(F), ``only if''. Let $X$ be right-free with $\delta=\frac12$ and take a block partition. Type $K_2$ with $e=0$ is
excluded because $X$ would not be right-free; types $K_2$ with $e=1$, $P_4$, and $C_5$ with $e\ge3$ have
$\delta\ge\frac54$. So the type is $C_5$ with $e=2$ and $\sum\delta_i=0$. By Lemma~\ref{lem:R} all blocks have the same
radius $\rho$ and the centres form a regular pentagon of radius $t>0$ about $c_X$. If $\rho=0$, $X$ consists of
five points forming a regular pentagon. If $\rho>0$, every block is a centred s.i.\ set of positive dimension
with $\delta=0$, i.e.\ a member of $\N$, and $X=(C)(Y_0,\dots,Y_4;t)$ up to the labelling of the blocks (a $C_5$
partition may be labelled in pentagram order, which only exchanges $A$ and $B$). By Lemma~\ref{lem:cross}
both cross values avoid every $\Delta(Y_i)$, and $2\rho^2+2t^2=2r_X^2\notin\Delta(X)$ because $X$ is right-free.

(F), ``if''. A regular pentagon belongs to $\F$: it is s.i., right-free ($N=\{\kappa_1,\kappa_2\}$), and
$5=\frac94\cdot2+\frac12$. For a pentagonal join satisfying \eqref{eq:Fcond}, Construction~\ref{con:C} shows that $X$
is s.i., centred with $r_X^2=\rho^2+t^2$, and right-free, and $\abs X=\sum(\frac94a_i+1)=\frac94(\dim X-2)+5=\frac94\dim X+\frac12$.

(D) Induction along (F) and (N): a pentagon has dimension $2$ and uses no join; a pentagonal join of
$Y_i\in\N$ with $\dim Y_i=20k_i+4$ has dimension $20(1+\sum k_i)+2$ and uses $1+\sum k_i$ joins; and $(J)(F,F')$ with
dimensions $20k+2$, $20k'+2$ has dimension $20(k+k')+4$ and uses $k+k'$ joins. By the ``only if'' parts,
applied recursively, every member of $\F\cup\N$ arises in this way.

(Sph) A spherical s.i.\ set of dimension $a$ with $\frac94a+1$ points has $\delta=0$.
\end{proof}

\begin{remark}
In particular the members of $\F$ of dimension $22$ are exactly the pentagonal joins of five copies of
$\PP$ (since $\N$ contains only $\PP$ in dimension $4$), and the members of $\N$ of dimension $24$ are the unions
$(J)(F,\Pent)$ with $F$ such a join. The number of joins is a function of the dimension, but we do not
claim that the construction tree of a given set is unique.
\end{remark}

\subsection{Extremal sets in five residue classes}

For $d\equiv4,8\pmod{20}$ we have $v(d)=\frac94d+2$, and for $d\equiv9,13,17\pmod{20}$ we have $v(d)=\frac{9d+7}4$.

\begin{theorem}\label{thm:extremal-residues}
Let $S\subset\R^d$ be finite.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item $d\equiv4\pmod{20}$. $S$ is s.i.\ with $\abs S=v(d)$ iff $S=X\cup\{c_X\}$ with $X\in\N$, $\dim X=d$ and $1\notin N(X)$.
\item $d\equiv8\pmod{20}$. $S$ is s.i.\ with $\abs S=v(d)$ iff $S=(K)(X,X')$ with $X,X'\in\N$ concentric in flats with
orthogonal direction spaces, $\dim X+\dim X'=d$, and $r_X^2+r_{X'}^2\notin\Delta(X)\cup\Delta(X')$.
\item $d\equiv9\pmod{20}$. $S$ is s.i.\ with $\abs S=v(d)$ iff $S$ is similar to $Q(X,Y)$ with $X,Y\in\N$,
$\dim X+\dim Y=d-1$ and \eqref{eq:Qstar}.
\item $d\equiv13$ or $17\pmod{20}$. $S$ is s.i.\ with $\abs S=v(d)$ if and only if $S$ is similar to a path join
$\Pi(\lambda,\rho;B_1,\dots,B_4)$ \textup{(}Construction~\ref{con:P}\textup{)} with $\sum\dim B_i=d-1$, in which
\begin{itemize}
\item for $d\equiv17$: all $s_i>0$ and all four $B_i$ belong to $\N$;
\item for $d\equiv13$: exactly one $s_i$ vanishes and the other three $B_i$ belong to $\N$;
\end{itemize}
and $A^2/s_i,B^2/s_i\notin N(B_i)$ for every fat block. The parameter sets are: for $d\equiv17$ the open set
$\{(\lambda,\rho):\rho>0,\ s_2,s_3,s_4>0\}$; for $d\equiv13$ the arcs
\[
s_1=0:\ \rho=0,\ \lambda\in(\tfrac12,1)\cup(1,3);\qquad s_2=0:\ \rho=(\lambda+1)(\lambda-3),\ \lambda\in(-\infty,-2)\cup(3,\infty),
\]
and their images under the reversal $(B_1,B_2,B_3,B_4)\mapsto(B_4,B_3,B_2,B_1)$ of the path.
\end{enumerate}
\end{theorem}

\begin{proof}
Let $S$ be s.i.\ with $\abs S=v(d)$. If $\dim S=d'<d$, then $\abs S\le\frac94d'+2\le\frac94d-\frac14<v(d)$. So $\dim S=d$ and
$\Def(S)$ is $0$ for $d\equiv4,8$ and $\frac14$ for $d\equiv9,13,17$. A block with $\delta=0$ is a point or a member of
$\N$, of dimension $0$ or $\equiv4\pmod{20}$ by Theorem~\ref{thm:FN}(D).

(A), (B). $\Def(S)=0$: by Table~\ref{tab:deficits} the partition has type $K_2$ with $e=0$ and $\delta_1=\delta_2=0$. The
blocks are concentric, so not both are points, and $a_1+a_2=d$ with $a_i\in\{0\}\cup(4+20\Z)$. If $d\equiv4$, one
block is a point, the centre of the other block $X\in\N$. If $d\equiv8$, both blocks are in $\N$. The
s.i.\ conditions are those of Construction~\ref{con:K}. Conversely such sets have $\abs X+1=\frac94d+2$, resp.\
$(\frac94a+1)+(\frac94a'+1)=\frac94d+2$, points.

(C). $\Def(S)=\frac14$. Type $K_2$ with $e=0$ would need $\delta_1+\delta_2=\frac14$, impossible by Lemma~\ref{lem:S}; the
other types except $P_4$ with $e=1$ have $\Def\ge\frac32$. So the type is $P_4$ with $e=1$ and all $\delta_i=0$: every
block is a point or in $\N$. By Lemma~\ref{lem:C} at most two blocks are points. If $j$ blocks are in $\N$, then
$d-1\equiv4j\pmod{20}$, so $4j\equiv8$, $j\equiv2\pmod5$ and $j=2$. Exactly two blocks are points, and
Corollary~\ref{cor:twosingle} shows that $S$ is similar to $Q(X,Y)$. The converse and the size count:
$\abs{Q(X,Y)}=2+(\frac94a+1)+(\frac94a'+1)=\frac94(d-1)+4=\frac{9d+7}4$.

(D). As in (C), the type is $P_4$ with $e=1$, all blocks are points or in $\N$, and at most two are points.
If $j$ blocks are in $\N$, then $4j\equiv d-1\pmod{20}$: $j=3$ for $d\equiv13$ and $j=4$ for $d\equiv17$. By
Lemma~\ref{lem:H} the centres are at $-1,\lambda,1/\lambda,1$ with $r_i^2=s_i(\lambda,\rho)$, and the flats are in orthogonal
position (Lemma~\ref{lem:decomp}). So $S$ is similar to a path join with the stated pattern of zeros.
Conversely Construction~\ref{con:P} and Lemma~\ref{lem:glue} give the s.i.\ criterion, and the size is
$\sum_{\text{fat}}(\frac94a_i+1)+(4-j)=\frac94(d-1)+4$.

\emph{Parameter sets.} For $d\equiv17$ all $s_i>0$. For $d\equiv13$ exactly one $s_i$ vanishes. If $s_1=0$, then $\rho=0$;
$s_2=(\lambda+1)(3-\lambda)>0$ iff $-1<\lambda<3$; $s_3>0$ iff $\lambda>\frac12$; $s_4=2(\lambda^2+1)/\lambda>0$ iff $\lambda>0$. So $\lambda\in(\frac12,3)\setminus\{1\}$.
If $s_2=0$, then $\rho=(\lambda+1)(\lambda-3)$, and $s_1=\rho>0$ iff $\lambda<-1$ or $\lambda>3$; then
\[
s_3=\frac{(\lambda+1)(\lambda-1)(\lambda^2+1)}{\lambda^2}>0,\qquad s_4=\frac{\lambda^3-3\lambda+2}{\lambda}=\frac{(\lambda-1)^2(\lambda+2)}{\lambda},
\]
and $s_4>0$ iff $\lambda>0$ or $\lambda<-2$. So $\lambda<-2$ or $\lambda>3$. The cases $s_3=0$ and $s_4=0$ reduce to these by
reversing the path.
\end{proof}

\subsection{Parameters}

\begin{theorem}\label{thm:parameters}
Fix a construction tree, i.e.\ the pattern of operations \textup{(F)}, \textup{(N)} building the members of $\N$
involved, together with the choice of case in Theorem~\ref{thm:extremal-residues}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item A member of $\N$ of dimension $20k+4$ with that tree is determined up to similarity by the $k$ numbers
$\tau_j=t_j/\rho_j\in(0,\infty)$ attached to its pentagonal joins, and the admissible values of
$(\tau_1,\dots,\tau_k)$ form a non-empty set which is the complement in $(0,\infty)^k$ of the zero set of finitely
many polynomials, none of them identically zero; in particular it is open and dense.
\item Consequently the extremal sets with a given tree are parametrised by an open dense subset of
$(0,\infty)^{k}$ for $d=20k+4$; of $(0,\infty)^{k+1}$ for $d=20k+8$ \textup{(}the $\tau_j$ and the ratio $r_{X'}/r_X$\textup{)}; and of
$(0,\infty)^k$ for $d=20k+9$ \textup{(}the radii and positions of $X,Y$ in $Q(X,Y)$ are forced\textup{)}.
\item For $d=20k+13$ \textup{(}resp.\ $20k+17$\textup{)} and fixed blocks, the admissible $\lambda$ \textup{(}resp.\ $(\lambda,\rho)$\textup{)} form
the arcs \textup{(}resp.\ the open set\textup{)} of Theorem~\ref{thm:extremal-residues}\textup{(D)} minus a set defined by finitely
many non-trivial algebraic equations; this set is non-empty. Together with the $\tau_j$ of the blocks this
gives $k+1$, resp.\ $k+2$, real parameters.
\item For $k=0$ the extremal set is unique up to similarity for $d=4$ and $d=9$, and for $d=8$ it is
$\PP_1\cup\PP'_\rho$ with $0<\rho<1$, $\rho\ne\varphi^{-1}$ \textup{(}Theorem~\ref{thm:classification}\textup{)}.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Determination.} By induction along the tree, $N(X)$ and the metric of $X$ up to scale are functions of
the tree and of the $\tau_j$: for a pentagon $N=\{\kappa_1,\kappa_2\}$; for a pentagonal join with $\tau=t/\rho$, after scaling
the $Y_i$ to the common radius $\rho$, all inner distances and both cross distances are determined,
$r_X^2=\rho^2(1+\tau^2)$, and
\begin{equation}\label{eq:Ntau}
N(X)=\Big\{\frac{\nu}{1+\tau^2}:\nu\in\bigcup N(Y_i)\Big\}\cup\Big\{\frac{2+\kappa_1\tau^2}{1+\tau^2},\frac{2+\kappa_2\tau^2}{1+\tau^2}\Big\};
\end{equation}
for $(J)(F,F')$ we have $N=N(F)\cup N(F')\cup\{2\}$. Two finite subsets of Euclidean spaces with the same distance
matrix are isometric, so the tree and the $\tau_j$ determine $X$ up to similarity, and every element of $N(X)$
is a rational function of the $\tau_j$ whose denominator is a product of factors $1+\tau_j^2>0$.

\emph{Admissible set.} The conditions are \eqref{eq:Fcond} at each pentagonal join, divided by $\rho^2$:
$2+\kappa_1\tau^2,2+\kappa_2\tau^2,2+2\tau^2\notin\bigcup N(Y_i)$; and at the top $1\notin N(X)$ in case (A),
$1+\sigma^2\notin N(X)\cup\sigma^2N(X')$ with $\sigma=r_{X'}/r_X$ in case (B), and \eqref{eq:Qstar} in case (C). After clearing
denominators each is a polynomial inequation $p\ne0$. The admissible set is non-empty: choose the parameters
from the leaves upwards. At a pentagonal join whose blocks are fixed, each condition $2+\kappa_j\tau^2\ne\nu$ or
$2+2\tau^2\ne\nu$ excludes at most one $\tau>0$. The top conditions restrict the two (or four) members of $\F$ at
the top only through their $N$-sets, because $N(X)=N(F)\cup N(F')\cup\{2\}$ and $2\notin\{1,\frac95,\frac65,\frac{12}5,\frac85\}$. If
such an $F$ is a pentagon, $N(F)=\{\kappa_1,\kappa_2\}$ consists of irrational numbers. If it is a pentagonal join with
parameter $\tau$, then by \eqref{eq:Ntau} a condition $c\notin N(F)$, with $c$ one of the five rational numbers,
reads $\nu\ne c(1+\tau^2)$ and $(\kappa_j-c)\tau^2\ne c-2$, each excluding at most one $\tau>0$ since $\kappa_j\ne c$. In case (B)
the conditions $1+\sigma^2\ne\nu$ and $1+\sigma^2\ne\sigma^2\nu'$ each exclude at most one $\sigma>0$ (for $\nu'=1$ there is no
solution). So admissible parameters exist, and hence none of the finitely many polynomials vanishes
identically. The complement of the zero set of a non-zero polynomial is open and dense.

\emph{Counting.} By Theorem~\ref{thm:FN}(D) a member of $\N$ of dimension $20k+4$ has exactly $k$ joins. In (B),
$\dim X+\dim X'=20k+8$ gives $k(X)+k(X')=k$, plus $\sigma$; in (C), $\dim X+\dim Y=20k+8$ gives $k(X)+k(Y)=k$.

\emph{Case (D).} Fix the blocks. The conditions are $A^2\ne\nu s_i$ and $B^2\ne\nu s_i$ for $\nu\in N(B_i)$, $B_i$ fat. For
$d\equiv17$ and fixed $\lambda$ they read $(2-\nu)\rho\ne\nu(s_i-\rho)-(A^2-2\rho)$, and similarly with $B$. If $\nu\ne2$ each
excludes at most one $\rho$. If $\nu=2$ the condition does not involve $\rho$ and always holds, because
\begin{align*}
A^2-2s_i&=4(\lambda+1),\ 2(\lambda+1)(\lambda-1),\ \frac{2(\lambda+1)(1-\lambda)}{\lambda^2},\ \frac{4(\lambda-1)}{\lambda},\\
B^2-2s_i&=\frac{2(\lambda+1)^2}{\lambda},\ \frac{2(\lambda+1)(\lambda-1)^2}{\lambda},\ \frac{2(\lambda+1)^2(1-\lambda)}{\lambda^2},\ -\frac{2(\lambda-1)^2}{\lambda}
\end{align*}
for $i=1,2,3,4$, and none of these vanishes for $\lambda\notin\{0,\pm1\}$. For $d\equiv13$, on the arc $s_1=0$ the six
ratios are \eqref{eq:P3ratios}, and on the arc $s_2=0$ we have $A^2=2(\lambda+1)(\lambda-1)$,
$B^2=2(\lambda+1)(\lambda-1)^2/\lambda$ and
\begin{gather*}
\frac{A^2}{s_1}=\frac{2(\lambda-1)}{\lambda-3},\quad \frac{B^2}{s_1}=\frac{2(\lambda-1)^2}{\lambda(\lambda-3)},\quad
\frac{A^2}{s_3}=\frac{2\lambda^2}{\lambda^2+1},\\ \frac{B^2}{s_3}=\frac{2\lambda(\lambda-1)}{\lambda^2+1},\quad
\frac{A^2}{s_4}=\frac{2\lambda(\lambda+1)}{(\lambda-1)(\lambda+2)},\quad \frac{B^2}{s_4}=\frac{2(\lambda+1)}{\lambda+2}.
\end{gather*}
All twelve ratios are non-constant rational functions of $\lambda$, so each condition excludes finitely many $\lambda$.
Counting: $\sum\dim B_i=d-1$ gives $\sum k(B_i)=k$ in both cases, to which $\lambda$, resp.\ $\lambda$ and $\rho$, are added.

\emph{$k=0$.} $\N$ contains in dimension $4$ only $\PP$, so (A) gives $\PP$ with its centre and (C) gives
$Q(\PP,\PP)$; (B) gives $\PP_1\cup\PP_\rho$ as in Theorem~\ref{thm:classification}.
\end{proof}

\begin{remark}[on the word ``parameters'']
Theorem~\ref{thm:parameters} asserts that the extremal sets with a given tree are the images of an open dense
set of parameters; it does not assert that different parameters give non-similar sets, nor that different
trees give different sets. Injectivity is proved for $d=8$ (Proposition~\ref{prop:d8}) and for $d=24$
(Proposition~\ref{prop:d24} below); in general it is open (Problem~\ref{prob:injective}). The four arcs in
case (D) for $d\equiv13$ are permuted by the symmetries of the self-complementary path, and we do not claim
that sets from different arcs are non-similar.
\end{remark}

\subsection{\texorpdfstring{Dimension $24$}{Dimension 24}}

\begin{proposition}\label{prop:d24}
Up to similarity the $56$-point s.i.\ sets in $\R^{24}$ are exactly the sets $S_t$ consisting of
\begin{itemize}
\item five copies of $\PP_1$ in five mutually orthogonal $4$-flats, whose centres are the vertices of a regular
pentagon of radius $t$ in a plane $\Pi$ orthogonal to these flats;
\item a regular pentagon of radius $\sqrt{1+t^2}$ concentric with the pentagon of centres, in a plane orthogonal to
all the previous flats;
\item the common centre $o$;
\end{itemize}
where $t^2\in(0,\infty)\setminus\{\varphi/\kappa_1,\varphi/\kappa_2,\varphi/2,\varphi^{-2},\varphi^2,1\}$. Moreover $S_t$ and $S_{t'}$ are similar only
if $t=t'$.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:extremal-residues}(A), $S=X\cup\{c_X\}$ with $X\in\N$ of dimension $24$. By Theorem~\ref{thm:FN},
$X=(J)(F,F')$ with $\dim F+\dim F'=24$ and both dimensions $\equiv2\pmod{20}$, so the dimensions are $22$ and $2$:
$F'$ is a regular pentagon and $F$ a pentagonal join of five members of $\N$ whose dimensions, each $\equiv4$, sum
to $20$, i.e.\ of five copies of $\PP$. Normalise $\rho=1$; $N(\PP)=\{\kappa_1,\kappa_2,2\}$. Condition \eqref{eq:Fcond}:
$2+\kappa_jt^2\notin\{\kappa_1,\kappa_2,2\}$; since $2+\kappa_jt^2>2>\kappa_1$ this means $2+\kappa_jt^2\ne\kappa_2$, i.e.\
$t^2\ne(\kappa_2-2)/\kappa_j=\varphi/\kappa_j$; and $2+2t^2\ne\kappa_2$, i.e.\ $t^2\ne\varphi/2$. Then $r_F^2=1+t^2$ and $F'$ is a regular
pentagon of that radius, concentric, in an orthogonal plane. Condition $1\notin N(X)=N(F)\cup\{\kappa_1,\kappa_2,2\}$: by
\eqref{eq:Ntau}, $\nu/(1+t^2)=1$ for $\nu\in\{\kappa_1,\kappa_2,2\}$ means $t^2\in\{\varphi^{-2},\varphi^2,1\}$, while $(2+\kappa_jt^2)/(1+t^2)=1$
is impossible. The set has $50+5+1=56$ points and dimension $5\cdot4+2+2=24$.

\emph{Non-similarity.} The $1540$ pairs of $S_t$ realise the following formal squared distances, with
multiplicities: $\kappa_1$, $\kappa_2$, $2$ inside the copies of $\PP_1$ ($50$, $50$, $125$); $2+\kappa_1t^2$ between copies of
$\PP_1$ with adjacent centres ($500$) and $2+\kappa_2t^2$ between the others ($500$); $2(1+t^2)$ between $F$ and $F'$
($250$); $\kappa_1(1+t^2)$ and $\kappa_2(1+t^2)$ inside $F'$ ($5$ and $5$); and $1+t^2$ from the centre ($55$). We claim that
the two cross values $2+\kappa_jt^2$ are different from all other formal values. They differ from each
other, from $\kappa_1,\kappa_2,2$ by the admissibility conditions, from $2(1+t^2)$ since $\kappa_j\neq2$, from $1+t^2$ since
$2+\kappa_jt^2>1+t^2$, and from $\kappa_i(1+t^2)$: the equation $2+\kappa_jt^2=\kappa_i(1+t^2)$ means
$(\kappa_j-\kappa_i)t^2=\kappa_i-2$, which has no solution for $i=j$ (as $\kappa_i\ne2$), none for $(i,j)=(1,2)$ (the right
side is negative and the left positive) and none for $(i,j)=(2,1)$ (the right side is positive and the left
negative). Next, $2(1+t^2)$ differs from $\kappa_1$ and $2$ (it exceeds $2$), from $\kappa_2$ (as $t^2\ne\varphi/2$), and from
$\kappa_i(1+t^2)$ and $1+t^2$. So every actual squared distance other than $2+\kappa_1t^2$ and $2+\kappa_2t^2$ is either
$2(1+t^2)$, occurring $250$ times, or a union of formal values among $\kappa_1,\kappa_2,2,\kappa_1(1+t^2),\kappa_2(1+t^2),1+t^2$,
occurring at most $50+50+125+5+5+55=290$ times. Hence $2+\kappa_1t^2$ and $2+\kappa_2t^2$ are exactly the squared
distances occurring at least $500$ times, and their ratio
\[
\frac{2+\kappa_2t^2}{2+\kappa_1t^2}
\]
is a similarity invariant. Its derivative with respect to $t^2$ is $2(\kappa_2-\kappa_1)/(2+\kappa_1t^2)^2>0$, so it determines $t$.
\end{proof}

The excluded values are $\varphi/\kappa_1=\varphi^2/\sqrt5\approx1.171$, $\varphi/\kappa_2=1/\sqrt5\approx0.447$, $\varphi/2\approx0.809$,
$\varphi^{-2}\approx0.382$, $\varphi^2\approx2.618$ and $1$. We checked numerically that $S_t$ is s.i.\ for ten random admissible
values of $t$, that each of the six excluded values produces a triple with three equal or three distinct
distances, and that the multiplicities are as stated (Section~\ref{sec:computations}).

\subsection{The other residues}

For the residues $d\equiv2,3,6,7,11,15\pmod{20}$, where $v(d)=\lfloor\frac94d\rfloor+2$ with $\Def(S)=\frac12$ or $\frac34$, the
same method applies but more block structures occur. For instance, for $\Def=\frac12$ the partition is of type
$K_2$ with $e=0$ and $\{\delta_1,\delta_2\}=\{0,\frac12\}$, or of type $P_4$ with $e=1$ and $\sum\delta_i=\frac14$; the latter is
impossible, so for $d\equiv2,6\pmod{20}$ every extremal set is a concentric union of a point or a member of $\N$
with a spherical s.i.\ set of deficit $\frac12$. By Lemma~\ref{lem:S}, spherical sets with $\delta=\frac12$ have dimension
$\equiv2\pmod{20}$, but they need not be right-free, and their structure (type $K_2$ with $e=0$ and deficits $\{\frac12,1\}$
for the right-free blocks, or type $C_5$) involves right-free sets of deficit $1$, whose classification requires
an extension of Theorem~\ref{thm:FN}. We leave these residues, and those with $\Def\ge1$, open
(Problem~\ref{prob:classify}); Theorem~\ref{thm:classification} settles $d\le9$.

\section{Examples and computations}\label{sec:examples}

In this section we work out several examples in detail. They illustrate the general theory, show that
the extremal sets are far from unique in larger dimensions, and give explicit values of the exceptional
parameters.

\subsection{Distance statistics of extremal sets}

Table~\ref{tab:stats} lists, for representatives of the extremal sets in small dimensions, the number $k$ of
distinct distances and the multiplicities of the distances (the numbers of pairs realising each distance).
For the one-parameter families the numbers refer to the parameter value shown, which is generic in the
sense that no two formal distances coincide. A set has an \emph{apex} if one of its points is equidistant from
all the others. None of the sets in the table contains three collinear points, and none of them is
spherical.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{rllrrl}
\toprule
$d$ & set & parameter & $n$ & $k$ & multiplicities\\
\midrule
5 & (5a) & $s=0.8$ & 12 & 5 & $1,10,10,20,25$\\
5 & (5b) & $\rho=0.8$ & 12 & 7 & $1,5,5,5,5,10,35$\\
5 & (5c), apex & $t=2$ & 12 & 5 & $10,10,10,11,25$\\
5 & (5d), apex & $t=2$ & 12 & 7 & $5,5,5,5,5,11,30$\\
5 & $Q(\Pent,\Pent)$ & -- & 12 & 6 & $5,5,5,5,15,31$\\
6 & $\PP_1\cup P'_\rho$ & $\rho=0.8$ & 15 & 6 & $5,5,10,10,25,50$\\
7 & (7a) & $\rho=0.8$ & 17 & 8 & $1,5,5,10,10,10,25,70$\\
7 & (7b), apex & $t=2$ & 17 & 8 & $5,5,10,10,10,16,25,55$\\
7 & $Q(\Pent,\PP)$ & -- & 17 & 7 & $5,5,10,10,25,25,56$\\
7 & $Q(\PP,\Pent)$ & -- & 17 & 7 & $5,5,10,10,20,25,61$\\
8 & $\PP_1\cup\PP'_\rho$ & $\rho=0.8$ & 20 & 7 & $10,10,10,10,25,25,100$\\
9 & $Q(\PP,\PP)$ & -- & 22 & 8 & $10,10,10,10,25,25,30,111$\\
10 & $(K)(Z7_0,\PT)$ & generic & 23 & 12 & $1,5,5,5,5,10,10,10,10,25,55,112$\\
11 & $(K)(Z7_0,\PP)$ & generic & 26 & 11 & $5,5,10,10,10,10,10,25,25,55,160$\\
12 & $Q(Z7_0,\PP)$ & generic & 28 & 12 & $5,5,10,10,10,10,10,25,25,36,55,177$\\
13 & path join, $\mathrm{pt},\PP,\PP,\PP$ & $\lambda=2$ & 31 & 11 & $10^6,25^3,120,210$\\
17 & path join, $\PP^4$ & $\lambda=2,\rho=1$ & 40 & 14 & $10^8,25^4,300,300$\\
20 & $H_1\cup\{c\}$, apex & $t^2=\frac12$ & 46 & 6 & $45,45,45,100,400,400$\\
\bottomrule
\end{tabular}
\caption{Distance statistics of extremal s.i.\ sets ($10^6$ means six distances of multiplicity $10$).}
\label{tab:stats}
\end{table}

Several features are visible. The sets with an apex are exactly those whose last construction step is
``adding the centre''. For $d\ge6$ the largest multiplicity belongs to a cross distance of the top-level block
partition (for $d=5$ it may instead be the distance $\sqrt2$ between the two pentagons of $\PP_1$); this is why
multiplicities can serve as similarity invariants (Propositions~\ref{prop:d8}, \ref{prop:d24} and~\ref{prop:d20}).
The number of distinct distances is small compared with the number of points, but usually well above the
minimum $D_2(n)$ of Theorem~\ref{thm:few}: $Q(\PP,\PP)$ has $8$ distances while $D_2(22)=4$, and the path join in
dimension $17$ has $14$ while $D_2(40)=5$. The set $H_1\cup\{c\}$ in dimension $20$ is an exception, with six distances
against $D_2(46)=5$.

\subsection{Dimension twenty}

Here $v(20)=46$ and $\Def=1$. Unlike the residues treated in Section~\ref{sec:families}, several block structures
are possible, and we exhibit two of them.

\begin{proposition}\label{prop:d20}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $t>0$ let $H_1(t)=(C)(\Pent,\PP,\PP,\PP,\PP;t)$ with all blocks of radius $1$, and let $c$ be its centre. Then
$H_1(t)\cup\{c\}$ is an s.i.\ set with $46$ points in $\R^{20}$ if and only if
\[
t^2\notin\{\varphi/\kappa_1,\ \varphi/\kappa_2,\ \varphi^{-2},\ \varphi^2,\ 1\}.
\]
These sets determine exactly six distinct distances, and $H_1(t)\cup\{c\}$ and $H_1(t')\cup\{c\}$ are similar only if $t=t'$.
\item For $\lambda=2$ and all but finitely many $\rho>0$, the path join $\Pi(2,\rho;Z7_0,\PP,\PP,\PP)$ is an s.i.\ set with $46$
points in $\R^{20}$ determining eighteen distinct distances \textup{(}for generic parameters\textup{)}. In particular $\R^{20}$
contains extremal s.i.\ sets of at least two different combinatorial types.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) $H_1(t)$ has $5+40=45$ points and dimension $2+16+2=20$. By Construction~\ref{con:C} it is s.i.\ iff
$2+\kappa_jt^2\notin\{\kappa_1,\kappa_2,2\}$, i.e.\ $t^2\ne\varphi/\kappa_j$ ($j=1,2$), using $\kappa_2-2=\varphi$ and $2+\kappa_jt^2>2>\kappa_1$. Adding the
centre requires $1\notin N(H_1(t))$; by \eqref{eq:NC} with $\rho=1$ this excludes $1+t^2\in\{\kappa_1,\kappa_2,2\}$, i.e.\
$t^2\in\{\varphi^{-2},\varphi^2,1\}$, since $(2+\kappa_jt^2)/(1+t^2)\ne1$. Right-freeness of $H_1(t)$ is not needed, so $t^2=\varphi/2$ is
admissible. The distinct squared distances are $\kappa_1,\kappa_2,2$ (inside the blocks), $2+\kappa_1t^2,2+\kappa_2t^2$ (across)
and $1+t^2$ (from the centre), with multiplicities $45,45,100,400,400,45$: inside the blocks there are
$5+40=45$ pairs at $\kappa_1$, as many at $\kappa_2$, and $4\cdot25$ at $2$; across, the five pairs of blocks with
adjacent centres contribute $2\cdot50+3\cdot100=400$ pairs, and so do the five non-adjacent pairs. The two cross
values differ from each other, from $\kappa_1,\kappa_2,2$ (admissibility) and from $1+t^2$ (they are larger). So they
are the only squared distances occurring at least $400$ times (the others occur at most $45+45+100+45=235$ times),
and as in Proposition~\ref{prop:d24} the ratio $(2+\kappa_2t^2)/(2+\kappa_1t^2)$ is a similarity invariant which is
strictly increasing in $t^2$.

(b) $Z7_0$ is a centred s.i.\ set with $16$ points in dimension $7$, i.e.\ deficit $\frac34$, so the path join has
$16+30=46$ points, dimension $7+12+1=20$ and deficit $\Def=\frac14+\frac34=1$ (Table~\ref{tab:deficits}). By
Construction~\ref{con:P} ($\Pi_4$) it is s.i.\ for all but finitely many $\rho$. The number of distances was
computed for a random admissible choice (Section~\ref{sec:computations}). The sets in (a) have six distances
and those in (b) have eighteen for generic parameters, so they are not similar. They also arise from different
block structures: the sets in (a) have a block partition of type $K_2$ with $e=0$ (the centre and $H_1(t)$), and those
in (b) one of type $P_4$ with $e=1$.
\end{proof}

By Table~\ref{tab:deficits}, an extremal set in $\R^{20}$ has a block partition of one of the following kinds:
type $K_2$ with $e=0$ and deficits $\{0,1\}$ (a point or a member of $\N$ together with a spherical set of deficit $1$);
or type $P_4$ with $e=1$ and deficits $\{\frac34,0,0,0\}$, where the block of deficit $\frac34$ has dimension $7$ or $11$
and the others are points or copies of $\PP$ (dimensions $7+4+4+4$ or $11+4+4+0$). The first kind involves spherical
sets of deficit $1$ in dimensions $20$ and $16$; whether the latter exist is part of Problem~\ref{prob:centred}.
A complete classification in dimension $20$ therefore depends on that problem.

\subsection{The parameter arcs in dimension thirteen}

For $d=13$ the extremal sets are the path joins of Theorem~\ref{thm:extremal-residues}(D) with one point and
three copies of $\PP$ (the only member of $\N$ of dimension $4$). On the arc $s_1=0$ ($\rho=0$, $\frac12<\lambda<3$, $\lambda\ne1$)
the conditions are that the six ratios \eqref{eq:P3ratios} avoid $N(\PP)=\{\kappa_1,\kappa_2,2\}$. Solving the
eighteen equations, one finds that the ratio $2$ is attained only at excluded values of $\lambda$ and that
exactly six values of $\lambda$ in $(\frac12,3)\setminus\{1\}$ are exceptional:
\[
\lambda\approx0.5852,\quad 0.6370,\quad \tfrac{\kappa_1}2\approx0.6910,\quad \tfrac{\kappa_2}2\approx1.8090,\quad 1+\tfrac2{\sqrt5}\approx1.8944,\quad 2.1954 .
\]
For instance $B^2/s_3=2\lambda/(2\lambda-1)=\kappa_j$ gives $\lambda=\kappa_j/(2\kappa_j-2)$, which is $\kappa_2/2$ for $j=1$ and $\kappa_1/2$ for
$j=2$ by \eqref{eq:kappa}, and $A^2/s_2=4/(3-\lambda)=\kappa_2$ gives $\lambda=3-4/\kappa_2=1+2/\sqrt5$. On the arc $s_2=0$
($\rho=(\lambda+1)(\lambda-3)$, $\lambda<-2$ or $\lambda>3$) the exceptional values are
\[
\lambda\approx-3.4721=1-2\sqrt5,\quad -3.2361=-1-\sqrt5,\quad -2.6730,\quad 3.8212,\quad 4.5101,\quad 5.4721=1+2\sqrt5 .
\]
Each of the four arcs of Theorem~\ref{thm:extremal-residues}(D) thus splits into finitely many open intervals of
admissible parameters, and the extremal sets in $\R^{13}$ form a one-parameter family (possibly with
repetitions between arcs).

\subsection{Small right-free sets}

Let $\rho(a)$ be the largest size of a right-free centred s.i.\ set of dimension $a$ with at least two points.
These numbers enter the construction of spherical sets through the join $(J)$, which needs right-free
ingredients.

\begin{proposition}\label{prop:rho}
For $a\le12$,
\[
\begin{array}{c|cccccccccccc}
a & 1&2&3&4&5&6&7&8&9&10&11&12\\\hline
\rho(a) & 2&5&6&8&11&12\text{--}13&15&17&20&21\text{--}22&23&26
\end{array}
\]
\end{proposition}

\begin{proof}
\emph{Upper bounds.} A right-free set of dimension $a$ with $n$ points has deficit $\delta=\frac94a+1-n\equiv\frac a4\pmod1$, and
$\delta\ge\frac12$ (Proposition~\ref{prop:P7}). By Lemma~\ref{lem:S}(ii), $\delta\le\frac54$ only if $\delta=\frac12$ and $a\equiv2$, or
$\delta=1$ and $a\equiv0$, $a\ge20$, or $\delta=\frac54$ and $a\equiv1,5,9\pmod{20}$. Hence, for $a\le12$: $\delta\ge\frac54$ if $a\in\{1,5,9\}$;
$\delta\ge\frac12$ if $a=2$; $\delta\ge\frac74$ if $a\in\{3,7,11\}$; $\delta\ge2$ if $a\in\{4,8,12\}$; and $\delta\ge\frac32$ if $a\in\{6,10\}$. This gives
the upper bounds $2,5,6,8,11,13,15,17,20,22,24,26$; the bound $\rho(11)\le23$ is proved by the direct count in
Proposition~\ref{prop:directcount} below.

\emph{Lower bounds.} The following right-free centred sets (with generic parameters) have the stated sizes:
the pair ($a=1$), the pentagon ($2$), $Y_t=(V)(\Pent,\mathrm{pt})$ ($3$, $6$ points), $(V)(\PT,\mathrm{pt})$ ($4$, $8$), $W_t=(V)(\PP,\mathrm{pt})$
($5$, $11$), $(V)(W_t,\mathrm{pt})$ ($6$, $12$), $(V)(\Pent,\PP)$ with equal radii ($7$, $15$), $(V)(\PT,\PP)$ with equal radii ($8$, $17$),
$R9_0=(V)(\PP,\PP)$ ($9$, $20$), $(V)(R9_0,\mathrm{pt})$ ($10$, $21$), $(V)(Z7_0,\PT)$ with equal radii ($11$, $23$) and $(V)(Z11_0,\mathrm{pt})$
($12$, $26$). All offset joins are right-free for generic parameters by the genericity discussion in
Section~\ref{sec:constructions}, and the sizes follow from Construction~\ref{con:V}.
\end{proof}

The bookkeeping program of Remark~\ref{rem:centredDP} also gives $\rho(11)\le23$, and leaves $\rho(6)$ and $\rho(10)$ undecided.

\subsection{Dimensions ten to twelve}

The extremal sets of Table~\ref{tab:extremal} for $d=10,11,12$ are built from the $16$-point set
$Z7_0=(J)(\Pent,W_t)$. By Lemma~\ref{lem:K}(K7) the sets $Z7_0$ (with $W_t$ right-free) are all the spherical s.i.\ sets
with $16$ points in dimension $7$: each consists of a regular pentagon $P''$ together with the pyramid $W_t$ over a double pentagon, the
pentagon $P''$ having the centre and radius of the circumsphere of $W_t$ and lying in a plane orthogonal to
$\aff W_t$. For $d=10$ one adds, concentrically and orthogonally, a pentagon with its two poles ($23=16+7$ points); for
$d=11$ a double pentagon ($26=16+10$); and for $d=12$ one forms the path configuration $Q(Z7_0,\PP)$ ($28=2+16+10$). In
each case the admissible parameters are the complement of finitely many algebraic values of $t$ (the parameter
of $W_t$) and of the scaling parameter. By Theorem~\ref{thm:B} these sizes are optimal: $v(10),v(11),v(12)=23,26,28$.
The classification of the extremal sets in these dimensions is open. For $d=11$, by
Table~\ref{tab:deficits} an extremal set has a block partition of type $K_2$ with $e=0$ and deficits $\{0,\frac34\}$ or of
type $P_4$ with $e=1$ and deficits $\{\frac12,0,0,0\}$, the latter occurring with dimensions $2+4+4+0$, i.e.\ as path joins
with blocks $\Pent,\PP,\PP$ and one point.

\begin{example}[an extremal set in $\R^{11}$ of path type]\label{ex:d11path}
The path join $\Pi(\lambda,0;\mathrm{pt},\Pent,\PP,\PP)$ on the arc $s_1=0$ has $1+5+10+10=26=v(11)$ points and dimension
$2+4+4+1=11$, and it is s.i.\ for all but finitely many $\lambda\in(\frac12,3)$ by \eqref{eq:P3ratios}. So in $\R^{11}$, too, there
are extremal sets of two different combinatorial types: concentric unions $(K)(Z7_0,\PP)$ and path joins.
\end{example}

\subsection{A direct count in dimensions at most twelve}\label{sec:directcount}

The proof of Theorem~\ref{thm:B} rests on the deficit calculus of Section~\ref{sec:upper}. In small dimensions
the upper bounds can also be obtained by a direct count, which uses only Proposition~\ref{prop:P7} and the
rigidity Lemmas~\ref{lem:types}, \ref{lem:R} and~\ref{lem:C}. Besides giving an independent check of
Theorems~\ref{thm:B} and~\ref{thm:C} for $d\le12$, it improves the bound for right-free sets in dimension $11$.

Let $\bar c(a)$ and $\bar\rho(a)$ be the numbers in the following table.
\[
\begin{array}{c|ccccccccccccc}
a & 0&1&2&3&4&5&6&7&8&9&10&11&12\\\hline
\bar c(a) & 1&2&5&7&10&11&13&16&18&20&22&25&27\\
\bar\rho(a) & -&2&5&6&8&11&13&15&17&20&22&23&26
\end{array}
\]
Put $g(a)=\bar c(a)-1$, so $g(0),\dots,g(11)=0,1,4,6,9,10,12,15,17,19,21,24$. For $s\ge0$ define
\begin{itemize}
\item $G(s)$: the maximum of $\sum_ig(a_i)$ over all finite multisets of positive integers $a_i$ with $\sum a_i\le s$;
\item $G_2(s)$: the same maximum over multisets with at most two elements;
\item $G^*(s)$: the same maximum over multisets with at least two elements and $\sum a_i=s$;
\item $G_5(s)$: the same maximum over multisets with exactly five elements and $\sum a_i=s$.
\end{itemize}
From the recursion $G(s)=\max\{g(s),\max_{1\le j\le s/2}(G(j)+G(s-j))\}$ one finds
\[
\begin{array}{c|cccccccccccc}
s&0&1&2&3&4&5&6&7&8&9&10&11\\\hline
G(s)&0&1&4&6&9&10&13&15&18&19&22&24\\
G_2(s)&0&1&4&6&9&10&13&15&18&19&21&24\\
G^*(s)&-&-&2&5&8&10&13&15&18&19&22&24\\
G_5(s)&-&-&-&-&-&5&8&11&14&17&20&-
\end{array}
\]
For instance $G(6)=g(4)+g(2)$, $G(8)=2g(4)$, $G(10)=2g(4)+g(2)$ (the composition $4+4+2$), $G_2(10)=\max\{21,1+19,4+17,6+15,9+12,10+10\}=21$,
$G(11)=g(11)=24$, and $G_5(s)$ is attained by the composition of $s$ into five parts that are as equal as possible ($G_5(9)=4g(2)+g(1)$).

\begin{proposition}\label{prop:directcount}
For $0\le a\le12$, $c(a)\le\bar c(a)$ and $\rho(a)\le\bar\rho(a)$ \textup{(}for $a\ge1$\textup{)}. Consequently $v(d)$ is at most the value given by Theorem~\ref{thm:B}
for every $d\le12$, and $\rho(11)=23$.
\end{proposition}

\begin{proof}
Let $X$ be a centred s.i.\ set of dimension $a\ge2$ with $n$ points, and take a block partition of type $K_2$, $P_4$
or $C_5$. The blocks are centred s.i.\ sets of dimensions $a_i$ with $\sum a_i=a-e$; a block of dimension $0$ is a
singleton, and by induction on $a$ a block of dimension $a_i<a$ has at most $\bar c(a_i)=1+g(a_i)$ points. By
Lemmas~\ref{lem:types} and~\ref{lem:R} and the proof of Proposition~\ref{prop:P7}, exactly one of the following holds.
\begin{itemize}
\item ($K_2$, $e=1$): $n\le2+G_2(a-1)$.
\item ($K_2$, $e=0$): both blocks are right-free with at least two points and $a_1+a_2=a$ with $a_i\ge1$, so
$n\le\max_{a_1+a_2=a}(\bar\rho(a_1)+\bar\rho(a_2))$; in this case $X$ is not right-free.
\item ($P_4$): $e\ge2$, so $n\le4+G(a-2)$.
\item ($C_5$, $e=2$): by Lemma~\ref{lem:R} either all five blocks are singletons (so $a=2$ and $n=5$), or all five are
fat and $n\le5+G_5(a-2)$, which requires $a\ge7$.
\item ($C_5$, $e\ge3$): $n\le5+G(a-3)$.
\end{itemize}
For right-free sets the case ($K_2$, $e=0$) does not occur. Together with $c(0)=1$, $c(1)=\rho(1)=2$ (a centred set on
a line lies on a $0$-sphere) and Proposition~\ref{prop:P7}, i.e.\ $c(a)\le\lfloor\frac94a+1\rfloor$ and
$\rho(a)\le\lfloor\frac94a+\frac12\rfloor$, this gives Table~\ref{tab:direct}, in which each row lists the five bounds in the
order of the cases above. Every entry uses only values of $\bar c$ and $\bar\rho$ at smaller arguments, so the
induction is well founded.

For the bound on $v(d)$, the values for $d\in\{2,3,4,6,7,8,9,11\}$ are those of Theorem~\ref{thm:A}. Let $d\in\{1,5,10,12\}$ and
let $S$ be s.i.\ of dimension exactly $d$ (smaller dimensions are covered by monotonicity of the table). Take a
block partition; all blocks are centred and $\sum a_i=d-e$.
\begin{itemize}
\item ($K_2$, $e=0$): $n\le\max_{a_1+a_2=d,\ a_i\ge0}(\bar c(a_1)+\bar c(a_2))$;
\item ($K_2$, $e=1$): $n\le2+G_2(d-1)$;
\item ($P_4$, $e=1$): by Lemma~\ref{lem:C} at most two blocks are singletons, so at least two $a_i$ are positive
and $n\le4+G^*(d-1)$; for $d=1$ this case is impossible;
\item ($P_4$, $e\ge2$): $n\le4+G(d-2)$;
\item ($C_5$): $e\ge2$, so $n\le5+G(d-2)$.
\end{itemize}
For $d=1$ this gives $\max\{2+1,2\}=3$. For $d=5$: $\max\{12,11,12,10,11\}=12$, where the first entry is
$\max\{11+1,10+2,7+5\}$ and $G^*(4)=8$. For $d=10$: $\max\{23,21,23,22,23\}=23$, the first entry being
$\max\{22+1,20+2,18+5,16+7,13+10,11+11\}$. For $d=12$: $\max\{28,26,28,26,27\}=28$, the first entry being
$\max\{27+1,25+2,22+5,20+7,18+10,16+11,13+13\}$. Finally $\rho(11)\ge23$ by Proposition~\ref{prop:rho}.
\end{proof}

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{rcccccc|cc}
\toprule
$a$ & $K_2,e{=}1$ & $K_2,e{=}0$ & $P_4$ & $C_5,e{=}2$ & $C_5,e{\ge}3$ & (P1)/(P2) & $\bar c(a)$ & $\bar\rho(a)$\\
\midrule
2 & 3 & 4 & 4 & 5 & -- & 5/5 & 5 & 5\\
3 & 6 & 7 & 5 & -- & 5 & 7/7 & 7 & 6\\
4 & 8 & 10 & 8 & -- & 6 & 10/9 & 10 & 8\\
5 & 11 & 11 & 10 & -- & 9 & 12/11 & 11 & 11\\
6 & 12 & 13 & 13 & -- & 11 & 14/14 & 13 & 13\\
7 & 15 & 16 & 14 & 10 & 14 & 16/16 & 16 & 15\\
8 & 17 & 18 & 17 & 13 & 15 & 19/18 & 18 & 17\\
9 & 20 & 20 & 19 & 16 & 18 & 21/20 & 20 & 20\\
10 & 21 & 22 & 22 & 19 & 20 & 23/23 & 22 & 22\\
11 & 23 & 25 & 23 & 22 & 23 & 25/25 & 25 & 23\\
12 & 26 & 27 & 26 & 25 & 24 & 28/27 & 27 & 26\\
\bottomrule
\end{tabular}
\caption{The direct count: the five case bounds, the bounds of Proposition~\ref{prop:P7}, and the resulting
values. The right-free bound $\bar\rho(a)$ is the minimum of the (P2) bound and the maximum of the four columns other than
$K_2,e{=}0$.}
\label{tab:direct}
\end{table}

\begin{remark}
The direct count reproduces the upper bounds of Theorem~\ref{thm:C} for $a\le12$ (including the bounds
$c(8)\le18$ and $c(12)\le27$, which are not known to be attained) and shows by hand that $\rho(11)=23$, a value which
Lemma~\ref{lem:S} alone does not give (it gives $\rho(11)\le24$; the bookkeeping program of Remark~\ref{rem:centredDP}
gives $23$ by computer). It does not decide $\rho(6)\in\{12,13\}$ and
$\rho(10)\in\{21,22\}$. The method becomes unwieldy beyond $d=12$: the number of compositions grows, and the
cases in which two blocks of large deficit are combined are exactly those that the deficit calculus handles
uniformly.
\end{remark}

\section{Few distinct distances}\label{sec:few}

Distinct-distance problems under local conditions go back to Erd\H{o}s \cite{Erdos1946} and have been
studied intensively in recent years \cite{PohoataSheffer2019,FishPohoataSheffer2020,FishLundSheffer2019,PhamShen2026,Avezzano2026};
for the unconditional planar problem see \cite{GuthKatz2015}, and for sets with few distances in high
dimensions \cite{BannaiBannaiStanton1983,Blokhuis1984tract,PetrovPohoata2021,GlazyrinYu2018}. Here we
ask how few distinct distances an s.i.\ set can determine. Let $f(2j)=5^j$ and $f(2j+1)=2\cdot5^j$, so that
$f=1,2,5,10,25,50,125,\dots$

\begin{lemma}\label{lem:fewblocks}
In a block partition of an s.i.\ set of type $K_2$, each block determines at most $k-1$ of the $k$ distances
of $S$; of type $P_4$ or $C_5$, each block determines at most $k-2$ of them.
\end{lemma}

\begin{proof}
This is Lemma~\ref{lem:cross}: in type $K_2$ the cross distance $D$ does not occur inside a block, and in the
types $P_4$, $C_5$ neither $A$ nor $B$ does.
\end{proof}

\begin{theorem}\label{thm:few}
\begin{enumerate}[label=\textup{(\alph*)}]
\item An s.i.\ set with at most $k$ distinct distances has at most $f(k)$ points. Equivalently, an $n$-point s.i.\
set determines at least $D_2(n)$ distinct distances, where $D_2(n)$ is the least $k$ with $f(k)\ge n$:
$D_2(n)=2j+1$ for $5^j<n\le2\cdot5^j$ and $D_2(n)=2j+2$ for $2\cdot5^j<n\le5^{j+1}$.
\item For every $k\ge1$ there is an s.i.\ set with $f(k)$ points and exactly $k$ distinct distances. Hence
$D_2(n)$ is the exact minimum for every $n\ge2$, and $D_2(n)=2\log_5n+O(1)$.
\item Let $m(k)$ be the smallest dimension of an s.i.\ set with $f(k)$ points and $k$ distinct distances. Then
\[
m(1)=1,\qquad m(2j)=\frac{5^j-1}2,\qquad m(2j+1)=5^j-\frac{5^{j-1}+1}2\qquad(j\ge1),
\]
that is, $m=1,2,4,12,22,62,112,\dots$ In particular an s.i.\ set with $n=5^j$ points and only $2j$ distances spans
at least $\frac{n-1}2$ dimensions, and this is attained.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Induction on $k$. For $k=0$ there is one point, and for $k=1$ at most two (three points at one distance
are equilateral). Let $k\ge2$ and $\abs S\ge2$, and take a block partition. By Lemma~\ref{lem:fewblocks}, type
$K_2$ gives $\abs S\le2f(k-1)$ and types $P_4$, $C_5$ give $\abs S\le5f(k-2)$. Since $2f(2j-1)=4\cdot5^{j-1}<5^j=5f(2j-2)$ and
$2f(2j)=2\cdot5^j=5f(2j-1)$, we have $\max\{2f(k-1),5f(k-2)\}=f(k)$.

(b) and the upper bounds in (c). Let $E_1$ be a pair of points, $E_2=\Pent$ and $E_3=\PP$, and for $k\ge2$ let
$E_{k+2}=(C)(E_k,\dots,E_k;t)$ be a pentagonal join of five congruent copies of $E_k$ with a generic parameter
$t$. By Construction~\ref{con:C} and the genericity discussion, $E_{k+2}$ is a centred s.i.\ set with
$\Delta(E_{k+2})=\Delta(E_k)\cup\{2\rho^2+\kappa_1t^2,2\rho^2+\kappa_2t^2\}$, where the two new values are distinct and not in $\Delta(E_k)$.
By induction $E_k$ has $f(k)$ points, exactly $k$ distances and dimension $x_k$, where $x_1=1$, $x_2=2$, $x_3=4$ and
$x_{k+2}=5x_k+2$. Solving, $x_{2j}=\frac{5^j-1}2$ and $x_{2j+1}=5^j-\frac{5^{j-1}+1}2$ (indeed $5\cdot\frac{5^j-1}2+2=\frac{5^{j+1}-1}2$ and
$5\big(5^j-\frac{5^{j-1}+1}2\big)+2=5^{j+1}-\frac{5^j+1}2$). This proves (b) for $n=f(k)$ and $m(k)\le x_k$. For general $n\ge2$
let $k=D_2(n)$; an $n$-point subset of $E_k$ has at most $k$ distances, and at least $k$ by (a) since $n>f(k-1)$.

(c), lower bounds. Let $S$ be s.i.\ with $f(k)$ points and at most $k$ distances; we show $\dim S\ge x_k$ by
induction on $k$. For $k=1$ this is clear. For $k=2j$ ($j\ge1$), $n=5^j$: type $K_2$ allows at most
$2f(2j-1)=4\cdot5^{j-1}<n$ points and type $P_4$ at most $4f(2j-2)<n$. So the type is $C_5$, and since $n=5f(2j-2)$ every
block has exactly $f(2j-2)$ points and at most $2j-2$ distances; by Lemma~\ref{lem:types}(c) and induction,
$\dim S\ge5x_{2j-2}+2=x_{2j}$ (for $j=1$ the blocks are points and $\dim S\ge e\ge2$). For $k=2j+1$ ($j\ge1$),
$n=2\cdot5^j$: type $P_4$ allows at most $4f(2j-1)=8\cdot5^{j-1}<n$ points. In type $K_2$ both blocks have exactly $f(2j)$
points and at most $2j$ distances, so $\dim S\ge2x_{2j}=5^j-1$. In type $C_5$ every block has exactly $f(2j-1)$ points
and at most $2j-1$ distances, so $\dim S\ge5x_{2j-1}+2$, which is $7$ for $j=1$ and $x_{2j+1}$ for $j\ge2$. Since
$x_3=4=5-1$ and $x_{2j+1}\le5^j-1$ for $j\ge2$, in all cases $\dim S\ge x_{2j+1}$.
\end{proof}

Part (a) is a geometric form of the theorem of Chung and Graham \cite{ChungGraham1983} that a colouring of
$K_n$ with $k$ colours without rainbow and monochromatic triangles exists iff $n\le f(k)$; see also
\cite{GSSS2010,FujitaMagnantOzeki2010,FoxGrinshpunPach2015} for Ramsey problems for Gallai colourings, and
\cite{ErdosGyarfas1997,CFLS2015} for the generalised Ramsey numbers $f(n,p,q)$ of Erd\H{o}s and Gy\'arf\'as, of which
the present local condition (every triangle receives exactly two colours) is a two-sided variant. The point
of (b) and (c) is that the extremal colourings are realisable in Euclidean space, but only in dimension
linear in the number of points. This contrasts with the complementary local condition: Pham and Shen
\cite{PhamShen2026} show that an $n$-point planar set in which every triple spans three distinct distances
determines at least $(1+c)n$ distances, answering a question of Erd\H{o}s and Davies (see also
\cite{Avezzano2026,Dumitrescu2008}).

\begin{proposition}\label{prop:Nk}
Let $N_k(d)$ be the largest size of an s.i.\ set in $\R^d$ with at most $k$ distinct distances. Then $N_k(d)\le\min\{f(k),v(d)\}$,
$N_k(d)=f(k)$ iff $d\ge m(k)$, and for $k\le4$, $d\le5$:
\[
\begin{array}{c|ccccc}
k\backslash d & 1&2&3&4&5\\\hline
1&2&2&2&2&2\\
2&3&5&5&5&5\\
3&3&6&7&10&10\\
4&3&6&7&11&12
\end{array}
\]
with $N_1(d)=2$, $N_2(d)=5$ $(d\ge2)$ and $N_3(d)=10$ $(d\ge4)$ for all larger $d$. Moreover every $15$-point s.i.\ set in
$\R^6$ has at least five distinct distances, so $N_4(6)\le14$.
\end{proposition}

\begin{proof}
$N_k(d)$ is non-decreasing in $d$, at most $f(k)$ by Theorem~\ref{thm:few} and at most $v(d)$; and $N_k(d)=f(k)$ iff $d\ge m(k)$
by definition of $m(k)$.
$k=1$: pairs. $k=2$: $f(2)=5$, $m(2)=2$, and three equally spaced points on a line have two distances.
$k=3$: $f(3)=10$, $m(3)=4$. For $d=1$: $v(1)=3$. For $d=2$, $\Pent_1\cup\{o\}$ has $6=v(2)$ points and squared distances
$\{\kappa_1,\kappa_2,1\}$. For $d=3$, $v(3)=8$ and the unique $8$-point s.i.\ set in $\R^3$ (Theorem~\ref{thm:classification}) has
the five squared distances $\kappa_1,\kappa_2,1,2,4$; so $N_3(3)\le N_4(3)\le7$. A $7$-point example with three distances is
the regular pentagon of radius $1$ with the two axis points at heights $\pm t$, $4t^2=\kappa_1$: the squared distances
are $\kappa_1,\kappa_2$ (pentagon), $1+t^2=1+\kappa_1/4$ (axis point to pentagon) and $4t^2=\kappa_1$ (between the axis points), and
the set is s.i.\ because $1+\kappa_1/4\ne\kappa_1,\kappa_2$ (as $\kappa_1\neq\frac43$ and $\kappa_2>1+\kappa_1/4$). It is the
concentric union $(K)(\Pent_1,\Tw)$ of a pentagon and a pair with the special ratio of radii $t^2=\kappa_1/4$; it is not
centred, since $t\ne1$.
$k=4$: for $d=1,2$ the values $3,6$ are as before. For $d=4$, $\PP_1\cup\{o\}$ has $11=v(4)$ points and squared distances
$\{\kappa_1,\kappa_2,2,1\}$. For $d=5$ the set (5a) with $s^2=\frac12$, i.e.\ $\PP_1\cup\{o\pm u/\sqrt2\}$, has squared distances
$\kappa_1,\kappa_2,2$ (inside $\PP_1$), $4s^2=2$ and $1+s^2=\frac32$; it has $12=v(5)$ points and four distances.
Finally, by Theorem~\ref{thm:classification} every $15$-point s.i.\ set in $\R^6$ is $\PP_1\cup P'_\rho$ with squared distances
$\kappa_1,\kappa_2,2,\kappa_1\rho^2,\kappa_2\rho^2$ and $1+\rho^2\notin\{\kappa_1,\kappa_2,2,\kappa_1\rho^2,\kappa_2\rho^2\}$. Four values would require
$\kappa_1\rho^2,\kappa_2\rho^2\in\{\kappa_1,\kappa_2,2\}$; since $\rho\ne1$, if $\rho<1$ then $\kappa_1\rho^2<\kappa_1$ is not in the set, and if $\rho>1$ then
$\kappa_2\rho^2>\kappa_2$ is not.
\end{proof}

\section{Related local conditions}\label{sec:related}

In this section we apply the block technique to four neighbouring local conditions. Throughout, a
\emph{triangle} may be degenerate unless stated otherwise.

\subsection{Isosceles sets on a sphere}

Let $M(a)$ be the largest size of a set with at most two distinct distances on a sphere in $\R^a$ (so $M(1)=2$),
and let $\sph(d)$ be the largest size of an isosceles set in $\R^d$ all of whose points lie on one sphere.
Spherical two-distance sets have been studied since Delsarte, Goethals and Seidel \cite{DelsarteGoethalsSeidel1977},
who proved the absolute bound $M(a)\le\frac{a(a+3)}2$; see \cite{Delsarte1973,BannaiBannai1981,BannaiBannai2009,BannaiDamerell1979,BannaiMunemasaVenkov2005}
for the connection with tight designs and association schemes. Musin \cite{Musin2009} proved
$M(a)=\binom{a+1}2$ for $7\le a\le21$ and $24\le a\le39$; Barg and Yu \cite{BargYu2013} determined $M(23)=276$ and
further values; Glazyrin and Yu \cite{GlazyrinYu2018} showed $M(a)=\binom{a+1}2$ for all $a\ge7$ except possibly when
$a+3$ is an odd square, the bound $\frac{a(a+3)}2$ being attained for $a=2,6,22$; see also \cite{Yu2017,ChenYu2025,BuEtAl2026}.
For $a\le6$ the values $M(a)=5,6,10,16,27$ ($a=2,\dots,6$) follow from Lisone\v{k}'s determination of the largest
two-distance sets in $\R^a$, $a\le8$ \cite{Lisonek1997} (building on \cite{EinhornSchoenberg1966a,EinhornSchoenberg1966b,LarmanRogersSeidel1977}),
because the extremal sets there for $a\le6$ lie on spheres. For Euclidean two-distance sets see also
\cite{Blokhuis1984,SzollosiOstergard2020,Nozaki2011,NozakiShinohara2010,GeKoolenMunemasa2026}; the $276$ points of the
regular two-graph \cite{GoethalsSeidel1975} and the $275$ points of the McLaughlin configuration give the
extremal examples in dimensions $23$ and $22$.

We use the \emph{complete decomposition} of an isosceles set due to Blokhuis \cite{Blokhuis1983} and Ionin
\cite{Ionin2009}, in the form proved by Yi \cite[Lemmas~2.1--2.3 and Proposition~2.4]{Yi2026}: every finite
isosceles set $S$ has a partition $(S_1,\dots,S_k)$ such that each $S_i$ has at most two distinct distances,
$\abs{S_i}\ge2$ for $i<k$, and for $i<j$ every point of $S_j$ is equidistant from all points of $S_i$. By
Lemma~\ref{lem:EX} (if $y,y'$ are equidistant from $X$, then $y-y'\perp V_X$) the direction spaces of the
$\aff S_i$ are pairwise orthogonal.

\begin{theorem}\label{thm:sph}
For every $d\ge2$, $\sph(d)=\max\{M(d),M(d-1)+2\}$. The second term is strictly larger iff $M(d-1)=\frac{(d-1)(d+2)}2$ and
$M(d)=\binom{d+1}2$. Consequently $\sph(2),\dots,\sph(9)=5,7,10,16,27,29,36,45$, $\sph(d)=\binom{d+1}2$ for $8\le d\le21$,
$\sph(22)=275$ and $\sph(23)=277$.
\end{theorem}

\begin{proof}
\emph{Lower bound.} Let $a+b=d$, $a,b\ge1$, and split $\R^d=V\oplus W$ orthogonally with $\dim V=a$. Take a spherical
two-distance set $X\subset V$ with $M(a)$ points on the unit sphere centred at $0$, and similarly $Y\subset W$ with
$M(b)$ points. For $x\in X$, $y\in Y$ we have $\abs{x-y}^2=2$. Three points of $X$ (or of $Y$) span at most two distances;
for $x,x'\in X$ and $y\in Y$, $\abs{x-y}=\abs{x'-y}$. So $X\cup Y$ is an isosceles set on the unit sphere, and
$\sph(d)\ge M(a)+M(b)$; in particular $\sph(d)\ge M(d-1)+2$, and trivially $\sph(d)\ge M(d)$. More generally, with $r$ mutually
orthogonal subspaces, $\sph(d)\ge T(d):=\max\{\sum_iM(a_i):a_i\ge1,\ \sum_ia_i\le d\}$.

\emph{Upper bound $\sph(d)\le T(d)$.} Let $S$ be isosceles on a sphere $\Sigma$ with centre $O$ and radius $R>0$, and let
$(S_1,\dots,S_k)$ be a complete decomposition, $a_i=\dim S_i$. If $a_i\ge1$, then $S_i$ lies on the sphere
$\Sigma\cap\aff S_i$ of $\aff S_i$, so $\abs{S_i}\le M(a_i)$. Only $S_k$ can have dimension $0$. Suppose $S_k=\{o\}$; then $o\in\Sigma$,
$u=o-O\ne0$, and for $i<k$ every point $x\in S_i$ satisfies $\abs{x-o}^2=\rho_i^2$ and $\abs{x-O}^2=R^2$, whence $2\ip xu$ is constant on
$S_i$ and $V_{S_i}\subseteq u^\perp$. The $V_{S_i}$ are pairwise orthogonal subspaces of $u^\perp$, so $\sum_{i<k}a_i\le d-1$ and
\[
\abs S\le\sum_{i<k}M(a_i)+1\le T(d-1)+1<T(d-1)+2\le T(d).
\]
If no part has dimension $0$, then $\abs S\le\sum_iM(a_i)\le T(d)$ since $\sum a_i\le d$.

\emph{Evaluation of $T(d)$.} Write $M(a)=\binom{a+1}2+\varepsilon(a)$. The midpoints of the edges of a regular $a$-simplex form a
spherical two-distance set with $\binom{a+1}2$ points, so $\varepsilon(a)\ge0$, and the absolute bound gives $\varepsilon(a)\le a$. For a
composition $b_1\ge\dots\ge b_r\ge1$ with sum $s\le d$ and $e_2=\sum_{i<j}b_ib_j$ we have $\sum_i\binom{b_i+1}2=\binom{s+1}2-e_2$, hence
\begin{equation}\label{eq:Tbound}
\sum_iM(b_i)\le\binom{s+1}2-e_2+s.
\end{equation}
If $r=1$ the value is $M(s)\le M(d)$. If $r=2$ and $b_2=1$ it is $M(s-1)+2\le M(d-1)+2$. If $r=2$ and $b_2\ge2$, then $s\ge4$ and
$e_2=b_2(s-b_2)\ge2(s-2)$, so the value is at most $\binom{s+1}2-s+4\le\binom{s+1}2\le M(d)$. If $r\ge3$, then
$\sum b_i^2\le(s-r+1)^2+(r-1)$, so $e_2\ge(r-1)(2s-r)/2\ge2s-3$, and the value is at most $\binom{s+1}2-s+3\le M(d)$ as $s\ge3$.
So $T(d)=\max\{M(d),M(d-1)+2\}$.

\emph{When the second term wins.} $M(d-1)+2>M(d)\ge\binom{d+1}2$ forces $M(d-1)\ge\binom{d+1}2-1=\frac{(d-1)(d+2)}2$, the absolute
bound in dimension $d-1$; then $M(d)\le M(d-1)+1=\binom{d+1}2$. The converse is clear.

\emph{Values.} $M(2),\dots,M(9)=5,6,10,16,27,28,36,45$, $M(a)=\binom{a+1}2$ for $7\le a\le21$, $M(22)=275$ and $M(23)=276$. The
absolute bound is attained for $a=2,6,22$, and $M(a+1)=\binom{a+2}2$ for $a+1=3,7,23$; so the second term wins for
$d=3,7,23$ and nowhere else in the range $d\le23$.
\end{proof}

The extremal sets for $d=3,7,23$ are the regular pentagon on a great circle of $S^2$ with the two poles, the
$27$-point Schl\"afli configuration on a great $5$-sphere of $S^6$ with the two poles, and the $275$-point
McLaughlin configuration on a great $21$-sphere of $S^{22}$ with the two poles. The first of these is $\PT$,
which is strictly isosceles; Theorem~\ref{thm:C} shows that the strictly isosceles spherical maximum is much
smaller in high dimensions. Theorem~\ref{thm:sph} complements Yi's formula $\iso(d)=\max\{g(d),M(d)+1,M(d-1)+3\}$ for
isosceles sets in all of $\R^d$ \cite{Yi2026}, where $g(d)$ is the largest size of a two-distance set in $\R^d$.
The numerical coincidence $\sph(23)=277$ with the size of the $277$-point Euclidean two-distance set in $\R^{23}$
recently found by Ge, Koolen and Munemasa \cite{GeKoolenMunemasa2026} is only a coincidence of numbers: the
objects are different.

\subsection{Reverse-ultrametric sets}

For three points write their distances in increasing order $s_1\le s_2\le s_3$. A finite set is
\emph{ultrametric} if $s_2=s_3$ for every triple; such sets in $\R^d$ have at most $d+1$ points
\cite{Lemin1985,ABBW1987,Fiedler1998}, see also \cite{TimanVestfrid1983,Vestfrid1994,Lemin2001,Holly2001,RTV1986}.
We call $S$ \emph{reverse-ultrametric} (RU) if $s_1=s_2$ for every triple, \emph{strictly RU} if moreover $s_2<s_3$,
and \emph{wide} if $s_1=s_2$ and $s_3^2\ge2s_1^2$ for every triple (every triangle is isosceles with apex angle at
least $90^\circ$; an equally spaced collinear triple counts as apex angle $180^\circ$). $S$ is RU iff $1/\abs{x-y}$ is an
ultrametric on $S$.

\begin{lemma}[top partition]\label{lem:T}
Let $S$ be RU with $\abs S\ge2$ and minimum distance $\delta_0$. Then ``$x=y$ or $\abs{x-y}>\delta_0$'' is an equivalence
relation; its classes $B_1,\dots,B_m$ \textup{(}$m\ge2$\textup{)} form a block partition with all cross distances $\delta_0$, all
distances inside a block exceed $\delta_0$, and every block is RU. If $S$ is strictly RU, then $m=2$.
\end{lemma}

\begin{proof}
If $x,y,z$ are distinct with $\abs{xy}>\delta_0$, $\abs{yz}>\delta_0$ and $\abs{xz}=\delta_0$, the smallest distance of the triple occurs
once, contradicting $s_1=s_2$. Points in different classes are at distance at most, hence exactly, $\delta_0$. Three
points in three classes form an equilateral triangle.
\end{proof}

The $m_0$ singleton blocks are pairwise at distance $\delta_0$, so they form a regular simplex and
\begin{equation}\label{eq:m0}
e\ge m_0-1\qquad\text{whenever }m_0\ge1.
\end{equation}

\begin{theorem}\label{thm:RU}
Let $d\ge1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item An RU set in $\R^d$ has at most $2d+1$ points, with equality iff it is a regular cross-polytope
$\{c\pm Ru_i:i\le d\}$ together with its centre $c$.
\item A spherical RU set of dimension $a\ge1$ has at most $2a$ points, with equality iff it is a regular
cross-polytope.
\item A strictly RU set in $\R^d$ has at most $d+3$ points if $d\ge2$ \textup{(}and $3$ if $d=1$\textup{)}; a spherical strictly
RU set of dimension $a\ge2$ has at most $a+2$ points. Both bounds are attained.
\item A wide set has at most $5$ points. The wide sets with at least four points are, up to similarity, the
square, a right isosceles triangle with the midpoint of its hypotenuse, and the square with its centre.
\end{enumerate}
\end{theorem}

\begin{proof}
(a), (b). We prove by induction on $\abs S$: (i) a centred RU set of dimension $a\ge1$ has at most $2a$ points,
with equality iff it is a regular cross-polytope; (ii) an RU set of dimension $a\ge1$ has at most $2a+1$
points, with equality iff it is a regular cross-polytope with its centre. Take the top partition; let the
fat blocks have dimensions $a_i\ge1$ and sizes $n_i\le2a_i$ (by (i)), and let there be $m_0$ singletons. Since
$\sum a_i=a-e$,
\begin{equation}\label{eq:RU2}
\abs S\le2(a-e)+m_0.
\end{equation}
If $m_0=0$ this gives $\abs S\le2a$, and if $m_0\ge1$, \eqref{eq:m0} gives $\abs S\le2a+2-m_0\le2a+1$. Equality $2a+1$ forces
$m_0=1$, $e=0$ and $n_i=2a_i$; all centres coincide with the singleton $c$, and Lemma~\ref{lem:decomp}(2) gives
$\delta_0^2=r_i^2$ for every fat block, so two fat blocks would give $\delta_0^2=2\delta_0^2$. Hence $S=\{c\}\cup B$ with $B$ a centred
$a$-dimensional RU set with $2a$ points centred at $c$, a regular cross-polytope by (i). Conversely, in a
cross-polytope with its centre the triples $(c,x,y)$ have distances $R,R$ and $\sqrt2R$ or $2R$, the triples
$(x,-x,y)$ have $\sqrt2R,\sqrt2R,2R$, and three pairwise non-antipodal vertices are equilateral.

For (i) let $S=X$ be centred with centre $z$ and radius $R>0$. If $m_0=0$, $\abs X\le2(a-e)\le2a$; if $m_0\ge2$,
$\abs X\le2a+2-m_0\le2a$; if $m_0=1$ and $e\ge1$, $\abs X\le2a-1$; and $m_0=1$, $e=0$ is impossible, since then
Lemma~\ref{lem:decomp}(3) gives $r_i=R$ for all blocks, including the singleton. Equality $2a$ can occur in two ways.
Case A: $m_0=0$, $e=0$, $n_i=2a_i$. Then all $r_i=R$, $\delta_0^2=2R^2$, and each block is a regular cross-polytope of
radius $R$ by induction; if $a_i\ge2$ it contains two points at distance $\sqrt2R=\delta_0$, contradicting
Lemma~\ref{lem:T}. So every block is an antipodal pair, the pairs are orthogonal, and $X$ is a regular
cross-polytope. Case B: $m_0=2$, $e=1$, $n_i=2a_i$. Without fat blocks $X$ is a pair. A fat block $B_i$ would have its
centre on the line through the singletons $s,s'$ with $\abs{c_i-s}^2+r_i^2=\delta_0^2=\abs{c_i-s'}^2+r_i^2$, so $c_i$ is the midpoint
of $ss'$ and $r_i^2=\frac34\delta_0^2$; and $c_X$ is also the midpoint with $R^2=\frac14\delta_0^2$, while
$R^2=\abs{c_X-c_i}^2+r_i^2=\frac34\delta_0^2$, a contradiction.

(c) For a centred set $Y$ with $\abs Y\ge2$ let $\mu(Y)$ be its squared minimum distance divided by $r_Y^2$. We show
by induction: a centred strictly RU set $X$ of dimension $a$ has $\abs X\le a+1$ if $a\le1$ and $\abs X\le a+2$ if $a\ge2$
(P1), and if $a\ge2$ and $\abs X=a+2$ then $\mu(X)\le2$ (P2). By Lemma~\ref{lem:T}, $X=B_1\cup B_2$ with cross distance
$\delta_0$, and with $t=\abs{c_1-c_2}$ we have $\dim X=a_1+a_2+e$ ($e\in\{0,1\}$) and $\delta_0^2=r_1^2+r_2^2+t^2$. Inner distances of a
fat block exceed $\delta_0$:
\begin{equation}\label{eq:mu}
\mu(B_i)r_i^2>\delta_0^2.
\end{equation}
Case $e=0$: Lemma~\ref{lem:decomp}(3) gives $r_1=r_2=R$, so both blocks are fat and $\delta_0^2=2R^2$, $\mu(X)=2$. With $c$ the common
centre, for $x\ne x'$ in $B_i$ we have $\ip{x-c}{x'-c}=R^2-\frac12\abs{x-x'}^2<0$, and $m$ vectors in $\R^k$ with pairwise negative
inner products number at most $k+1$ (a classical fact: if $\sum\lambda_iv_i=0$ is a non-trivial dependence among $k+1$ of
them, splitting into positive and negative coefficients gives a vector of negative squared norm unless all
coefficients have one sign, and then the inner product with a further vector is negative). So $\abs{B_i}\le a_i+1$
and $\abs X\le a+2$. Case $e=1$: call $B_i$ \emph{full} if $a_i\ge2$ and $\abs{B_i}=a_i+2$; then $\mu(B_i)\le2$. Both blocks full
would give $2r_1^2>r_1^2+r_2^2+t^2$ and $2r_2^2>r_1^2+r_2^2+t^2$, whose sum is $0>2t^2$. So $\abs X\le(a_1+2)+(a_2+1)=a+2$, and if
equality holds exactly one block, say $B_1$, is full and $r_1^2-r_2^2>t^2$. With coordinates $c_1=0$, $c_2=t$ on the line of
centres, the centre of $X$ is at $z=(t^2+r_2^2-r_1^2)/(2t)<0$, and $2R^2-\delta_0^2=2z^2-2tz=2z(z-t)>0$, so $\mu(X)<2$.

For arbitrary strictly RU sets of dimension $d'\ge2$, $S=B_1\cup B_2$ with centred blocks, $\abs{B_i}\le a_i+2$, and $\abs{B_i}\le a_i+1$
unless $B_i$ is full; both blocks cannot be full (for $e=1$ as above, for $e=0$ by \eqref{eq:mu} with $t=0$), so
$\abs S\le a_1+a_2+3\le d'+3$. For $d'=1$, $\abs S\le3$.

\emph{Constructions.} For $k\ge3$ and small $\varepsilon>0$ the squared distances $D_{ij}=1+\varepsilon\min(i,j)$ ($i\ne j\le k$) are
realised by an affinely independent strictly RU set $T_k$ (for a triple $i<j<l$ they are $1+\varepsilon i,1+\varepsilon i,1+\varepsilon j$), and
since $R^2-D_{ij}/2=-1/(2k)<0$ for the regular simplex ($\varepsilon=0$), by continuity $D_{ij}>2R^2$ for small $\varepsilon$, where $R$ is the
circumradius; for $k=2$ take an antipodal pair. Place $T_d$ in $e_1^\perp$ with circumcentre $0$ and radius $R$, and put
$B=\{\pm Re_1\}\cup T_d$. All points are at distance $R$ from $0$, cross distances are $\sqrt2R$, and inner distances ($2R$ and
those of $T_d$) exceed $\sqrt2R$; so $B$ is a spherical strictly RU set of dimension $d$ with $d+2$ points, and $B\cup\{0\}$
is strictly RU with $d+3$ points (triples through $0$ have distances $R,R,\abs{pq}\ge\sqrt2R$). For $d=2$ this is the square
with its centre.

(d) A wide set is strictly RU. With the top partition $S=B_1\cup B_2$, every inner distance of a block is at least
$\sqrt2\delta_0$, and an inner distance of $B_i$ is at most $2r_i$; so for a fat block $r_i^2\ge r_j^2+t^2$ ($j$ the other index).
If both blocks are fat, $t=0$, $r_1=r_2=r$, all inner distances equal $2r$, each block is an antipodal pair, and $S$
is a square. Otherwise $S=\{p\}\cup B$ with $B$ centred wide, $r=r_B$, $t=\abs{p-c_B}$ and $\delta_0^2=r^2+t^2$. If $\abs B=2$, $S$ is a
triangle with apex angle at least $90^\circ$ (or three equally spaced collinear points). If $\abs B=3$, $B$ is an isosceles
triangle inscribed in a circle of radius $r$ with apex angle $\theta\in[90^\circ,180^\circ)$ and legs $2r\cos(\theta/2)$, and
$4r^2\cos^2(\theta/2)\ge2(r^2+t^2)$ forces $\theta=90^\circ$ and $t=0$: a right isosceles triangle with the midpoint of its hypotenuse.
If $\abs B=4$, $B$ is a centred wide $4$-point set, i.e.\ a square (the other $4$-point set is not centred), and the
condition $2r^2\ge2(r^2+t^2)$ gives $t=0$: the square with its centre. A wide $5$-point set is the square with its
centre, which is not centred, so $\abs B\le4$ and $\abs S\le5$.
\end{proof}

So for the three ``pure'' kinds of isosceles sets in $\R^d$ the maxima are: two longest sides equal, $d+1$; two
shortest sides equal, $2d+1$; two shortest sides equal without equilateral triangles, $d+3$. Wide sets are
related to sets without obtuse angles \cite{DanzerGrunbaum1962,ErdosFuredi1983,Zakharov2019,GerencserHarangi2019,GerencserHarangi2019b,Bevan2006,BKKS2009}:
by Danzer and Gr\"unbaum a set in $\R^d$ without obtuse angles has at most $2^d$ points.

\subsection{All triangles right-angled}

\begin{theorem}\label{thm:allright}
A finite set $P\subset\R^d$ with $\abs P\ge3$ all of whose triples are vertices of non-degenerate right triangles is
either the vertex set of a rectangle or an \emph{orthogonal path} $\{x_0,\dots,x_m\}$, $m\ge2$, with non-zero, pairwise
orthogonal steps $x_i-x_{i-1}$. Equivalently, $P$ is a rectangle or there are reals $\tau_0<\dots<\tau_m$ with
$\abs{x_i-x_j}^2=\abs{\tau_i-\tau_j}$. The largest such set in $\R^d$ \textup{(}$d\ge2$\textup{)} has $\max\{4,d+1\}$ points.
\end{theorem}

\begin{proof}
Both families qualify: in an orthogonal path, for $i<j<k$ the vectors $x_j-x_i$ and $x_k-x_j$ are sums of disjoint
sets of steps, hence orthogonal. Conversely let $a,b\in P$ be at maximum distance. For $c\in P\setminus\{a,b\}$ the hypotenuse
of $abc$ is the strictly longest side, so it is $ab$ and $c$ lies on the sphere with diameter $ab$. Normalise
this to the unit sphere with $a=-b$; all points are unit vectors, and the triangle $xyz$ has a right angle at $z$
iff $\ip xy-\ip xz-\ip yz+1=0$. For $c\ne c'$ in $P\setminus\{\pm a\}$ let $u=\ip ac$, $w=\ip a{c'}$, $s=\ip c{c'}$ (so $\abs u,\abs w<1$, $s<1$). The
triangle $acc'$ is right-angled iff $s=u+w-1$, $s=1+w-u$ or $s=1+u-w$, and $(-a)cc'$ iff $s=-u-w-1$, $s=1+u-w$ or
$s=1+w-u$. Checking the nine combinations: either $c'=-c$, or $u\ne w$ and $s=1-\abs{u-w}$. If $c,-c\in P\setminus\{\pm a\}$,
then $\{a,-a,c,-c\}$ is a rectangle, and a fifth point $e$ with $w=\ip ae$ would give $\abs{u-w}+\abs{u+w}=2$, impossible
since the left side is $2\max(\abs u,\abs w)<2$. Otherwise $\ip c{c'}=1-\abs{u_c-u_{c'}}$ for all pairs, where $u_x=\ip ax$; this also
holds for pairs involving $\pm a$ with $u_{\pm a}=\pm1$. So $\abs{x-y}^2=2\abs{u_x-u_y}$ for all $x,y\in P$. Ordering $P$ by $u$, for $i<j<k$
we get $\abs{x_k-x_i}^2=\abs{x_j-x_i}^2+\abs{x_k-x_j}^2$, i.e.\ $\ip{x_j-x_i}{x_k-x_j}=0$, and the steps are pairwise orthogonal. An orthogonal
path in $\R^d$ has at most $d$ steps, and a rectangle has $4$ points.
\end{proof}

The extremal sets for $d\ge4$ are the vertex sets of orthoschemes. This is the right-angled analogue of the
theorem of Danzer and Gr\"unbaum \cite{DanzerGrunbaum1962} and of the acute-set problem
\cite{ErdosFuredi1983,GerencserHarangi2019}.

\subsection{All triangles similar}

Call a finite set $S$, $\abs S\ge3$, without three collinear points \emph{monomorphic} if all triangles with
vertices in $S$ are similar. Sets with few similar or homothetic copies of a triangle, and sets with few
distinct angles, have been studied in \cite{LaczkovichRuzsa2013,AbregoFM2000,AEFM2004,CCEG1979,Fleischmann2023}; for
Euclidean Ramsey theory of triangles see \cite{EGMRSS1973,FranklRodl1990,Graham2004}, and for the
intersection theorems of Frankl and Wilson, which give exponential lower bounds for the chromatic number of
$\R^d$, see \cite{FranklWilson1981}. Extremal problems for regular simplices in sets of given diameter, such as
Schur's conjecture that $n$ points of diameter $1$ in $\R^d$ span at most $n$ regular $d$-simplices of side $1$, are
settled in \cite{KupavskiiPolyanskii2017}; Theorem~\ref{thm:mono}(1) is a much simpler statement of the same
flavour.

\begin{theorem}\label{thm:mono}
\begin{enumerate}[label=\textup{(\arabic*)}]
\item A monomorphic set with at least five points is the vertex set of a regular simplex.
\item A $4$-point set $\{a,b,c,d\}$ is monomorphic iff, after relabelling, either
 \begin{itemize}
 \item[(E)] \emph{equifacial}: $\abs{ab}=\abs{cd}$, $\abs{ac}=\abs{bd}$, $\abs{ad}=\abs{bc}$; then the faces are congruent to an acute or right triangle
 $T$, $S$ is a rectangle if $T$ is right and a disphenoid if $T$ is acute, and for every such $T$ there is exactly one
 such $S$ up to isometry; or
 \item[(G)] \emph{geometric}: for some $1<p<\varphi$ and $\ell>0$, $\abs{cd}=\ell$, $\abs{ac}=\abs{bd}=p\ell$, $\abs{ad}=\abs{bc}=p^2\ell$ and $\abs{ab}=p^3\ell$; for
 every $p\in(1,\varphi)$ there is exactly one such set up to similarity, and it is not coplanar.
 \end{itemize}
\item An obtuse shape admits a monomorphic $4$-point set iff its sides are $1:p:p^2$ with $\sqrt\varphi<p<\varphi$; in the plane
the monomorphic sets with at least four points are the rectangles; and a set without three collinear points
determining at most two distinct angles is monomorphic with an isosceles shape, hence a regular simplex if it has
at least five points.
\end{enumerate}
\end{theorem}

\begin{proof}
Let the shape have sides proportional to $1\le p\le q$. If it is equilateral, $S$ is a regular simplex.

\emph{Isosceles, non-equilateral shape} with sides $\ell,\ell,\lambda\ell$, $\lambda\ne1$. Let $x,y\in S$ be at minimum distance $m$ if $\lambda>1$ and at
maximum distance if $\lambda<1$. Then in every triangle $xyz$ the side $xy$ is a leg, and $z$ is at distance $m$ from one of
$x,y$ and $\lambda m$ from the other. Let $U_x=\{z:\abs{zx}=m,\abs{zy}=\lambda m\}$ and $U_y$ similarly. Two points $z,z'\in U_x$ would give
$\abs{zz'}=\lambda m$ (triangle $xzz'$ with legs $xz,xz'$) and $\abs{zz'}=\lambda^2m$ (triangle $yzz'$), so $\lambda=1$. Thus $\abs S\le4$, and if
$\abs S=4$, with $U_x=\{z\}$, $U_y=\{w\}$, the triangle $xzw$ has sides $m$, $\lambda m$ and $\abs{zw}$, and $\abs{zw}=m$ (the other option gives
$\lambda^2=1$). So $S$ is equifacial with four edges $m$ and two opposite edges $\lambda m$.

\emph{Scalene shape}, $1<p<q$. Let $a,b$ be at maximum distance $M$. For any other $c$, $\{\abs{ac},\abs{bc}\}=\{M/q,pM/q\}$; two points with the
same $\abs{ac}$ would make $acc'$ isosceles. So $\abs S\le4$, and if $\abs S=4$, $\abs{ac}=\abs{bd}=M/q$, $\abs{bc}=\abs{ad}=pM/q$ and $x=\abs{cd}$. The
triangle $acd$ with sides $M/q<pM/q$ and $x$ is similar to $(1,p,q)$; $x$ cannot be the middle side (that forces $p=q$), if
$x$ is the largest then $x=M$ and $S$ is equifacial, and if $x$ is the smallest then $q=p^2$ and $x=M/p^3$, which is (G);
$p<\varphi$ because $p^2<1+p$.

\emph{(E) is monomorphic.} If opposite edges are equal, the faces are congruent. The identity
$\abs{a+b-c-d}^2=\abs{a-c}^2+\abs{b-d}^2+\abs{a-d}^2+\abs{b-c}^2-\abs{a-b}^2-\abs{c-d}^2$ gives $l_2^2+l_3^2-l_1^2\ge0$ for $l_1=\abs{ab}$, $l_2=\abs{ac}$, $l_3=\abs{ad}$, and
symmetrically, so $T$ is not obtuse; if $T$ is right, $a+b=c+d$ and $S$ is a rectangle; if $T$ is acute, with
$X^2=\frac12(l_2^2+l_3^2-l_1^2)$ etc., the points $\frac12(X,Y,Z)$, $\frac12(X,-Y,-Z)$, $\frac12(-X,Y,-Z)$, $\frac12(-X,-Y,Z)$ realise $S$
\cite{Leech1950,HajjaWalker2001}.

\emph{(G) exists exactly for $1<p<\varphi$.} The faces are $(1,p,p^2)\ell$ and $(p,p^2,p^3)\ell$. With $\ell=1$, $u=p^2\in(1,\varphi^2)$ and
$A=a-c$, $B=b-c$, $D=d-c$, the Gram matrix is $\abs A^2=u$, $\abs B^2=u^2$, $\abs D^2=1$, $\ip AB=uy$, $\ip AD=y$, $\ip BD=z$, where
$y=\frac12(1+u-u^2)$ and $z=\frac12(1-u+u^2)$. Its determinant is
\[
u(u-z)(u+z-2y^2)=\frac{u^2(u+1)w^2}4,\qquad w=-u^2+3u-1,
\]
and $w>0$ on $(\varphi^{-2},\varphi^2)\supset(1,\varphi^2)$. The leading $2\times2$ minor is $u^2(u-y^2)$, and
$4(u-y^2)=(p^2-p+1)(p^2+p-1)(1+p-p^2)(1+p+p^2)>0$ for $1<p<\varphi$. By Sylvester's criterion the Gram matrix is
positive definite.

(3) Equifacial sets have non-obtuse shapes, so an obtuse shape forces (G), and $(1,p,p^2)$ is obtuse iff $p^4>1+p^2$ iff
$p^2>\varphi$. Disphenoids, (G) and regular simplices with at least four points are not coplanar. If only two
angles $\alpha\ne\beta$ occur, any two triangles have the same multiset of angles (otherwise $\alpha=\beta$ by comparing angle
sums), so $S$ is monomorphic with an isosceles shape.
\end{proof}

For $p=\sqrt\varphi$ the set (G) has four right-angled faces (the Kepler triangle $1:\sqrt\varphi:\varphi$); it is the
orthogonal path of Theorem~\ref{thm:allright} with $\tau=(0,1,1+\varphi^{-1},2+\varphi^{-1})$, and it is the unique
$4$-point set, apart from rectangles, all of whose triangles are right-angled and similar.

\section{Computational verification}\label{sec:computations}

All proofs in this paper are complete without computer assistance, with the exception of the range
statement in Remark~\ref{rem:centredDP} and of the
numerical data reported in Section~\ref{sec:examples} (distance counts and the numerical values of exceptional parameters),
which are not used elsewhere. Nevertheless we checked every construction and every identity by
computer, in floating point with relative tolerance $10^{-9}$ for the numerical checks and with exact
symbolic arithmetic (SymPy) for the identities. The programs build each configuration as an explicit
point set, compute all squared distances, cluster them into distinct values, and verify for every triple
that exactly two distinct values occur; they also compute the affine dimension (by singular values of
the difference vectors) and, for spherical sets, the circumcentre and circumradius.

\paragraph{The exact maximum.} For every $d\le59$ the program constructs the set of Table~\ref{tab:extremal}
with random admissible parameters and confirms that it is strictly isosceles, spans $\R^d$, and has
$v(d)$ points. It also constructs the families $F_k,N_k,H_k,Z3_k,R5_k,Z7_k,R9_k,Z11_k$ for $k\le2$ and verifies
their dimensions, sizes and the properties listed in Table~\ref{tab:blocks}.

\paragraph{The deficit calculus.} A dynamic program in units of $\frac14$ computes, for every $a\le200$, the set of
deficits of centred sets (and of right-free sets) that are \emph{not excluded} by Table~\ref{tab:deficits},
Lemma~\ref{lem:types}, Lemma~\ref{lem:C} and Lemma~\ref{lem:R}, and the corresponding set for arbitrary sets. The
minima reproduce the formula of Theorem~\ref{thm:B} for all $d\le200$ and the tables of Lemma~\ref{lem:S}:
deficit $0$ only for $a\equiv4$, $\frac12$ only for $a\equiv2$, $\frac34$ only for $a\equiv3,7,11$; right-free deficit $\frac12$
only for $a\equiv2$, $1$ only for $a\equiv0$, $\frac54$ only for $a\equiv1,5,9$. A second dynamic program computes the
deficits realised by the generic constructions $(C)$, $(V)$ and $(J)$ (Section~\ref{sec:constructions}); comparing
the two gives Theorem~\ref{thm:C} and the table in Appendix~\ref{app:tables}.

\paragraph{Spherical sets.} For $k=0,1$ all the centred sets used in the proof of Theorem~\ref{thm:C} were
constructed and checked to be centred, strictly isosceles, of the stated dimension and size, and
right-free where claimed.

\paragraph{Symbolic identities.} We verified symbolically: the identities \eqref{eq:Hrel} and \eqref{eq:AB}; the
parametrisation \eqref{eq:path} and the six cross distances of the path join; the four two-singleton
solutions in Corollary~\ref{cor:twosingle} and the factorisations excluding the other two cases; the
factorisations of $s_3,s_4$ on the arc $s_2=0$; the eight expressions $A^2-2s_i$, $B^2-2s_i$ and the twelve arc
ratios in the proof of Theorem~\ref{thm:parameters}; the cross distances of $Q(X,Y)$; the computations in
Lemma~\ref{lem:C}; the identities \eqref{eq:kappa}; the cubic in Example~\ref{ex:B2}; and the Gram determinant
$u^2(u+1)w^2/4$ and the factorisation of $4(u-y^2)$ in Theorem~\ref{thm:mono}.

\paragraph{Families with excluded parameters.} For each of the families (5a)--(5d), $d=6$, (7a), (7b), $d=8$ of
Theorem~\ref{thm:classification} we checked twenty random admissible parameters (all strictly isosceles of the
right size and dimension) and every listed exceptional value (each produces a triple with one or three
distinct distances). We also checked $Q(\Pent,\Pent)$, $Q(\Pent,\PP)$, $Q(\PP,\Pent)$, $Q(\PP,\PP)$, general position
(Corollary~\ref{cor:vgp}), the $56$-point sets $S_t$ of Proposition~\ref{prop:d24} (ten random admissible values,
the six exceptional ones, and the multiplicities $5,5,50,50,55,125,250,500,500$), the sets $E_1,\dots,E_5$ of
Theorem~\ref{thm:few} (sizes $2,5,10,25,50$, numbers of distances $1,\dots,5$, dimensions $1,2,4,12,22$), the examples
of Proposition~\ref{prop:Nk}, the ranks in Lemma~\ref{lem:A}, the non-centred example of Example~\ref{ex:B2}
(exactly), the cross-polytope examples and the constructions of Theorem~\ref{thm:RU} for $d\le7$, and the
family (G) of Theorem~\ref{thm:mono} for several values of $p$.

\paragraph{Examples.} The statistics in Table~\ref{tab:stats} were computed from explicit realisations. For
Proposition~\ref{prop:d20} we checked the six distances and their multiplicities, the five exceptional values of $t^2$
(each destroys the s.i.\ property), the admissible value $t^2=\varphi/2$, five random admissible values, and the path join
$\Pi(2,1;Z7_0,\PP,\PP,\PP)$ ($46$ points, dimension $20$, eighteen distances). The exceptional values of $\lambda$ on the two
arcs in dimension $13$ were obtained by solving the eighteen ratio equations symbolically and keeping the real roots in
the relevant intervals. All twelve right-free sets in the proof of Proposition~\ref{prop:rho} were checked to be
centred, strictly isosceles and right-free with the stated dimension and size, and the sets used in the proof of
Theorem~\ref{thm:vgp} (with $k=1$), as well as the sets of Table~\ref{tab:extremal} for $d\le20$, $d\ne1,3$, were checked to
have no collinear triples. The path joins $\Pi(\lambda,0;\mathrm{pt},\Pent,\PP,\PP)$ of Example~\ref{ex:d11path} were checked for
$\lambda=0.8,1.5,2$.

The tables of Section~\ref{sec:directcount} (the functions $G,G_2,G^*,G_5$, the case bounds of Table~\ref{tab:direct}
and the bounds for $v(1),v(5),v(10),v(12)$) were recomputed by a short program from the recursions.

\paragraph{Combinatorics.} An exhaustive search over all colourings of $K_m$ confirmed Lemma~\ref{lem:twocol}
for $m\le6$, Lemma~\ref{lem:gallai} for $m\le6$ with three colours and $m\le5$ with four colours, and that a minimum
block partition of a colouring without rainbow and monochromatic triangles has type $K_2$, $P_4$ or $C_5$ for
$m\le6$ and at most three colours.

\section{Open problems}\label{sec:open}

\begin{problem}\label{prob:centred}
Determine $c(a)$ for $a\equiv8,12,13,15,16,17\pmod{20}$. By Theorem~\ref{thm:C}, $c(a)\in\{\lfloor9a/4\rfloor-1,\lfloor9a/4\rfloor\}$.
Is $c(a)=\lfloor9a/4\rfloor-1$ for $a\equiv13,17$ for all $a$ (as Remark~\ref{rem:centredDP} shows for $a\le120$)? Do centred
s.i.\ sets with a block partition of type $P_4$ with $e=2$ exist, and if so, can they realise the deficits allowed
by the bookkeeping in the residues $8,12,15,16$?
\end{problem}

\begin{conjecture}\label{conj:centred}
$c(a)=\lfloor 9a/4\rfloor-1$ for all $a\equiv8,12,13,15,16,17\pmod{20}$.
\end{conjecture}

By Theorem~\ref{thm:C}, the conjecture is equivalent to the non-existence of centred s.i.\ sets with deficit
$\delta=1$ in dimensions $a\equiv8,12,16$, with $\delta=\frac54$ in dimensions $a\equiv13,17$, and with $\delta=\frac74$ in dimensions
$a\equiv15\pmod{20}$.

\begin{problem}\label{prob:classify}
Describe all extremal s.i.\ sets in $\R^d$ for the residues $d\equiv2,3,6,7,11,15\pmod{20}$ (where $v(d)=\lfloor9d/4\rfloor+2$
with deficit $\frac12$ or $\frac34$) and for the nine residues where $v(d)=\lfloor9d/4\rfloor+1$. For $d\le9$ this is
Theorem~\ref{thm:classification}. A natural first step is the classification of right-free spherical sets of
deficit $1$ and of spherical sets of deficit $\frac34$, extending Theorem~\ref{thm:FN}.
\end{problem}

\begin{problem}\label{prob:injective}
Is the parametrisation of Theorem~\ref{thm:parameters} injective up to similarity for every construction tree,
and do different trees give different sets? We proved injectivity for $d=8$ and $d=24$
(Propositions~\ref{prop:d8} and~\ref{prop:d24}). More generally, determine the moduli space of extremal s.i.\ sets
in $\R^{20k+4}$ as a semi-algebraic set and its number of connected components.
\end{problem}

\begin{problem}\label{prob:Nk}
Determine $N_4(d)$ for $d\ge6$, and more generally $N_k(d)$ for $m(k-1)<d<m(k)$. By Theorem~\ref{thm:few} and
Proposition~\ref{prop:Nk}, $N_4(6)\le14$ and $N_4(d)=25$ for $d\ge12$.
\end{problem}

\begin{problem}\label{prob:RU}
Classify the strictly reverse-ultrametric sets in $\R^d$ with $d+3$ points (Theorem~\ref{thm:RU}(c)). The constructions
in the proof form an open family. A different example in $\R^3$ is the squashed octahedron
$\{\pm ae_1,\pm ae_2,\pm ce_3\}$ with $a/\sqrt3<c<a$: its minimum distance $\sqrt{a^2+c^2}$ occurs exactly between the square
and the pair, the other distances $\sqrt2a$, $2a$ and $2c$ are larger, and its top partition consists of a square and a pair
with common centre ($e=0$); it is not spherical.
\end{problem}

\begin{problem}\label{prob:k-iso}
For $k\ge3$, call a set \emph{strictly $k$-isosceles} if every $k$ points span exactly $\binom k2-1$ distinct distances
(exactly one coincidence). How large can such a set be in $\R^d$? For the analogous problems in the plane
(sets in which every $k$ points contain an isosceles triangle) see Fishburn \cite{Fishburn1998} and Xu and Ding
\cite{XuDing2002,XuDing2004}; for isosceles triangles determined by planar sets see Pach and Tardos
\cite{PachTardos2002}, and for isosceles-free sets in grids \cite{Korsky2026a,Korsky2026b}.
\end{problem}

\begin{problem}\label{prob:normed}
Determine the maximum size of a strictly isosceles set in other normed spaces, for instance in $\ell_p^d$. In
normed spaces, equilateral sets \cite{Petty1971,AlonPudlak2003} and two-distance sets \cite{Aquila2026,Tanaka2026} behave
very differently from the Euclidean case, and the orthogonality lemma, the basis of our block calculus, fails.
\end{problem}

\begin{problem}\label{prob:lines}
Equiangular lines \cite{LemmensSeidel1973,JTYZZ2021} and spherical two-distance sets are closely related
\cite{Yu2017,GlazyrinYu2018}. Is there a corresponding ``strictly isosceles'' version of the equiangular lines
problem, for instance for sets of lines in which every three lines determine exactly two distinct angles?
\end{problem}

\begin{problem}\label{prob:symmetry}
Which finite groups act on extremal s.i.\ sets in $\R^d$, and what is the largest order of the symmetry group of an
s.i.\ set in $\R^d$? For $d\le4$ the extremal sets are unique and highly symmetric; a pentagonal join
$(C)(Y_0,\dots,Y_4;t)$ admits a symmetry permuting its blocks cyclically only if the five blocks are congruent, as in the
sets $S_t$ of Proposition~\ref{prop:d24}.
\end{problem}

\section*{Acknowledgements and use of AI tools}

The research and the writing of this paper were carried out with substantial assistance from AI systems
(large language models). The text was drafted, audited and typeset with Anthropic's Claude (Opus), which was also
used to re-check every proof, to search the literature and to write
and run the verification programs described in Section~\ref{sec:computations}. All references were checked
against the publishers' records, Crossref, arXiv or zbMATH.

\appendix

\section{Explicit coordinates}\label{app:coords}

Let $\omega_k=(\cos\frac{2\pi k}5,\sin\frac{2\pi k}5)\in\R^2$, $k=0,\dots,4$, be the vertices of the unit regular pentagon. We write
points of $\R^{n_1}\oplus\dots\oplus\R^{n_s}$ as tuples of blocks separated by semicolons, and $0$ for a zero block.

\paragraph{$d\le4$.} The unique extremal sets are
\begin{align*}
d=1&:\ \{-1,0,1\};\qquad d=2:\ \{\omega_k\}\cup\{0\};\qquad d=3:\ \{(\omega_k;0)\}\cup\{(0;\pm1)\}\cup\{0\}\subset\R^2\oplus\R;\\
d=4&:\ \{(\omega_k;0)\}\cup\{(0;\omega_k)\}\cup\{0\}\subset\R^2\oplus\R^2 .
\end{align*}
Their squared distances are $\{1,4\}$; $\{\kappa_1,\kappa_2,1\}$; $\{\kappa_1,\kappa_2,2,4,1\}$; $\{\kappa_1,\kappa_2,2,1\}$.

\paragraph{$d=9$.} In $\R\oplus\R^2\oplus\R^2\oplus\R^2\oplus\R^2$ let $r_X=\frac{2\sqrt5}3$ and $r_Y=\sqrt{5/3}$. The $22$ points
\[
(\pm1;0;0;0;0),\quad (-\tfrac13;r_X\omega_k;0;0;0),\quad(-\tfrac13;0;r_X\omega_k;0;0),\quad(0;0;0;r_Y\omega_k;0),\quad(0;0;0;0;r_Y\omega_k)
\]
form $Q(\PP,\PP)$, the unique $22$-point s.i.\ set in $\R^9$. Its eight squared distances are $4$ and $\frac83$ (between
blocks), $\frac{20}9\kappa_1,\frac{20}9\kappa_2,\frac{40}9$ (inside $X$) and $\frac53\kappa_1,\frac53\kappa_2,\frac{10}3$ (inside $Y$). Replacing
$\PP$ by $\Pent$ in one or both blocks gives $Q(\Pent,\PP)$, $Q(\PP,\Pent)$ and $Q(\Pent,\Pent)$.

\paragraph{$d=13$.} The path join with $\lambda=2$, $\rho=0$ has centres at $-1,2,\frac12,1$ and squared radii $0,3,\frac{27}4,5$,
with $A^2=12$ and $B^2=9$. In $\R\oplus\R^4\oplus\R^4\oplus\R^4$ the $31$ points
\[
(-1;0;0;0),\quad (2;\sqrt3\,p;0;0),\quad(\tfrac12;0;\tfrac{3\sqrt3}2\,p;0),\quad(1;0;0;\sqrt5\,p)\qquad(p\in\PP_1)
\]
form an s.i.\ set in $\R^{13}$ of maximum size $v(13)=31$. Indeed the six ratios $A^2/s_i$, $B^2/s_i$ are
$4,3,\frac{16}9,\frac43,\frac{12}5,\frac95$, none of which lies in $N(\PP)=\{\kappa_1,\kappa_2,2\}$.

\paragraph{$d=17$.} The path join with $\lambda=2$, $\rho=1$ has centres at $-1,2,\frac12,1$, squared radii $1,4,\frac{31}4,6$, $A^2=14$
and $B^2=11$. The $40$ points
\[
(-1;p;0;0;0),\quad (2;0;2p;0;0),\quad(\tfrac12;0;0;\tfrac{\sqrt{31}}2\,p;0),\quad(1;0;0;0;\sqrt6\,p)\qquad(p\in\PP_1)
\]
in $\R\oplus(\R^4)^4$ form an s.i.\ set in $\R^{17}$ of maximum size $v(17)=40$; the eight ratios are $14$, $11$, $\frac72$, $\frac{11}4$, $\frac{56}{31}$, $\frac{44}{31}$, $\frac73$ and $\frac{11}6$.

\paragraph{$d=24$.} Let $t>0$ be admissible (Proposition~\ref{prop:d24}). In $\R^2\oplus(\R^4)^5\oplus\R^2$ the $56$ points
\[
(t\omega_i;\ 0,\dots,p,\dots,0;\ 0)\ (p\in\PP_1\text{ in the $i$-th $\R^4$}),\qquad (0;0;\sqrt{1+t^2}\,\omega_k),\qquad 0
\]
form the set $S_t$. For $t^2=\frac12$ its nine squared distances are $\kappa_1,\kappa_2,2$ (inside the copies of $\PP_1$),
$2+\frac{\kappa_1}2,2+\frac{\kappa_2}2$ (between copies), $3$ (from the copies to the last pentagon), $\frac32\kappa_1,\frac32\kappa_2$ (inside the
last pentagon) and $\frac32$ (from the centre).

\paragraph{General $d$.} Table~\ref{tab:extremal} together with the explicit formulas of Section~\ref{sec:constructions}
gives coordinates for every $d$; a parameter is admissible if it avoids finitely many algebraic values, and a
random choice works with probability one.

\section{Tables by residue}\label{app:tables}

Table~\ref{tab:residues} collects, for each residue $r$ of the dimension modulo $20$, the exact maximum $v(20k+r)$
(Theorem~\ref{thm:B}), the minimum deficit $\Def$ of an extremal set, the known values or bounds for the spherical
maximum $c(20k+r)$ (Theorem~\ref{thm:C}), and the deficits of centred and right-free sets: the lower bounds produced by
the bookkeeping program of Remark~\ref{rem:centredDP} (valid for $a\le120$) and the smallest deficits realised by
the generic constructions $(C)$, $(V)$, $(J)$. The right-free columns are the output of the two programs and are
included for orientation; the entries $\frac12$ ($r=2$), $1$ ($r=0$) and $\frac54$ ($r=1,5,9$) are proved in
Lemma~\ref{lem:S}.

\begin{table}[ht]
\centering
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{rcccccccc}
\toprule
$r$ & $v(20k+r)$ & $\min\Def$ & $c(20k+r)$ & \multicolumn{2}{c}{centred $\delta$} & \multicolumn{2}{c}{right-free $\delta$}\\
 & & & & lower & realised & lower & realised\\
\midrule
0 & $45k+1$ & $1$ & $45k$ & $1$ & $1$ & $1$ & $1$\\
1 & $45k+3$ & $\frac54$ & $45k+2$ & $\frac54$ & $\frac54$ & $\frac54$ & $\frac54$\\
2 & $45k+6$ & $\frac12$ & $45k+5$ & $\frac12$ & $\frac12$ & $\frac12$ & $\frac12$\\
3 & $45k+8$ & $\frac34$ & $45k+7$ & $\frac34$ & $\frac34$ & $\frac74$ & $\frac74$\\
4 & $45k+11$ & $0$ & $45k+10$ & $0$ & $0$ & $2$ & $2$\\
5 & $45k+12$ & $\frac54$ & $45k+11$ & $\frac54$ & $\frac54$ & $\frac54$ & $\frac54$\\
6 & $45k+15$ & $\frac12$ & $45k+13$ & $\frac32$ & $\frac32$ & $\frac32$ & $\frac52$\\
7 & $45k+17$ & $\frac34$ & $45k+16$ & $\frac34$ & $\frac34$ & $\frac74$ & $\frac74$\\
8 & $45k+20$ & $0$ & $45k+17$ or $18$ & $1$ & $2$ & $2$ & $2$\\
9 & $45k+22$ & $\frac14$ & $45k+20$ & $\frac54$ & $\frac54$ & $\frac54$ & $\frac54$\\
10 & $45k+23$ & $\frac32$ & $45k+22$ & $\frac32$ & $\frac32$ & $\frac32$ & $\frac52$\\
11 & $45k+26$ & $\frac34$ & $45k+25$ & $\frac34$ & $\frac34$ & $\frac{11}4$ & $\frac{11}4$\\
12 & $45k+28$ & $1$ & $45k+26$ or $27$ & $1$ & $2$ & $2$ & $2$\\
13 & $45k+31$ & $\frac14$ & $45k+28$ or $29$ & $\frac94$ & $\frac94$ & $\frac94$ & $\frac{13}4$\\
14 & $45k+32$ & $\frac32$ & $45k+31$ & $\frac32$ & $\frac32$ & $\frac32$ & $\frac52$\\
15 & $45k+35$ & $\frac34$ & $45k+32$ or $33$ & $\frac74$ & $\frac{11}4$ & $\frac{11}4$ & $\frac{11}4$\\
16 & $45k+37$ & $1$ & $45k+35$ or $36$ & $1$ & $2$ & $2$ & $2$\\
17 & $45k+40$ & $\frac14$ & $45k+37$ or $38$ & $\frac94$ & $\frac94$ & $\frac94$ & $\frac94$\\
18 & $45k+41$ & $\frac32$ & $45k+40$ & $\frac32$ & $\frac32$ & $\frac32$ & $\frac32$\\
19 & $45k+43$ & $\frac74$ & $45k+42$ & $\frac74$ & $\frac74$ & $\frac74$ & $\frac74$\\
\bottomrule
\end{tabular}
\caption{Values and deficits by residue of the dimension modulo $20$ (for $r=0$ we assume $k\ge1$ in the spherical
columns). For $r=13,17$ and $a\le120$ the lower bound shows $c(a)=45k+28$, resp.\ $45k+37$.}
\label{tab:residues}
\end{table}

Table~\ref{tab:smallvalues} lists the first values of the functions studied in this paper.

\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{l*{12}{c}}
\toprule
$d$ & 1&2&3&4&5&6&7&8&9&10&11&12\\
\midrule
$v(d)$ & 3&6&8&11&12&15&17&20&22&23&26&28\\
$\vgp(d)$ & 2&6&7&11&12&15&17&20&22&23&26&28\\
$c(d)$ & 2&5&7&10&11&13&16&17--18&20&22&25&26--27\\
$\sph(d)$ & &5&7&10&16&27&29&36&45&55&66&78\\
$\iso(d)$ \cite{Yi2026,OEISA175769} & 3&6&8&11&17&28&30&45&46&&&\\
RU max $2d+1$ & 3&5&7&9&11&13&15&17&19&21&23&25\\
strictly RU max & 3&5&6&7&8&9&10&11&12&13&14&15\\
all-right max & &4&4&5&6&7&8&9&10&11&12&13\\
\bottomrule
\end{tabular}
\caption{Small values. The row $\iso(d)$ (isosceles sets, equilateral triangles allowed) is taken from
\cite{OEISA175769} for comparison; see \cite{Yi2026} for the general formula. Entries for $c(8)$ and $c(12)$
are given up to the uncertainty in Theorem~\ref{thm:C}.}
\label{tab:smallvalues}
\end{table}

\clearpage
\phantomsection


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{122}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[{\'A}brego and Fern{\'a}ndez-Merchant(2000)]{AbregoFM2000}
B.~M. {\'A}brego and S.~Fern{\'a}ndez-Merchant.
\newblock On the maximum number of equilateral triangles, {I}.
\newblock \emph{Discrete Comput. Geom.}, 23\penalty0 (1):\penalty0 129--135,
  2000.
\newblock \doi{10.1007/PL00009486}.

\bibitem[{\'A}brego et~al.(2004){\'A}brego, Elekes, and
  Fern{\'a}ndez-Merchant]{AEFM2004}
Bernardo~M. {\'A}brego, Gy{\"o}rgy Elekes, and Silvia Fern{\'a}ndez-Merchant.
\newblock Structural results for planar sets with many similar subsets.
\newblock \emph{Combinatorica}, 24\penalty0 (4), 2004.
\newblock \doi{10.1007/s00493-004-0033-8}.

\bibitem[Alon and Pudl{\'a}k(2003)]{AlonPudlak2003}
Noga Alon and Pavel Pudl{\'a}k.
\newblock Equilateral sets in $l_p^n$.
\newblock \emph{Geom. Funct. Anal.}, 13\penalty0 (3):\penalty0 467--482, 2003.
\newblock \doi{10.1007/s00039-003-0418-7}.

\bibitem[Aquila(2026)]{Aquila2026}
Wren Aquila.
\newblock Two distances in a finite-dimensional normed space, 2026.
\newblock Hexagon preprint
  \href{https://hexagonmath.org/2612.06279}{2612.06279}.

\bibitem[Aschbacher et~al.(1987)Aschbacher, Baldi, Baum, and Wilson]{ABBW1987}
Michael Aschbacher, Pierre Baldi, Eric~B. Baum, and Richard~M. Wilson.
\newblock Embeddings of ultrametric spaces in finite dimensional structures.
\newblock \emph{SIAM J. Algebraic Discrete Methods}, 8\penalty0 (4):\penalty0
  564--577, 1987.
\newblock \doi{10.1137/0608046}.

\bibitem[Avezzano(2026)]{Avezzano2026}
David Avezzano.
\newblock Distinct distances in planar sets with no isosceles triples, 2026.
\newblock Hexagon preprint
  \href{https://hexagonmath.org/2612.05373}{2612.05373}.

\bibitem[Bannai and Damerell(1979)]{BannaiDamerell1979}
E.~Bannai and R.~M. Damerell.
\newblock Tight spherical designs, {I}.
\newblock \emph{J. Math. Soc. Japan}, 31\penalty0 (1):\penalty0 199--207, 1979.
\newblock \doi{10.2969/jmsj/03110199}.

\bibitem[Bannai et~al.(2005)Bannai, Munemasa, and
  Venkov]{BannaiMunemasaVenkov2005}
E.~Bannai, A.~Munemasa, and B.~Venkov.
\newblock The nonexistence of certain tight spherical designs.
\newblock \emph{St. Petersburg Math. J.}, 16\penalty0 (4):\penalty0 609--625,
  2005.
\newblock \doi{10.1090/S1061-0022-05-00868-X}.

\bibitem[Bannai and Bannai(1981)]{BannaiBannai1981}
Eiichi Bannai and Etsuko Bannai.
\newblock An upper bound for the cardinality of an $s$-distance subset in real
  {E}uclidean space.
\newblock \emph{Combinatorica}, 1\penalty0 (2):\penalty0 99--102, 1981.
\newblock \doi{10.1007/BF02579266}.

\bibitem[Bannai and Bannai(2009)]{BannaiBannai2009}
Eiichi Bannai and Etsuko Bannai.
\newblock A survey on spherical designs and algebraic combinatorics on spheres.
\newblock \emph{European J. Combin.}, 30\penalty0 (6):\penalty0 1392--1425,
  2009.
\newblock \doi{10.1016/j.ejc.2008.11.007}.

\bibitem[Bannai et~al.(1983)Bannai, Bannai, and
  Stanton]{BannaiBannaiStanton1983}
Eiichi Bannai, Etsuko Bannai, and Dennis Stanton.
\newblock An upper bound for the cardinality of an $s$-distance subset in real
  {E}uclidean space, {II}.
\newblock \emph{Combinatorica}, 3\penalty0 (2):\penalty0 147--152, 1983.
\newblock \doi{10.1007/BF02579288}.

\bibitem[Bannai et~al.(2012)Bannai, Sato, and
  Shigezumi]{BannaiSatoShigezumi2012}
Eiichi Bannai, Takahiro Sato, and Junichi Shigezumi.
\newblock Maximal $m$-distance sets containing the representation of the
  {J}ohnson graph {$J(n,m)$}.
\newblock \emph{Discrete Math.}, 312\penalty0 (22):\penalty0 3283--3292, 2012.
\newblock \doi{10.1016/j.disc.2012.07.028}.

\bibitem[Barg and Yu(2013)]{BargYu2013}
Alexander Barg and Wei-Hsuan Yu.
\newblock New bounds for spherical two-distance sets.
\newblock \emph{Exp. Math.}, 22\penalty0 (2):\penalty0 187--194, 2013.
\newblock \doi{10.1080/10586458.2013.767725}.

\bibitem[Bevan(2006)]{Bevan2006}
David Bevan.
\newblock Sets of points determining only acute angles and some related
  colouring problems.
\newblock \emph{Electron. J. Combin.}, 13\penalty0 (1), 2006.
\newblock \doi{10.37236/1038}.

\bibitem[Blokhuis(1984{\natexlab{a}})]{Blokhuis1984}
A.~Blokhuis.
\newblock A new upper bound for the cardinality of 2-distance sets in
  {E}uclidean space.
\newblock In \emph{Convexity and Graph Theory (Jerusalem, 1981)}, volume~87 of
  \emph{North-Holland Math. Stud.}, pages 65--66. North-Holland, Amsterdam,
  1984{\natexlab{a}}.
\newblock \doi{10.1016/S0304-0208(08)72809-3}.

\bibitem[Blokhuis(1984{\natexlab{b}})]{Blokhuis1984tract}
A.~Blokhuis.
\newblock \emph{Few-distance sets}, volume~7 of \emph{CWI Tracts}.
\newblock Centrum voor Wiskunde en Informatica, Amsterdam, 1984{\natexlab{b}}.
\newblock zbMATH 0548.51014.

\bibitem[Blokhuis(1983)]{Blokhuis1983}
Aart Blokhuis.
\newblock \emph{Few-distance sets}.
\newblock PhD thesis, Technische Hogeschool Eindhoven, 1983.
\newblock zbMATH 0516.05017.

\bibitem[Bloom(2025)]{Bloom503}
Thomas~F. Bloom.
\newblock Erd{\H o}s {P}roblem \#503.
\newblock \url{https://www.erdosproblems.com/503}, 2025.
\newblock Page last edited 28 October 2025; accessed 25 December 2026.

\bibitem[Blumenthal(1953)]{Blumenthal1953}
Leonard~M. Blumenthal.
\newblock \emph{Theory and Applications of Distance Geometry}.
\newblock Clarendon Press, Oxford, 1953.
\newblock zbMATH 0050.38502.

\bibitem[Brandts et~al.(2009)Brandts, Korotov, K{\v r}{\'\i}{\v z}ek, and {\v
  S}olc]{BKKS2009}
Jan Brandts, Sergey Korotov, Michal K{\v r}{\'\i}{\v z}ek, and Jakub {\v S}olc.
\newblock On nonobtuse simplicial partitions.
\newblock \emph{SIAM Rev.}, 51\penalty0 (2):\penalty0 317--335, 2009.
\newblock \doi{10.1137/060669073}.

\bibitem[Brass et~al.(2005)Brass, Moser, and Pach]{BrassMoserPach2005}
Peter Brass, William Moser, and J{\'a}nos Pach.
\newblock \emph{Research Problems in Discrete Geometry}.
\newblock Springer, New York, 2005.
\newblock \doi{10.1007/0-387-29929-7}.

\bibitem[Bu et~al.(2026)Bu, Lee, Sheng, Tsai, Yi, and Yu]{BuEtAl2026}
Bryan Bu, Chin-Yen Lee, Yu-Hang Sheng, Meng-Tsung Tsai, Hyunjun Yi, and
  Wei-Hsuan Yu.
\newblock Johnson optimality and uniqueness for distance ratio $1:\sqrt{2}$,
  2026.
\newblock arXiv:\href{https://arxiv.org/abs/2610.40367}{2610.40367}.

\bibitem[Cameron and Edmonds(1997)]{CameronEdmonds1997}
Kathie Cameron and Jack Edmonds.
\newblock Lambda composition.
\newblock \emph{J. Graph Theory}, 26\penalty0 (1):\penalty0 9--16, 1997.
\newblock \doi{10.1002/(SICI)1097-0118(199709)26:1<9::AID-JGT2>3.0.CO;2-N}.

\bibitem[Chen and Yu(2025)]{ChenYu2025}
Wei-Chun Chen and Wei-Hsuan Yu.
\newblock Bounds on two-distance sets in {E}uclidean space and unit sphere,
  2025.
\newblock arXiv:\href{https://arxiv.org/abs/2509.00858}{2509.00858}.

\bibitem[Chung and Graham(1983)]{ChungGraham1983}
F.~R.~K. Chung and R.~L. Graham.
\newblock Edge-colored complete graphs with precisely colored subgraphs.
\newblock \emph{Combinatorica}, 3\penalty0 (3--4):\penalty0 315--324, 1983.
\newblock \doi{10.1007/BF02579187}.

\bibitem[Conlon et~al.(2015)Conlon, Fox, Lee, and Sudakov]{CFLS2015}
David Conlon, Jacob Fox, Choongbum Lee, and Benny Sudakov.
\newblock The {E}rd{\H o}s--{G}y{\'a}rf{\'a}s problem on generalized {R}amsey
  numbers.
\newblock \emph{Proc. London Math. Soc.}, 110\penalty0 (1):\penalty0 1--18,
  2015.
\newblock \doi{10.1112/plms/pdu049}.

\bibitem[Conway and Sloane(1999)]{ConwaySloane1999}
J.~H. Conway and N.~J.~A. Sloane.
\newblock \emph{Sphere Packings, Lattices and Groups}, volume 290 of
  \emph{Grundlehren der mathematischen Wissenschaften}.
\newblock Springer, New York, third edition, 1999.
\newblock \doi{10.1007/978-1-4757-6568-7}.

\bibitem[Conway et~al.(1979)Conway, Croft, Erd{\H o}s, and Guy]{CCEG1979}
J.~H. Conway, H.~T. Croft, P.~Erd{\H o}s, and M.~J.~T. Guy.
\newblock On the distribution of values of angles determined by coplanar
  points.
\newblock \emph{J. London Math. Soc. (2)}, 19\penalty0 (1):\penalty0 137--143,
  1979.
\newblock \doi{10.1112/jlms/s2-19.1.137}.

\bibitem[Croft(1962)]{Croft1962}
H.~T. Croft.
\newblock 9-point and 7-point configurations in 3-space.
\newblock \emph{Proc. London Math. Soc. (3)}, 12\penalty0 (1):\penalty0
  400--424, 1962.
\newblock \doi{10.1112/plms/s3-12.1.400}.

\bibitem[Croft et~al.(1991)Croft, Falconer, and Guy]{CroftFalconerGuy1991}
Hallard~T. Croft, Kenneth~J. Falconer, and Richard~K. Guy.
\newblock \emph{Unsolved Problems in Geometry}.
\newblock Problem Books in Mathematics. Springer, New York, 1991.
\newblock \doi{10.1007/978-1-4612-0963-8}.

\bibitem[Danzer and Gr{\"u}nbaum(1962)]{DanzerGrunbaum1962}
L.~Danzer and B.~Gr{\"u}nbaum.
\newblock {\"U}ber zwei {P}robleme bez{\"u}glich konvexer {K}{\"o}rper von {P}.
  {E}rd{\H o}s und von {V}. {L}. {K}lee.
\newblock \emph{Math. Z.}, 79\penalty0 (1):\penalty0 95--99, 1962.
\newblock \doi{10.1007/BF01193107}.

\bibitem[Delsarte(1973)]{Delsarte1973}
P.~Delsarte.
\newblock An algebraic approach to the association schemes of coding theory.
\newblock \emph{Philips Research Reports. Supplements}, 10, 1973.
\newblock zbMATH 1075.05606.

\bibitem[Delsarte et~al.(1977)Delsarte, Goethals, and
  Seidel]{DelsarteGoethalsSeidel1977}
P.~Delsarte, J.~M. Goethals, and J.~J. Seidel.
\newblock Spherical codes and designs.
\newblock \emph{Geom. Dedicata}, 6\penalty0 (3):\penalty0 363--388, 1977.
\newblock \doi{10.1007/BF03187604}.

\bibitem[Deza and Laurent(1997)]{DezaLaurent1997}
Michel~Marie Deza and Monique Laurent.
\newblock \emph{Geometry of Cuts and Metrics}, volume~15 of \emph{Algorithms
  and Combinatorics}.
\newblock Springer, Berlin, 1997.
\newblock \doi{10.1007/978-3-642-04295-9}.

\bibitem[Dumitrescu(2008)]{Dumitrescu2008}
Adrian Dumitrescu.
\newblock On distinct distances and $\lambda$-free point sets.
\newblock \emph{Discrete Math.}, 308\penalty0 (24):\penalty0 6533--6538, 2008.
\newblock \doi{10.1016/j.disc.2007.11.046}.

\bibitem[Einhorn and Schoenberg(1966{\natexlab{a}})]{EinhornSchoenberg1966a}
S.~J. Einhorn and I.~J. Schoenberg.
\newblock On {E}uclidean sets having only two distances between points. {I}.
\newblock \emph{Indag. Math. (Proceedings)}, 69:\penalty0 479--488,
  1966{\natexlab{a}}.
\newblock \doi{10.1016/S1385-7258(66)50054-3}.

\bibitem[Einhorn and Schoenberg(1966{\natexlab{b}})]{EinhornSchoenberg1966b}
S.~J. Einhorn and I.~J. Schoenberg.
\newblock On {E}uclidean sets having only two distances between points. {II}.
\newblock \emph{Indag. Math. (Proceedings)}, 69:\penalty0 489--504,
  1966{\natexlab{b}}.
\newblock \doi{10.1016/S1385-7258(66)50055-5}.

\bibitem[Erd{\H o}s(1946{\natexlab{a}})]{Erdos1946}
P.~Erd{\H o}s.
\newblock On sets of distances of $n$ points.
\newblock \emph{Amer. Math. Monthly}, 53\penalty0 (5):\penalty0 248--250,
  1946{\natexlab{a}}.
\newblock \doi{10.2307/2305092}.

\bibitem[Erd{\H o}s(1946{\natexlab{b}})]{ErdosE735}
P.~Erd{\H o}s.
\newblock Problem {E}735.
\newblock \emph{Amer. Math. Monthly}, 53\penalty0 (7):\penalty0 394,
  1946{\natexlab{b}}.
\newblock \doi{10.2307/2305860}.
\newblock In: Problems for Solution: E731--E735.

\bibitem[Erd{\H o}s(1961)]{Erdos1961}
P.~Erd{\H o}s.
\newblock Some unsolved problems.
\newblock \emph{Magyar Tud. Akad. Mat. Kutat{\'o} Int. K{\"o}zl.}, 6:\penalty0
  221--254, 1961.
\newblock zbMATH 0100.02001.

\bibitem[Erd{\H o}s(1985)]{Erdos1985}
P.~Erd{\H o}s.
\newblock Problems and results in combinatorial geometry.
\newblock \emph{Ann. New York Acad. Sci.}, 440\penalty0 (1):\penalty0 1--11,
  1985.
\newblock \doi{10.1111/j.1749-6632.1985.tb14533.x}.

\bibitem[Erd{\H o}s and F{\"u}redi(1983)]{ErdosFuredi1983}
P.~Erd{\H o}s and Z.~F{\"u}redi.
\newblock The greatest angle among $n$ points in the $d$-dimensional
  {E}uclidean space.
\newblock In \emph{Combinatorial Mathematics (Marseille-Luminy, 1981)},
  volume~75 of \emph{North-Holland Math. Stud.}, pages 275--283. North-Holland,
  Amsterdam, 1983.
\newblock \doi{10.1016/S0304-0208(08)73398-X}.

\bibitem[Erd{\H o}s and Kelly(1947)]{ErdosKelly1947}
P.~Erd{\H o}s and L.~M. Kelly.
\newblock {E}735 (solution).
\newblock \emph{Amer. Math. Monthly}, 54\penalty0 (4):\penalty0 227, 1947.
\newblock \doi{10.2307/2304710}.

\bibitem[Erd{\H o}s et~al.(1973)Erd{\H o}s, Graham, Montgomery, Rothschild,
  Spencer, and Straus]{EGMRSS1973}
P.~Erd{\H o}s, R.~L. Graham, P.~Montgomery, B.~L. Rothschild, J.~Spencer, and
  E.~G. Straus.
\newblock Euclidean {R}amsey theorems. {I}.
\newblock \emph{J. Combin. Theory Ser. A}, 14\penalty0 (3):\penalty0 341--363,
  1973.
\newblock \doi{10.1016/0097-3165(73)90011-3}.

\bibitem[Erd{\H o}s and Fishburn(1996{\natexlab{a}})]{ErdosFishburn1996}
Paul Erd{\H o}s and Peter Fishburn.
\newblock Maximum planar sets that determine $k$ distances.
\newblock \emph{Discrete Math.}, 160\penalty0 (1--3):\penalty0 115--125,
  1996{\natexlab{a}}.
\newblock \doi{10.1016/0012-365X(95)00153-N}.

\bibitem[Erd{\H o}s and Fishburn(1996{\natexlab{b}})]{ErdosFishburn1996b}
Paul Erd{\H o}s and Peter Fishburn.
\newblock Convex nonagons with five intervertex distances.
\newblock \emph{Geom. Dedicata}, 60\penalty0 (3), 1996{\natexlab{b}}.
\newblock \doi{10.1007/BF00147368}.

\bibitem[Erd{\H o}s and Gy{\'a}rf{\'a}s(1997)]{ErdosGyarfas1997}
Paul Erd{\H o}s and Andr{\'a}s Gy{\'a}rf{\'a}s.
\newblock A variant of the classical {R}amsey problem.
\newblock \emph{Combinatorica}, 17\penalty0 (4):\penalty0 459--467, 1997.
\newblock \doi{10.1007/BF01195000}.

\bibitem[Fiedler(1998)]{Fiedler1998}
Miroslav Fiedler.
\newblock Ultrametric sets in {E}uclidean point spaces.
\newblock \emph{Electron. J. Linear Algebra}, 3, 1998.
\newblock \doi{10.13001/1081-3810.1012}.

\bibitem[Fish et~al.(2019)Fish, Lund, and Sheffer]{FishLundSheffer2019}
Sara Fish, Ben Lund, and Adam Sheffer.
\newblock A construction for difference sets with local properties.
\newblock \emph{European J. Combin.}, 79:\penalty0 237--243, 2019.
\newblock \doi{10.1016/j.ejc.2019.03.005}.

\bibitem[Fish et~al.(2020)Fish, Pohoata, and Sheffer]{FishPohoataSheffer2020}
Sara Fish, Cosmin Pohoata, and Adam Sheffer.
\newblock Local properties via color energy graphs and forbidden
  configurations.
\newblock \emph{SIAM J. Discrete Math.}, 34\penalty0 (1):\penalty0 177--187,
  2020.
\newblock \doi{10.1137/18M1225987}.

\bibitem[Fishburn(1998)]{Fishburn1998}
P.~Fishburn.
\newblock Isosceles planar subsets.
\newblock \emph{Discrete Comput. Geom.}, 19\penalty0 (3):\penalty0 391--398,
  1998.
\newblock \doi{10.1007/PL00009356}.

\bibitem[Fishburn(1995)]{Fishburn1995}
Peter Fishburn.
\newblock Convex polygons with few intervertex distances.
\newblock \emph{Comput. Geom.}, 5\penalty0 (2):\penalty0 65--93, 1995.
\newblock \doi{10.1016/0925-7721(94)00020-V}.

\bibitem[Fleischmann et~al.(2023)Fleischmann, Hu, Jackson, Miller, Palsson,
  Pesikoff, and Wolf]{Fleischmann2023}
Henry~L. Fleischmann, Hongyi~B. Hu, Faye Jackson, Steven~J. Miller, Eyvindur~A.
  Palsson, Ethan Pesikoff, and Charles Wolf.
\newblock Distinct angle problems and variants.
\newblock \emph{Discrete Comput. Geom.}, 70\penalty0 (4):\penalty0 1715--1740,
  2023.
\newblock \doi{10.1007/s00454-022-00466-w}.

\bibitem[Fox et~al.(2015)Fox, Grinshpun, and Pach]{FoxGrinshpunPach2015}
Jacob Fox, Andrey Grinshpun, and J{\'a}nos Pach.
\newblock The {E}rd{\H o}s--{H}ajnal conjecture for rainbow triangles.
\newblock \emph{J. Combin. Theory Ser. B}, 111:\penalty0 75--125, 2015.
\newblock \doi{10.1016/j.jctb.2014.09.005}.

\bibitem[Frankl and R{\"o}dl(1990)]{FranklRodl1990}
P.~Frankl and V.~R{\"o}dl.
\newblock A partition property of simplices in {E}uclidean space.
\newblock \emph{J. Amer. Math. Soc.}, 3\penalty0 (1):\penalty0 1--7, 1990.
\newblock \doi{10.1090/S0894-0347-1990-1020148-2}.

\bibitem[Frankl and Wilson(1981)]{FranklWilson1981}
P.~Frankl and R.~M. Wilson.
\newblock Intersection theorems with geometric consequences.
\newblock \emph{Combinatorica}, 1\penalty0 (4):\penalty0 357--368, 1981.
\newblock \doi{10.1007/BF02579457}.

\bibitem[Fujita et~al.(2010)Fujita, Magnant, and Ozeki]{FujitaMagnantOzeki2010}
Shinya Fujita, Colton Magnant, and Kenta Ozeki.
\newblock Rainbow generalizations of {R}amsey theory: a survey.
\newblock \emph{Graphs Combin.}, 26\penalty0 (1):\penalty0 1--30, 2010.
\newblock \doi{10.1007/s00373-010-0891-3}.

\bibitem[Gallai(1967)]{Gallai1967}
T.~Gallai.
\newblock Transitiv orientierbare {G}raphen.
\newblock \emph{Acta Math. Acad. Sci. Hungar.}, 18\penalty0 (1--2):\penalty0
  25--66, 1967.
\newblock \doi{10.1007/BF02020961}.

\bibitem[Ganz(2026{\natexlab{a}})]{GanzHilbert2026}
David Ganz.
\newblock Sharp {H}ilbert distortion of flat tori and their finite subgroups,
  2026{\natexlab{a}}.
\newblock Hexagon preprint
  \href{https://hexagonmath.org/2612.01888}{2612.01888}.

\bibitem[Ganz(2026{\natexlab{b}})]{GanzRamsey2026}
David Ganz.
\newblock Sharp ordered {R}amsey bounds for matchings, 2026{\natexlab{b}}.
\newblock Hexagon preprint
  \href{https://hexagonmath.org/2612.06506}{2612.06506}.

\bibitem[Ge et~al.(2026)Ge, Koolen, and Munemasa]{GeKoolenMunemasa2026}
Hong-Jun Ge, Jack Koolen, and Akihiro Munemasa.
\newblock A 2-distance set with 277 points in the {E}uclidean space of
  dimension 23.
\newblock \emph{Discrete Comput. Geom.}, 76\penalty0 (3):\penalty0 1679--1686,
  2026.
\newblock \doi{10.1007/s00454-026-00843-9}.

\bibitem[Gerencs{\'e}r and Harangi(2019{\natexlab{a}})]{GerencserHarangi2019}
Bal{\'a}zs Gerencs{\'e}r and Viktor Harangi.
\newblock Acute sets of exponentially optimal size.
\newblock \emph{Discrete Comput. Geom.}, 62\penalty0 (4):\penalty0 775--780,
  2019{\natexlab{a}}.
\newblock \doi{10.1007/s00454-018-9985-0}.

\bibitem[Gerencs{\'e}r and Harangi(2019{\natexlab{b}})]{GerencserHarangi2019b}
Bal{\'a}zs Gerencs{\'e}r and Viktor Harangi.
\newblock Too acute to be true: the story of acute sets.
\newblock \emph{Amer. Math. Monthly}, 126\penalty0 (10):\penalty0 905--914,
  2019{\natexlab{b}}.
\newblock \doi{10.1080/00029890.2019.1655311}.

\bibitem[Glazyrin and Yu(2018)]{GlazyrinYu2018}
Alexey Glazyrin and Wei-Hsuan Yu.
\newblock Upper bounds for $s$-distance sets and equiangular lines.
\newblock \emph{Adv. Math.}, 330:\penalty0 810--833, 2018.
\newblock \doi{10.1016/j.aim.2018.03.024}.
\newblock arXiv:\href{https://arxiv.org/abs/1611.09479}{1611.09479}.

\bibitem[Goethals and Seidel(1975)]{GoethalsSeidel1975}
J.~M. Goethals and J.~J. Seidel.
\newblock The regular two-graph on 276 vertices.
\newblock \emph{Discrete Math.}, 12\penalty0 (2):\penalty0 143--158, 1975.
\newblock \doi{10.1016/0012-365X(75)90029-1}.

\bibitem[Graham(2004)]{Graham2004}
R.~L. Graham.
\newblock Euclidean {R}amsey theory.
\newblock In Jacob~E. Goodman and Joseph O'Rourke, editors, \emph{Handbook of
  Discrete and Computational Geometry}. Chapman \& Hall/CRC, Boca Raton, FL,
  second edition, 2004.
\newblock \doi{10.1201/9781420035315.ch11}.

\bibitem[Greenwood and Gleason(1955)]{GreenwoodGleason1955}
R.~E. Greenwood and A.~M. Gleason.
\newblock Combinatorial relations and chromatic graphs.
\newblock \emph{Canad. J. Math.}, 7:\penalty0 1--7, 1955.
\newblock \doi{10.4153/CJM-1955-001-4}.

\bibitem[Guth and Katz(2015)]{GuthKatz2015}
Larry Guth and Nets~Hawk Katz.
\newblock On the {E}rd{\H o}s distinct distances problem in the plane.
\newblock \emph{Ann. of Math. (2)}, 181\penalty0 (1):\penalty0 155--190, 2015.
\newblock \doi{10.4007/annals.2015.181.1.2}.

\bibitem[Gy{\'a}rf{\'a}s and S{\'a}rk{\"o}zy(2010)]{GyarfasSarkozy2010}
Andr{\'a}s Gy{\'a}rf{\'a}s and G{\'a}bor~N. S{\'a}rk{\"o}zy.
\newblock Gallai colorings of non-complete graphs.
\newblock \emph{Discrete Math.}, 310\penalty0 (5):\penalty0 977--980, 2010.
\newblock \doi{10.1016/j.disc.2009.10.013}.

\bibitem[Gy{\'a}rf{\'a}s and Simonyi(2004)]{GyarfasSimonyi2004}
Andr{\'a}s Gy{\'a}rf{\'a}s and G{\'a}bor Simonyi.
\newblock Edge colorings of complete graphs without tricolored triangles.
\newblock \emph{J. Graph Theory}, 46\penalty0 (3):\penalty0 211--216, 2004.
\newblock \doi{10.1002/jgt.20001}.

\bibitem[Gy{\'a}rf{\'a}s et~al.(2010)Gy{\'a}rf{\'a}s, S{\'a}rk{\"o}zy, Seb{\H
  o}, and Selkow]{GSSS2010}
Andr{\'a}s Gy{\'a}rf{\'a}s, G{\'a}bor~N. S{\'a}rk{\"o}zy, Andr{\'a}s Seb{\H o},
  and Stanley Selkow.
\newblock Ramsey-type results for {G}allai colorings.
\newblock \emph{J. Graph Theory}, 64\penalty0 (3):\penalty0 233--243, 2010.
\newblock \doi{10.1002/jgt.20452}.

\bibitem[Hajja and Walker(2001)]{HajjaWalker2001}
Mowaffaq Hajja and Peter Walker.
\newblock Equifacial tetrahedra.
\newblock \emph{Internat. J. Math. Ed. Sci. Tech.}, 32\penalty0 (4):\penalty0
  501--508, 2001.
\newblock \doi{10.1080/00207390110038231}.

\bibitem[Holly(2001)]{Holly2001}
Jan~E. Holly.
\newblock Pictures of ultrametric spaces, the $p$-adic numbers, and valued
  fields.
\newblock \emph{Amer. Math. Monthly}, 108\penalty0 (8):\penalty0 721--728,
  2001.
\newblock \doi{10.1080/00029890.2001.11919803}.

\bibitem[Ionin(2009)]{Ionin2009}
Yury~J. Ionin.
\newblock Isosceles sets.
\newblock \emph{Electron. J. Combin.}, 16\penalty0 (1):\penalty0 Research Paper
  R141, 2009.
\newblock \doi{10.37236/230}.

\bibitem[Jiang et~al.(2021)Jiang, Tidor, Yao, Zhang, and Zhao]{JTYZZ2021}
Zilin Jiang, Jonathan Tidor, Yuan Yao, Shengtong Zhang, and Yufei Zhao.
\newblock Equiangular lines with a fixed angle.
\newblock \emph{Ann. of Math. (2)}, 194\penalty0 (3):\penalty0 729--743, 2021.
\newblock \doi{10.4007/annals.2021.194.3.3}.

\bibitem[Kido(2006)]{Kido2006}
Hiroaki Kido.
\newblock Classification of isosceles eight-point sets in three-dimensional
  {E}uclidean space.
\newblock \emph{European J. Combin.}, 27\penalty0 (3):\penalty0 329--341, 2006.
\newblock \doi{10.1016/j.ejc.2005.01.003}.

\bibitem[Kido(2007)]{Kido2007}
Hiroaki Kido.
\newblock Classification of isosceles 7-point 3-distance sets in 3-dimensional
  {E}uclidean space.
\newblock \emph{European J. Combin.}, 28\penalty0 (3):\penalty0 685--704, 2007.
\newblock \doi{10.1016/j.ejc.2006.01.003}.

\bibitem[Kido(2010)]{Kido2010}
Hiroaki Kido.
\newblock On isosceles sets in the 4-dimensional {E}uclidean space.
\newblock \emph{Int. J. Comb.}, 2010:\penalty0 Art. ID 803210, 2010.
\newblock \doi{10.1155/2010/803210}.

\bibitem[K{\"o}rner and Simonyi(2000)]{KornerSimonyi2000}
J{\'a}nos K{\"o}rner and G{\'a}bor Simonyi.
\newblock Graph pairs and their entropies: modularity problems.
\newblock \emph{Combinatorica}, 20\penalty0 (2):\penalty0 227--240, 2000.
\newblock \doi{10.1007/s004930070022}.

\bibitem[Korsky(2026{\natexlab{a}})]{Korsky2026a}
Samuel Korsky.
\newblock Avoiding isosceles triangles in the integer grid, 2026{\natexlab{a}}.
\newblock Hexagon preprint
  \href{https://hexagonmath.org/2611.00922}{2611.00922}.

\bibitem[Korsky(2026{\natexlab{b}})]{Korsky2026b}
Samuel Korsky.
\newblock A power saving for isosceles-free grids, 2026{\natexlab{b}}.
\newblock Hexagon preprint
  \href{https://hexagonmath.org/2612.01615}{2612.01615}.

\bibitem[Kov{\'a}cs(2024)]{Kovacs2024}
Zolt{\'a}n Kov{\'a}cs.
\newblock A note on {E}rd{\H o}s's mysterious remark, 2024.
\newblock arXiv:\href{https://arxiv.org/abs/2412.05190}{2412.05190}.

\bibitem[Kupavskii and Polyanskii(2017)]{KupavskiiPolyanskii2017}
Andrey~B. Kupavskii and Alexandr Polyanskii.
\newblock Proof of {S}chur's conjecture in $\mathbb{R}^d$.
\newblock \emph{Combinatorica}, 37\penalty0 (6):\penalty0 1181--1205, 2017.
\newblock \doi{10.1007/s00493-016-3340-y}.

\bibitem[Laczkovich and Ruzsa(2013)]{LaczkovichRuzsa2013}
Mikl{\'o}s Laczkovich and Imre~Z. Ruzsa.
\newblock The number of homothetic subsets.
\newblock In \emph{The Mathematics of {P}aul {E}rd{\H o}s {I}}, pages 523--532.
  Springer, New York, second edition, 2013.
\newblock \doi{10.1007/978-1-4614-7258-2_32}.

\bibitem[Larman et~al.(1977)Larman, Rogers, and Seidel]{LarmanRogersSeidel1977}
D.~G. Larman, C.~A. Rogers, and J.~J. Seidel.
\newblock On two-distance sets in {E}uclidean space.
\newblock \emph{Bull. London Math. Soc.}, 9\penalty0 (3):\penalty0 261--267,
  1977.
\newblock \doi{10.1112/blms/9.3.261}.

\bibitem[Leech(1950)]{Leech1950}
John Leech.
\newblock Some properties of the isosceles tetrahedron.
\newblock \emph{Math. Gaz.}, 34\penalty0 (310):\penalty0 269--271, 1950.
\newblock \doi{10.2307/3611029}.

\bibitem[Lemin(1984)]{Lemin1984}
A.~Yu. Lemin.
\newblock On the stability of the property of a space being isosceles.
\newblock \emph{Russian Math. Surveys}, 39\penalty0 (5):\penalty0 283--284,
  1984.
\newblock \doi{10.1070/RM1984v039n05ABEH004082}.

\bibitem[Lemin(1985)]{Lemin1985}
A.~Yu. Lemin.
\newblock Isometric imbedding of isosceles (non-{A}rchimedean) spaces in
  {E}uclidean spaces.
\newblock \emph{Soviet Math. Dokl.}, 32:\penalty0 740--744, 1985.
\newblock Translated from Dokl. Akad. Nauk SSSR 285 (1985), 558--562; zbMATH
  0602.54031.

\bibitem[Lemin(2001)]{Lemin2001}
Alex Lemin.
\newblock Isometric embedding of ultrametric (non-{A}rchimedean) spaces in
  {H}ilbert space and {L}ebesgue space.
\newblock In \emph{$p$-Adic Functional Analysis}. CRC Press, 2001.
\newblock \doi{10.1201/9780203908143.ch16}.

\bibitem[Lemmens and Seidel(1973)]{LemmensSeidel1973}
P.~W.~H. Lemmens and J.~J. Seidel.
\newblock Equiangular lines.
\newblock \emph{J. Algebra}, 24\penalty0 (3):\penalty0 494--512, 1973.
\newblock \doi{10.1016/0021-8693(73)90123-3}.

\bibitem[Liberti et~al.(2014)Liberti, Lavor, Maculan, and Mucherino]{LLMM2014}
Leo Liberti, Carlile Lavor, Nelson Maculan, and Antonio Mucherino.
\newblock Euclidean distance geometry and applications.
\newblock \emph{SIAM Rev.}, 56\penalty0 (1):\penalty0 3--69, 2014.
\newblock \doi{10.1137/120875909}.

\bibitem[Lison{\v e}k(1997)]{Lisonek1997}
Petr Lison{\v e}k.
\newblock New maximal two-distance sets.
\newblock \emph{J. Combin. Theory Ser. A}, 77\penalty0 (2):\penalty0 318--338,
  1997.
\newblock \doi{10.1006/jcta.1997.2749}.

\bibitem[Matou{\v s}ek(2002)]{Matousek2002}
Ji{\v r}{\'\i} Matou{\v s}ek.
\newblock \emph{Lectures on Discrete Geometry}, volume 212 of \emph{Graduate
  Texts in Mathematics}.
\newblock Springer, New York, 2002.
\newblock \doi{10.1007/978-1-4613-0039-7}.

\bibitem[Menger(1931)]{Menger1931}
Karl Menger.
\newblock New foundation of {E}uclidean geometry.
\newblock \emph{Amer. J. Math.}, 53\penalty0 (4):\penalty0 721--745, 1931.
\newblock \doi{10.2307/2371222}.

\bibitem[Musin(2009)]{Musin2009}
Oleg~R. Musin.
\newblock Spherical two-distance sets.
\newblock \emph{J. Combin. Theory Ser. A}, 116\penalty0 (4):\penalty0 988--995,
  2009.
\newblock \doi{10.1016/j.jcta.2008.09.003}.

\bibitem[Neumaier(1981)]{Neumaier1981}
A.~Neumaier.
\newblock Distance matrices, dimension, and conference graphs.
\newblock \emph{Indag. Math. (Proceedings)}, 84\penalty0 (4):\penalty0
  385--391, 1981.
\newblock \doi{10.1016/1385-7258(81)90059-7}.

\bibitem[Nozaki(2011)]{Nozaki2011}
Hiroshi Nozaki.
\newblock A generalization of {L}arman--{R}ogers--{S}eidel's theorem.
\newblock \emph{Discrete Math.}, 311\penalty0 (10--11):\penalty0 792--799,
  2011.
\newblock \doi{10.1016/j.disc.2011.01.026}.

\bibitem[Nozaki and Shinohara(2010)]{NozakiShinohara2010}
Hiroshi Nozaki and Masashi Shinohara.
\newblock On a generalization of distance sets.
\newblock \emph{J. Combin. Theory Ser. A}, 117\penalty0 (7):\penalty0 810--826,
  2010.
\newblock \doi{10.1016/j.jcta.2009.11.001}.

\bibitem[{OEIS Foundation Inc.}()]{OEISA175769}
{OEIS Foundation Inc.}
\newblock Sequence {A175769}: Maximum cardinality of isosceles sets in ${E}^n$.
\newblock The On-Line Encyclopedia of Integer Sequences,
  \url{https://oeis.org/A175769}.
\newblock Accessed 25 December 2026.

\bibitem[Pach and Agarwal(1995)]{PachAgarwal1995}
J{\'a}nos Pach and Pankaj~K. Agarwal.
\newblock \emph{Combinatorial Geometry}.
\newblock Wiley, New York, 1995.
\newblock \doi{10.1002/9781118033203}.

\bibitem[Pach and Tardos(2002)]{PachTardos2002}
J{\'a}nos Pach and G{\'a}bor Tardos.
\newblock Isosceles triangles determined by a planar point set.
\newblock \emph{Graphs Combin.}, 18\penalty0 (4):\penalty0 769--779, 2002.
\newblock \doi{10.1007/s003730200063}.

\bibitem[Petrov and Pohoata(2021)]{PetrovPohoata2021}
Fedor Petrov and Cosmin Pohoata.
\newblock A remark on sets with few distances in $\mathbb{R}^d$.
\newblock \emph{Proc. Amer. Math. Soc.}, 149\penalty0 (2):\penalty0 569--571,
  2021.
\newblock \doi{10.1090/proc/15231}.

\bibitem[Petty(1971)]{Petty1971}
C.~M. Petty.
\newblock Equilateral sets in {M}inkowski spaces.
\newblock \emph{Proc. Amer. Math. Soc.}, 29\penalty0 (2):\penalty0 369--374,
  1971.
\newblock \doi{10.1090/S0002-9939-1971-0275294-8}.

\bibitem[Pham and Shen(2026)]{PhamShen2026}
Thang Pham and Chun-Yen Shen.
\newblock On the distance problem of {E}rd{\H o}s and {D}avies, 2026.
\newblock arXiv:\href{https://arxiv.org/abs/2611.40303}{2611.40303}.

\bibitem[Pohoata and Sheffer(2019)]{PohoataSheffer2019}
Cosmin Pohoata and Adam Sheffer.
\newblock Local properties in colored graphs, distinct distances, and
  difference sets.
\newblock \emph{Combinatorica}, 39\penalty0 (3):\penalty0 705--714, 2019.
\newblock \doi{10.1007/s00493-018-3890-2}.

\bibitem[Rammal et~al.(1986)Rammal, Toulouse, and Virasoro]{RTV1986}
R.~Rammal, G.~Toulouse, and M.~A. Virasoro.
\newblock Ultrametricity for physicists.
\newblock \emph{Rev. Modern Phys.}, 58\penalty0 (3):\penalty0 765--788, 1986.
\newblock \doi{10.1103/RevModPhys.58.765}.

\bibitem[Ramsey(1930)]{Ramsey1930}
F.~P. Ramsey.
\newblock On a problem of formal logic.
\newblock \emph{Proc. London Math. Soc. (2)}, 30\penalty0 (1):\penalty0
  264--286, 1930.
\newblock \doi{10.1112/plms/s2-30.1.264}.

\bibitem[Schoenberg(1935)]{Schoenberg1935}
I.~J. Schoenberg.
\newblock Remarks to {M}aurice {F}r{\'e}chet's article ``{S}ur la
  d{\'e}finition axiomatique d'une classe d'espace distanci{\'e}s
  vectoriellement applicable sur l'espace de {H}ilbert''.
\newblock \emph{Ann. of Math. (2)}, 36\penalty0 (3):\penalty0 724--732, 1935.
\newblock \doi{10.2307/1968654}.

\bibitem[Schoenberg(1938)]{Schoenberg1938}
I.~J. Schoenberg.
\newblock Metric spaces and positive definite functions.
\newblock \emph{Trans. Amer. Math. Soc.}, 44\penalty0 (3):\penalty0 522--536,
  1938.
\newblock \doi{10.1090/S0002-9947-1938-1501980-0}.

\bibitem[Shinohara(2004)]{Shinohara2004}
Masashi Shinohara.
\newblock Classification of three-distance sets in two dimensional {E}uclidean
  space.
\newblock \emph{European J. Combin.}, 25\penalty0 (7):\penalty0 1039--1058,
  2004.
\newblock \doi{10.1016/j.ejc.2003.12.009}.

\bibitem[Shinohara(2008)]{Shinohara2008}
Masashi Shinohara.
\newblock Uniqueness of maximum planar five-distance sets.
\newblock \emph{Discrete Math.}, 308\penalty0 (14):\penalty0 3048--3055, 2008.
\newblock \doi{10.1016/j.disc.2007.08.028}.

\bibitem[Sz{\"o}ll{\H o}si and {\"O}sterg{\aa}rd(2020)]{SzollosiOstergard2020}
Ferenc Sz{\"o}ll{\H o}si and Patric R.~J. {\"O}sterg{\aa}rd.
\newblock Constructions of maximum few-distance sets in {E}uclidean spaces.
\newblock \emph{Electron. J. Combin.}, 27\penalty0 (1), 2020.
\newblock \doi{10.37236/8565}.

\bibitem[Tanaka(2026)]{Tanaka2026}
Toru Tanaka.
\newblock Sharp cardinality bounds for two-distance sets in three-dimensional
  normed spaces, 2026.
\newblock Hexagon preprint
  \href{https://hexagonmath.org/2612.04233}{2612.04233}.

\bibitem[Timan and Vestfrid(1983)]{TimanVestfrid1983}
A.~F. Timan and I.~A. Vestfrid.
\newblock Any separable ultrametric space can be isometrically imbedded in
  $l_2$.
\newblock \emph{Funct. Anal. Appl.}, 17\penalty0 (1):\penalty0 70--71, 1983.
\newblock \doi{10.1007/BF01083191}.

\bibitem[Vestfrid(1994)]{Vestfrid1994}
I.~A. Vestfrid.
\newblock On the universal ultrametric space.
\newblock \emph{Ukrainian Math. J.}, 46\penalty0 (12):\penalty0 1890--1898,
  1994.
\newblock \doi{10.1007/BF01063173}.

\bibitem[Wei(2012)]{Wei2012}
Xianglin Wei.
\newblock A proof of {E}rd{\H o}s--{F}ishburn's conjecture for $g(6)=13$.
\newblock \emph{Electron. J. Combin.}, 19\penalty0 (4), 2012.
\newblock \doi{10.37236/2917}.

\bibitem[Xu and Ding(2002)]{XuDing2002}
Changqing Xu and Ren Ding.
\newblock About 4-isosceles planar sets.
\newblock \emph{Discrete Comput. Geom.}, 27\penalty0 (2):\penalty0 287--290,
  2002.
\newblock \doi{10.1007/s00454-001-0067-2}.

\bibitem[Xu and Ding(2004)]{XuDing2004}
Changqing Xu and Ren Ding.
\newblock More about 4-isosceles planar sets.
\newblock \emph{Discrete Comput. Geom.}, 31\penalty0 (4):\penalty0 655--663,
  2004.
\newblock \doi{10.1007/s00454-003-0825-4}.

\bibitem[Yi(2026)]{Yi2026}
Hyunjun Yi.
\newblock Isosceles sets and two-distance sets in {E}uclidean space, 2026.
\newblock arXiv:\href{https://arxiv.org/abs/2611.05421}{2611.05421}.

\bibitem[Young and Householder(1938)]{YoungHouseholder1938}
Gale Young and A.~S. Householder.
\newblock Discussion of a set of points in terms of their mutual distances.
\newblock \emph{Psychometrika}, 3\penalty0 (1):\penalty0 19--22, 1938.
\newblock \doi{10.1007/BF02287916}.

\bibitem[Yu(2017)]{Yu2017}
Wei-Hsuan Yu.
\newblock New bounds for equiangular lines and spherical two-distance sets.
\newblock \emph{SIAM J. Discrete Math.}, 31\penalty0 (2):\penalty0 908--917,
  2017.
\newblock \doi{10.1137/16M109377X}.

\bibitem[Zakharov(2019)]{Zakharov2019}
Dmitriy Zakharov.
\newblock Acute sets.
\newblock \emph{Discrete Comput. Geom.}, 61\penalty0 (1):\penalty0 212--217,
  2019.
\newblock \doi{10.1007/s00454-017-9947-y}.

\end{thebibliography}
\end{document}